\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Frobenius relation lattices and finite Tate detection}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Frobenius Relation Lattices and Finite Detection of the Tate Conjecture for Powers of K3 Surfaces},
  pdfkeywords={Tate conjecture, K3 surface, Frobenius eigenvalues, CM fields, signed graphs, binary linear codes, algebraic cycles}}
\numberwithin{equation}{section}
\usepackage{xurl}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{maintheorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}
\newcommand{\Ql}{\mathbb Q_\ell}

\newcommand{\et}{\mathrm{\acute et}}

\newcommand{\NS}{\operatorname{NS}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\End}{\operatorname{End}}

\newcommand{\im}{\operatorname{im}}
\newcommand{\rk}{\operatorname{rank}}

\newcommand{\ord}{\operatorname{ord}}

\newcommand{\tensor}{\otimes}
\newcommand{\eps}{\varepsilon}
\newcommand{\muinf}{\mu_\infty}

\theoremstyle{plain}
\newtheorem{unifiedtheorem}[theorem]{Theorem}
\newtheorem{unifiedlemma}[theorem]{Lemma}
\newtheorem{unifiedcorollary}[theorem]{Corollary}
\newtheorem{classlemma}[theorem]{Lemma}
\newtheorem{classtheorem}[theorem]{Theorem}

\allowdisplaybreaks[2]
\begin{document}
\title{Frobenius Relation Lattices and Finite Detection of the Tate Conjecture for Powers of K3 Surfaces}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
Let $X$ be a K3 surface over a finite field. We prove that the geometric rational Tate conjecture for all powers of $X$ is equivalent to its middle-codimension case on $X^{10}$, or equivalently on the Hilbert scheme $X^{[10]}$. At odd finite height, $X^6$ or $X^{[6]}$ suffices.

The arithmetic input is a classification of the saturated lattices of multiplicative relations modulo roots of unity among the normalized transcendental Frobenius eigenvalues after separation. Up to signed coordinate permutations, there are 26 nonzero types, counted by half-degree. For every prime $p\ge7$ we realize all listed types at the admissible heights over finite extensions of $\F_p$, subject to a local restriction for the conference lattice at height ten.

The optimal uniform bound on the $\ell^1$-length of integral generators is ten. Contraction of reciprocal eigenspaces realizes cancellation in an integral decomposition and yields the geometric test. For generation of Tate monomials by products alone, the Graver bases give the optimal uniform bound twelve. The optimality of these two bounds leaves open the least exponent for geometric detection.
\end{abstract}
\noindent\textbf{Keywords:} Tate conjecture, K3 surface, Frobenius eigenvalues, CM fields, signed graphs, binary linear codes, algebraic cycles.

\noindent\textbf{2020 Mathematics Subject Classification:} 14G15, 14J28, 11G25, 11R32, 94B05.

\section{Introduction}
Let $X$ be a smooth projective K3 surface over a finite field $k$ of characteristic $p$, and fix a prime $\ell\ne p$. Ito, Ito and Koshikawa proved the Tate conjecture for $X^2$ \cite[Theorem~1.5]{IIK}. For ordinary K3 surfaces, Zarhin established the conjecture for all self-powers \cite{ZarhinOrdinary1993,ZarhinOrdinary1996}. For a general $X$, multiplicative relations among Frobenius eigenvalues can give rise to Tate tensors beyond those obtained from reciprocal pairs. Can one test algebraicity in every codimension on every power of $X$ by examining a single cycle-class map on a fixed power of the same surface?

Write $\operatorname{Tate}_{\mathrm{geom}}^j(Y)$ for surjectivity of the rational cycle-class map (after extension of scalars to $\Q_\ell$) onto the subspace of $H^{2j}_{\et}(Y_{\bar k},\Q_\ell(j))$ fixed by some positive power of Frobenius; cycles over finite extensions of $k$ are permitted. Write $X^{[n]}$ for the Hilbert scheme of length-$n$ subschemes of $X$. Our main geometric consequence is the following.

\begin{maintheorem}[Finite detection]\label{cor:universal165}
For every K3 surface $X$ over a finite field of characteristic $p$ and every auxiliary prime $\ell\ne p$, the following are equivalent:
\begin{equation*}
\begin{gathered}
\operatorname{Tate}_{\mathrm{geom}}^j(X^n)\quad\text{for all $n\ge1$ and $j$}\\
\Longleftrightarrow\quad \operatorname{Tate}_{\mathrm{geom}}^{10}(X^{10})\\
\Longleftrightarrow\quad \operatorname{Tate}_{\mathrm{geom}}^{10}(X^{[10]}).
\end{gathered}
\end{equation*}
\end{maintheorem}
The exponent is independent of the characteristic, the height and the Picard number. Theorem~\ref{cor:universal165} reduces the problem to a single cycle-class map. Its surjectivity remains to be proved in general.

\paragraph{The arithmetic classification.}
For a finite-height K3 surface, pass to a finite extension on which the distinct roots of its normalized transcendental characteristic polynomial $Q(T)^e$ are separated modulo roots of unity. Here $Q$ is irreducible of degree $2m$, $2me=22-\rho$ and $t=h/e$, where $\rho$ is the geometric Picard number and $h$ is the height. Choose reciprocal representatives $\alpha_i$ and put
\[
\Lambda_X=\{u\in\Z^m: \alpha_1^{u_1}\cdots\alpha_m^{u_m}\in\mu_\infty\}.
\]
Theorem~\ref{thm:slope} identifies $\Lambda_X$ with the saturated integer kernel of a signed Newton matrix. Changing the representatives or their order acts on the kernel by signed coordinate permutations. We classify these kernels together with the possible values of $t$ and construct spectra realizing the entries of the classification.

\begin{maintheorem}[Integral normal forms]\label{main:classification}
For every separated finite-height K3 spectrum in any characteristic, the relation lattice is zero or one of the 26 nonzero types in Theorem~\ref{thm:allreal165}, up to signed coordinate permutation, with the stated restrictions on $t$. The numbers of nonzero types in each half-degree are
\begin{center}\small
\begin{tabular}{@{}c*{11}{r}@{}}
\toprule
$m$&1&2&3&4&5&6&7&8&9&10&Total\\\midrule
Types&0&0&1&1&1&4&1&4&5&9&26\\
\bottomrule
\end{tabular}
\end{center}
For each prime $p\ge7$ we realize every listed type and allowed height, including each permitted multiplicity $e$, over a finite extension of $\F_p$. The sole additional local condition in this range is $p\equiv2,3\pmod5$ for the conference lattice at height ten. The zero lattice occurs for all admissible $m,e,t$.
\end{maintheorem}

\paragraph{When six factors suffice.}
For a finite-height surface, the only entries in the classification that require integral generators of length greater than six have rank one and $m\ge7$. In particular, if $t=h/e$ is odd, then the equivalences in Theorem~\ref{cor:universal165} hold with $10$ replaced throughout by $6$ (Corollary~\ref{cor:six}). This applies to every K3 surface of odd finite height.

\paragraph{Two generation problems.}
Two entries at $m=10$ and $h=5$ illustrate why the full lattice matters. The lattices $\mathcal B_5$ and $D_4$ both have rank four. Their least generating lengths over $\Z$ are four and six, respectively, whereas their largest Graver degrees are six and twelve. The distinction comes from cancellation. An algebraic contraction removes a reciprocal pair, while products of monomials add exponents coordinate by coordinate.

\begin{maintheorem}[Optimal generation bounds]\label{main:bounds}
For a separated finite-height K3 spectrum of half-degree $m$, the relation lattice is generated over $\Z$ by vectors of $\ell^1$-length at most $m\le10$. Every Graver basis element has length at most twelve. Hence the geometric Tate subalgebra of the symmetric algebra of the transcendental realization is generated in degrees at most twelve. The same degree bound holds for ordered Tate tensors under external products, factor permutations and factorwise endomorphisms preserving the eigenspaces. Both uniform bounds, ten and twelve, are attained on K3 spectra in each characteristic $p\ge7$.
\end{maintheorem}

The optimality statements concern arithmetic generation. The rank-one lattice $\Z\mathbf1\subset\Z^{10}$ attains the first bound, and $D_4$ attains the second. For $D_4$ the sixth-power test applies even though some monomials require degree twelve under the operations in Theorem~\ref{main:bounds}. Neither example gives a lower bound on the number of factors needed for a geometric test.

\paragraph{Relation to previous work.}
Milne's regularity criterion \cite[Theorem~5.4(a)]{MilneRegular2019} and the treatment of neat K3 surfaces by Ito, Ito and Koshikawa \cite[Proposition~5.3]{IIKHodge} give the all-powers result when $\Lambda_X=0$. This includes the cases $h=e$ or $m\le2$. Their Example~5.10 gives a non-neat surface with $m=3$ and $h=2$. In the complex setting, Varesco \cite[Theorem~2.16 of the arXiv version]{VarescoPowers} describes Hodge tensors for K3 surfaces with totally real endomorphism field using tensors of degree two and exceptional classes. Over a finite field, the degrees to be examined here depend on the integral Frobenius relations.

For abelian varieties, Dupuy, Kedlaya and Zureick-Brown \cite[Proposition~3.1, Remark~3.4, Lemma~3.24 and Theorem~3.25]{DKZAngle2024} describe the valuation kernel and give effective bounds for its integral generators. We also use their sign-character decomposition. Related work includes \cite{TankeevPrime1984,LenstraZarhin1993,ZarhinLowDim2015} and the weighted permutation representations of Arango-Pi\~neros, Frengley and Vemulapalli \cite{AFVWeighted2024,AFVExceptional2025}. In the K3 setting the slope restrictions and local Galois action allow us to determine the individual lattices. For the converse, we construct CM numbers with the required local orbits and apply Ito's realization theorem \cite[Theorem~1.3]{ItoRealization}, building on Taelman \cite{Taelman}.

Zarhin \cite[Theorems~1.4, 1.8 and 1.10--1.11]{ZarhinBound2022} gives a finite test for the existence of exotic Tate classes on abelian self-products and, over a sufficiently large ground field, a bound for generation by products. See also the correction to Proposition~6.6 in \cite{ZarhinBoundCorr2025}. An exotic class can itself be algebraic. The question in Theorem~\ref{cor:universal165} is whether the cycle-class map is surjective.

For a different reduction in the abelian setting, Milne \cite[Theorem~8.6]{MilneAIM} takes as hypothesis the Tate conjecture in codimension two for \emph{all} abelian varieties over $\overline{\F}_p$. His recent account \cite[Theorem~3.1]{MilneAbelian2026} discusses the full Tate conjecture for abelian varieties over finite fields. Here the only hypothesis to be tested concerns the given surface $X$, and the passage from a symmetric tensor on $X^b$ to an ordered one is what allows the alternative test on $X^{[b]}$ (Corollary~\ref{uni:finite}).

The combinatorial ingredients include signed graphs, Graver bases and completion \cite{ZaslavskySigned1982,Graver1975,Pottier1996,Hemmecke2004}. Several degree profiles follow from classical results on flows, cuts and primitive graph walks \cite{BacherHarpeNagnibeda1997,BackmanBakerYuen2019,ReyesTatakisThoma2012}. We discuss the connection with Chen's work on signed tensions before Theorem~\ref{uni:polygon313}.

\paragraph{Guide to the proofs.}
Theorem~\ref{cor:universal165} uses only the necessary part of the classification and the upper bound for integral generation. The constructions of CM fields and the Graver computations can be read separately.
\begin{center}\small
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}p{.32\linewidth}p{.64\linewidth}@{}}
\toprule
Result & Main steps \\
\midrule
Theorem~\ref{cor:universal165} and Corollary~\ref{cor:six} &
Theorem~\ref{uni:words} and Corollary~\ref{uni:finite} turn the integral bounds of Section~\ref{sec:complete165} into geometric tests.\\
Theorem~\ref{main:classification}, necessity &
Theorem~\ref{thm:slope} and Lemma~\ref{uni:proj313} reduce the problem to signed orbits. Theorem~\ref{thm:allreal165} collects the cases. Appendices~\ref{sec:rank12audit157} and~\ref{sec:audit165} detail the finite searches.\\
Theorem~\ref{main:classification}, realization &
Local orbits give CM numbers as in Lemma~\ref{lem:orbit161}. Ito's theorem \cite[Theorem~1.3]{ItoRealization} realizes their spectra up to powering.\\
Theorem~\ref{main:bounds} &
Corollary~\ref{cor:lengthtenA} gives the integral bound. Theorem~\ref{thm:graver166} and Corollary~\ref{cor:conformal166} give the conformal bound. Section~\ref{sec:witnesses} exhibits both extremes.\\
\bottomrule
\end{tabular}
\end{center}

\section{Frobenius spectra and relation lattices}\label{sec:setup}
Let $k=\F_q$, $q=p^a$, and let $X/k$ be a K3 surface of finite height $h$. Fix $\ell\ne p$ and write $\rho=\rk\NS(X_{\bar k})$. Let
\begin{equation}\label{eq:V}
V_\ell=\left(\NS(X_{\bar k})\tensor\Q_\ell\right)^\perp
\subset H^2_{\et}(X_{\bar k},\Q_\ell(1)).
\end{equation}
The geometric N\'eron--Severi subspace is Frobenius-stable even if not all its divisor classes are defined over $k$. When convenient, a finite extension can be used to make these divisor classes rational. On $V_\ell$ let $F$ denote the normalized geometric Frobenius. It is semisimple \cite[Corollary~1.10]{DeligneK31981}; its eigenvalues have complex absolute value one. By the divisor Tate theorem (also a consequence of \cite{IIK}), $V_\ell$ is the summand with non-torsion eigenvalues. The spectral structure is given in all characteristics by \cite[Theorem~1]{Taelman}, with the earlier result for $p\ge5$ in \cite[Proposition~3.2]{YuYui}:
\begin{equation}\label{eq:charpoly}
\det(T-F\mid V_\ell)=Q(T)^e,
\qquad \deg Q=2m,\qquad 2me=22-\rho,
\end{equation}
with $Q\in\Q[T]$ irreducible and $e\mid h$. Since the geometric Picard number is positive and $22-\rho=2me$ is even, $me\le10$. Finite extensions do not change the geometric Tate conjecture; for the sections on relation lattices we consequently work, when necessary, over a finite extension on which distinct roots of $Q$ have ratios that are not roots of unity. This is achieved by replacing $F$ by a suitable positive power and reidentifying the irreducible factor. All of the quantities $m,e,t$ used in the classification refer to the resulting separated spectrum; a finite extension can change $m$ and $e$, but not the height or the geometric Picard number. See also \cite[Example~5.11 of the arXiv version]{IIKHodge} for a Kummer example of this change.

The roots of $Q$ can be labeled
\begin{equation}\label{eq:roots}
\alpha_1,\alpha_1^{-1},\ldots,\alpha_m,\alpha_m^{-1}.
\end{equation}
Here the inverse is induced by complex conjugation; in particular, $E=\Q(\alpha_1)$ is a CM field, and the distinct roots are pairwise distinct modulo multiplication by roots of unity.

Put
\[
t=\frac{h}{e}\in\{1,\ldots,m\}.
\]
Let $L/\Q$ be a Galois splitting field of $Q$. For every prime $\mathfrak P$ of $L$ above $p$, normalize its additive valuation by $v_{\mathfrak P}(q)=1$, and set
\begin{equation}\label{eq:matrix}
M_X=(h\,v_{\mathfrak P}(\alpha_i))_{\mathfrak P\mid p,\;1\le i\le m}.
\end{equation}
The Newton slopes of a finite-height K3 surface are $-1/h,0,1/h$ in the Tate-twisted second cohomology, with multiplicities $h,22-2h,h$. Since each distinct root in~\eqref{eq:charpoly} has multiplicity $e$, each row of $M_X$ lies in $\{-1,0,1\}^m$ and has precisely $t$ nonzero entries. Conjugation sends each entry to its negative.

The valuation construction is the K3 specialization of the integer-kernel criterion of \cite[Proposition~3.1 and Remark~3.4]{DKZAngle2024}. Here the K3 slope restriction gives entries in $\{0,\pm1\}$ and constant row weight $t$. We recall the proof; the new task below is the classification of these kernels.

\begin{definition}
The \emph{Frobenius relation lattice} of $X$ is
\begin{equation}\label{eq:lattice}
\Lambda_X=\left\{u=(u_i)\in\Z^m:\prod_{i=1}^m\alpha_i^{u_i}\in\mu_\infty\right\}.
\end{equation}
\end{definition}

\begin{theorem}[Slope-matrix criterion]\label{thm:slope}
With the above normalization,
\[
\Lambda_X=\ker_{\Z}M_X.
\]
In particular $\Lambda_X=0$ if and only if $M_X$ has full column rank over $\Q$.
\end{theorem}
\begin{proof}
A root of unity has valuation zero everywhere, so the inclusion $\Lambda_X\subseteq\ker M_X$ follows. Conversely, let $u\in\ker M_X$ and put $\beta=\prod_i\alpha_i^{u_i}$. The normalized roots are $p$-units, since the unnormalized roots are algebraic integers dividing powers of $q$ in the usual valuation sense. Thus $\beta$ is a unit at every finite place not above $p$; the matrix equation shows that it is also a unit at every place above $p$. Hence $\beta$ is an algebraic unit. Each complex embedding sends every $\alpha_i$ to a complex number of absolute value one, and therefore $|\sigma(\beta)|=1$ for all $\sigma$. Kronecker's theorem implies $\beta\in\mu_\infty$.
\end{proof}

\begin{theorem}[Pairwise generation principle; cf. \cite{MilneRegular2019,IIKHodge}]\label{thm:pairgen}
If $\Lambda_X=0$, then the rational Tate conjecture holds for $X^n$ for every $n\ge1$ and for every finite extension of $k$.
\end{theorem}
\begin{proof}
Apply Theorem~\ref{uni:words} with the empty relation generating set. The required reciprocal pair spaces and projectors are algebraic by \cite{IIK}, and Lemma~\ref{uni:retract} gives the assertion over every field of invariance.
\end{proof}

\begin{remark}
The assertion that all Tate classes are generated by degree-two tensors is a statement about the \emph{geometric} Tate algebra after permitting finite extensions, not about the strict fixed vectors for one prescribed Frobenius power. This distinction is essential when products of eigenvalues are nontrivial roots of unity.
\end{remark}

\begin{remark}[Relation with the regular-Frobenius criterion of Milne]
Yu--Yui \cite[Remark~3.7]{YuYui} already observed the regular-Frobenius implication for irreducible transcendental spectra. Milne's regular-Frobenius theorem for motives, applied to $K3$
surfaces, also implies the all-powers Tate conjecture when the
normalized Frobenius generates the full norm-one torus
\cite[Theorems~0.1 and 5.4]{MilneRegular2019}.
The hypothesis $\Lambda_X=0$ is an explicit form of this regularity
condition for the separated transcendental spectrum. It is also equivalent to neatness in \cite[Definition~5.1 of the arXiv version]{IIKHodge}: the rank of the group generated by the normalized roots is $m-\rk\Lambda_X$, and further powering of a separated spectrum changes neither this rank nor $m$. Theorem~\ref{thm:pairgen} recovers the Tate assertion of their Proposition~5.3.

\end{remark}

\subsection{Local transitivity and CM norms}\label{sec:local}
The uniqueness of the negative-slope local factor is part of Taelman's theorem \cite[Theorem~1]{Taelman}. We record its consequences for the two local degrees.
\begin{theorem}[Uniqueness of the nonzero-slope local factors]\label{thm:uniqueplace}
For the finite-height K3 surface $X$ in Section~\ref{sec:setup},
there is exactly one $p$-adic place $\mathfrak P_-$ of
$E=\Q(\alpha)$ with $v_{\mathfrak P_-}(\alpha)<0$ and exactly
one with $v_{\mathfrak P_+}(\alpha)>0$. They satisfy
\[
\mathfrak P_+=\overline{\mathfrak P}_-,\qquad
[E_{\mathfrak P_-}:\Q_p]=[E_{\mathfrak P_+}:\Q_p]=t=\frac he,
\]
and, with $v(q)=1$,
\[
v_{\mathfrak P_-}(\alpha)=-\frac1h,\qquad
v_{\mathfrak P_+}(\alpha)=\frac1h.
\]
At every other place above $p$ the valuation of $\alpha$ is zero.
In particular $\mathfrak P_-\ne\mathfrak P_+$.
\end{theorem}
\begin{proof}
Taelman's Theorem~1 \cite{Taelman} gives a unique irreducible factor with negative Newton slope. By reciprocity there is likewise a unique irreducible factor with opposite slope. Thus exactly one irreducible factor of $Q$ over $\Q_p$ has roots of negative valuation. This is the factor corresponding to $\mathfrak P_-$. The negative slope is $-1/h$ with multiplicity $h$, so $e[E_{\mathfrak P_-}:\Q_p]=h$. Complex conjugation exchanges $\alpha$ and $\alpha^{-1}$, hence exchanges the negative and positive local factors, giving $\mathfrak P_+$ and the same degree. The only remaining slope is zero.
\end{proof}

\begin{theorem}[The real local factor and the absolute-degree obstruction]
\label{thm:realplaceindex}
Let $k=\F_{p^a}$ and keep $Q(T)^e$, $E=\Q(\alpha)$,
 $h$, and $t=h/e$ as above. Put
 $F=E^+=\Q(\gamma)$ with $\gamma=\alpha+\alpha^{-1}$.
 Let $\mathfrak f=\mathfrak P_-\cap F$.
 Then the two distinguished places $\mathfrak P_-$ and
 $\mathfrak P_+$ are the two places over $\mathfrak f$;
 in particular
 \begin{equation}\label{eq:real_local_iso}
 E_{\mathfrak P_-}\simeq F_{\mathfrak f},\qquad
 [F_{\mathfrak f}:\Q_p]=t,\qquad
 v_p(\gamma)=-\frac{a}{h}.
 \end{equation}
 The field $F$ has no other $p$-adic place at which
 $v_p(\gamma)<0$. If $f_-$ denotes the residue degree of
 $F_{\mathfrak f}/\Q_p$, then
 \begin{equation}\label{eq:efdividesa}
 \boxed{\ e f_-\mid a.\ }
 \end{equation}
 In particular, $e\mid a$. Hence, over a prime field
 $k=\F_p$, the transcendental Frobenius polynomial is
 irreducible over $\Q$ (that is, $e=1$), and the
 distinguished real local field is totally ramified of degree
 $h$. If $a$ is coprime to $h$, the same conclusions hold.
\end{theorem}
\begin{proof}
The CM involution sends $\mathfrak P_-$ to the distinct
 place $\mathfrak P_+$ and fixes $F$ pointwise. Hence these
 two distinct places lie above the same $\mathfrak f$,
 and the quadratic algebra $E\otimes_FF_{\mathfrak f}$ splits
 as $F_{\mathfrak f}\times F_{\mathfrak f}$. This proves
 the local isomorphism and its degree statement.
 Since $v_p(\alpha)=-a/h<0$ at $\mathfrak P_-$,
 one has $v_p(\alpha+\alpha^{-1})=-a/h$. At every other
 place of $F$ above $p$, both conjugate roots are $p$-adic units,
 so their sum has nonnegative valuation.

 Let $e_-$ be the ramification index of $F_{\mathfrak f}$.
 The value group of $F_{\mathfrak f}$ is $e_-^{-1}\Z$;
 thus $h\mid a e_-$. But
 $e_-f_-=[F_{\mathfrak f}:\Q_p]=h/e$, and therefore
 $e e_-f_-\mid a e_-$. Cancellation gives $e f_-\mid a$.
 For $a=1$, this forces $e=f_-=1$ and $e_-=h$.
 If $\gcd(a,h)=1$, the same divisibility and $f_-\mid h$
 yield $e=f_-=1$.
\end{proof}

The preceding argument uses the characteristic polynomial over the field $\F_{p^a}$ under consideration, before any further extension to separate the spectrum. The prime-field irreducibility assertion for $p\ge5$ is already in Yu--Yui \cite[Corollary~3.6, proof]{YuYui}; the preceding calculation records the residue-degree divisibility for arbitrary $a$.

\begin{theorem}[Local norm criterion for every CM subfield]\label{thm:CMnormhigher}
Let $K\subseteq E$ be any CM subfield, with no restriction on
$[K:\Q]$, and put
\[
\beta_K=N_{E/K}(\alpha),\qquad
\mathfrak p_-=\mathfrak P_-\cap K,\qquad
\mathfrak p_+=\overline{\mathfrak p}_-.
\]
Then
\begin{equation}\label{eq:generalCMcriterion}
\boxed{\beta_K\in\muinf\quad\Longleftrightarrow\quad
\mathfrak p_-=\mathfrak p_+.}
\end{equation}
If these primes are distinct, put
$d_K=[K_{\mathfrak p_-}:\Q_p]$. The only nonzero
$p$-adic valuations of $\beta_K$, normalized by $v(q)=1$, are
\begin{equation}\label{eq:higherCMvaluations}
 v_{\mathfrak p_-}(\beta_K)=-\frac1{e d_K},\qquad
 v_{\mathfrak p_+}(\beta_K)=\frac1{e d_K}.
\end{equation}
In particular, if $\beta_K$ is torsion, then
\begin{equation}\label{eq:localdegdivides}
[K_{\mathfrak p_-}:\Q_p]\text{ is even and divides }t;
\qquad 2\mid t.
\end{equation}
\end{theorem}
\begin{proof}
At each $p$-adic place $\mathfrak p$ of $K$, the normalized
valuation of the relative norm is
\[
v_{\mathfrak p}(N_{E/K}\alpha)
 =\sum_{\mathfrak P\mid\mathfrak p}
 [E_{\mathfrak P}:K_{\mathfrak p}]
 v_{\mathfrak P}(\alpha).
\]
By Theorem~\ref{thm:uniqueplace}, only $\mathfrak P_-$ and
$\mathfrak P_+$ can contribute. If they restrict to distinct
places of $K$, their local degrees over $K$ are
$t/d_K$, and their contributions give
$\mp(t/d_K)/h=\mp1/(ed_K)$, respectively.
Hence the norm is not a root of unity.

If both restrict to the same place, their contributions cancel,
and every other place has valuation zero. The norm is therefore a
unit at every finite place, because $\alpha$ is already a unit
away from $p$. Each complex conjugate of $\beta_K$ has absolute
value one; Kronecker's theorem shows that it is a root of unity.
This proves~\eqref{eq:generalCMcriterion} and
\eqref{eq:higherCMvaluations}.

Finally, in the torsion case, complex conjugation preserves
$\mathfrak p_-$ and acts nontrivially on the local field
$K_{\mathfrak p_-}$; its fixed field is the completion of
$K^+$ at the underlying place. Consequently
$[K_{\mathfrak p_-}:\Q_p]$ is even. The inclusion
$K_{\mathfrak p_-}\hookrightarrow E_{\mathfrak P_-}$
shows that this local degree divides
$[E_{\mathfrak P_-}:\Q_p]=t$.
\end{proof}

\begin{theorem}[Quadratic CM norm principle in arbitrary rank]\label{thm:localnorm}
Let $X/\F_q$ be a finite-height K3 surface. Retain the notation
$Q(T)^e$, $E=\Q(\alpha)$, and $t=h/e$ from Section~\ref{sec:setup},
and let $K\subset E$ be an imaginary quadratic field. Put
$\beta=N_{E/K}(\alpha)$.
Then
\begin{equation}\label{eq:localsplit}
\beta\in\mu_\infty
\quad\Longleftrightarrow\quad
p\text{ does not split in }K.
\end{equation}
More precisely, if $p$ splits as $\mathfrak p\bar{\mathfrak p}$ in $K$,
then, after interchanging the two primes if necessary, the valuations
normalized by $v(q)=1$ satisfy
\begin{equation}\label{eq:exactvals}
v_{\mathfrak p}(\beta)=-\frac1e,
\qquad
v_{\bar{\mathfrak p}}(\beta)=\frac1e.
\end{equation}
\end{theorem}
\begin{proof}
If $K$ is imaginary quadratic, the restriction of the unique
negative-slope place of $E$ to $K$ is fixed by conjugation exactly
when $p$ does not split in $K$. Hence the torsion equivalence is
Theorem~\ref{thm:CMnormhigher}. If $p$ splits, both local factors
of $K$ have degree one over $\Q_p$, so
\eqref{eq:higherCMvaluations} gives the stated $\pm1/e$ formula.
\end{proof}

\begin{corollary}[Parity obstruction and root-of-unity bound]\label{cor:paritynorm}
With the hypotheses of Theorem~\ref{thm:localnorm}, if $p$ does not
split in $K$, then $t=h/e$ is even. In this case
\[
\beta\in\mu(K),\qquad
\ord(\beta)\in\{1,2,3,4,6\}.
\]
In particular, if $t$ is odd, every imaginary quadratic subfield of
$E$ must split at $p$.
\end{corollary}
\begin{proof}
The embeddings $E\hookrightarrow\C$ which fix a chosen embedding of
$K$ select exactly one from each reciprocal pair of roots of $Q$.
Thus the norm relation $N_{E/K}(\alpha)\in\mu_\infty$ has an exponent
vector with all $m$ entries equal to $\pm1$. By
Theorem~\ref{thm:slope}, every slope row is orthogonal to this vector.
As every row has exactly $t$ nonzero entries in $\{\pm1\}$, their
signed sum can vanish only if $t$ is even. Finally the group of roots
of unity in an imaginary quadratic number field has order $2$, $4$,
or $6$, proving the order bound.
\end{proof}

\section{Tensor generation and finite detection}\label{sec:words}
A relation may be the difference of two shorter relations even when the associated monomial has no corresponding factorization. For CM abelian varieties, Hazama \cite[Corollary~7.14.1 and Remark~7.15]{HazamaCM} discusses a reduction to codimension two and the obstruction to decomposing a relation with nonnegative coefficients. A related contraction by cup product and pushforward appears in \cite[Proposition~2.6, equation~(2.6)]{OpenAICM}, where one passes through auxiliary CM factors. For a K3 surface we can carry out all the contractions on powers of $X$ itself.

Work over a finite extension of the ground field and a coefficient field splitting Frobenius as needed. The transcendental projector is algebraic. Indeed, subtract the unit, point and N\'eron--Severi projectors from the diagonal, using the nondegenerate divisor pairing. Composing this projector with a polynomial in Frobenius gives each spectral projector on $V_\ell$. The perfect Poincar\'e pairing identifies
\[
 V_\lambda\otimes V_{\lambda^{-1}}\simeq \End(V_\lambda).
\]
Normalized Frobenius fixes the entire pair space. The square Tate theorem \cite[Theorem~1.5]{IIK} therefore supplies the pair tensors for insertion and the matrix units for acting separately in each slot. Cup product followed by integration supplies the contraction. These identities are required only on cohomology.

\begin{unifiedlemma}[Descent and algebraic retractions]\label{uni:retract}
Let $P$ be smooth projective over a finite field, and let $U$ be a Frobenius-stable cohomological summand cut out by an algebraic projector. A class in the geometric algebraic image of $U$ which is fixed over $k$ is in the algebraic image over $k$, provided the projector is defined over $k$. More generally the same conclusion applies to a class in the full cohomology without any projector. Suppose $i:U\to W$, $r:W\to U$ are induced by algebraic correspondences, with the required twists, and $ri=1$. Then on every tensor construction obtained by tensor products, permutation projectors and Tate twists, an invariant class of $U$ is algebraic if its image under $i$ is algebraic. One can combine such retractions on any finite list. The corresponding assertion for Hodge classes holds for algebraic retractions in characteristic zero.
\end{unifiedlemma}
\begin{proof}
For finite-field descent, spread the finitely many cycles and correspondences to a common finite extension $k'/k$. The class of the normalized pushforward is the average of the Galois translates, and therefore is the original fixed class. This works with scalar-extended cycle classes by linearity. Tensoring $ri=1$ gives the identity on each tensor product; permutations commute with tensor powers of the same maps. Thus applying the retraction to a representing cycle produces the required class. Composition, products and rational linear combinations of algebraic correspondences are algebraic. For Hodge structures the identical retraction argument uses preservation of Hodge type. No Chow-level inverse is required for a cohomological identity.
\end{proof}

\begin{unifiedtheorem}[Integer and conformal generation of reciprocal words]\label{uni:words}
Consider a finite list of separated reciprocal spectra in normalized degree two, with all labels non-torsion and with a perfect pairing between opposite eigenspaces within each factor. Assume that the entire reciprocal pair spaces and the factorwise spectral projectors are algebraic (in the scalar span), and that all other slots are already algebraic. For K3 surfaces these hypotheses follow from the square Tate theorem \cite[Theorem~1.5, codimension two]{IIK} and divisor, unit and point classes. More generally the argument applies to selected middle-degree summands having the same pairing, with the treatment of any other slots supplied separately.
Index the coordinates by both the factor type and the reciprocal pair within that type, even if different varieties have coincident eigenvalues. For the chosen reciprocal labels $\alpha_j^{\pm1}$, let
\[
 J=\Z^m,\qquad \Lambda=\{u\in J:\prod_j\alpha_j^{u_j}\in\muinf\}.
\]
For $u\in\Lambda$, let $P(u)$ be the full minimal ordered word space, with exactly $|u_j|$ occurrences of the sign of $u_j$ and no opposite pairs, in all orders of the specified factor types. Then:
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item For every word of index $u$ (signed occurrence differences), its full algebraicity is equivalent to that of $P(u)$, using insertion and removal of reciprocal pairs. The set of relation indices $u\in\Lambda$ with full algebraicity is an additive monoid; the argument does not imply closure under negation at a split auxiliary prime.
\item If $S$ generates $\Lambda$ as an integer group, algebraicity of $P(s)$ and $P(-s)$ for all $s\in S$ is equivalent to algebraicity of every geometric Tate word. If $S$ generates $\Lambda$ as a monoid, it suffices to test $S$. No division by an integer relation is used.
\item With only external products, permutations and label-preserving factorwise maps, the indecomposable nonzero-index multidegrees are exactly the conformally indecomposable relations (the Graver basis); zero-index atoms are reciprocal pairs. This is a sharp statement about formal word generation, not a necessary lower bound for arbitrary algebraic-cycle constructions.
\end{enumerate}
\end{unifiedtheorem}
\begin{proof}
Work over splitting coefficients. Removing a reciprocal pair by cup product and integration is an algebraic contraction. For any prescribed pure tensor in the shorter word, one may choose the cancelled pair with pairing one, because the longer word is assumed fully algebraic. Insertion uses algebraic pure pair tensors. These arguments establish (i), and adding two indices by external product followed by cancellation proves monoid closure. For (ii), express the desired index as a sum of signed generators. Choose the vectors in the generator words to give the desired uncontracted factors and dual vectors of pairing one in every cancelled pair. Permute slots and contract. This produces every pure tensor, irrespective of multiplicities. Restore reciprocal pairs and the known algebraic slots. Scalar extension of the cycle-class image is exact over a field: if its quotient in the Tate space vanishes after extension to splitting coefficients, it already vanishes over $\Q_\ell$. Lemma~\ref{uni:retract} then gives descent to the field of invariance. For (iii), a minimal word has no opposite signs in a coordinate. Every product decomposition is therefore a conformal decomposition of its index. Conversely such a decomposition partitions its actual slots. The process of splitting a conformally decomposable vector terminates by decreasing $\ell^1$-length; this is the Graver generation property. A word containing a reciprocal pair has a degree-two factor, and only the pair itself is an atom of index zero. The argument is on multidegrees, so it applies to both symmetric monomials and ordered words. It makes no assertion that the Chow ring is a monomial algebra.
\end{proof}

\begin{unifiedcorollary}[Finite middle-degree detection]\label{uni:finite}
Let $b\ge1$. For a finite-height K3 spectrum, suppose $\Lambda$ is generated by relations of length at most $b$. Geometric rational Tate in codimension $b$ on $X^b$, or in codimension $b$ on $X^{[b]}$, is equivalent to all-self-power geometric Tate at the same auxiliary prime. The converse includes every codimension. For a supersingular K3 surface the same equivalences hold without the relation hypothesis.
\end{unifiedcorollary}
\begin{proof}
In the supersingular case the geometric Picard rank is $22$ by the divisor Tate theorem (see \cite[Remark~1.6(3)]{IIK}); all cohomology of every power is algebraic by K\"unneth, and the Hilbert statement follows from the motivic decomposition below.

Suppose now that the height is finite. Work over a finite extension with split divisor classes and over a coefficient field splitting the spectrum. For each signed lattice generator, let $d$ be its length, with $1\le d\le b$. If middle-degree Tate holds on $X^b$, pad its minimal ordered word by $b-d$ copies of an ample divisor class $H$. This gives a geometric Tate class in normalized middle degree on $X^b$. Contracting the added slots against the algebraic class $H/\deg(H^2)$ recovers the original word. Do this for both signs and all pure tensors of each generator.

For the Hilbert-scheme implication use the rational de Cataldo--Migliorini motivic decomposition \cite[Theorem~6.2.1 and Remark~6.2.2]{deCataldoMigliorini}. The partition $(1^b)$ has length $b$, no degree shift or Tate twist, and contributes the $S_b$-invariant part of the cohomology of $X^b$. The inclusion and retraction are induced by rational algebraic correspondences. Thus middle-degree Tate on $X^{[b]}$ gives algebraicity of every symmetric geometric Tate class in middle degree on $X^b$.

To recover an ordered generator word, choose a nonzero vector for each distinct signed label, use the same vector for every repeated occurrence of that label, and pad with copies of $H$ as above. Write $v=v_1\otimes\cdots\otimes v_b$ for the resulting tensor. The distinct signed transcendental labels and the divisor summand are separated by algebraic projectors, since no transcendental label is torsion. If the corresponding multiplicities (including the padding label when present) are $a_1,\ldots,a_j$, and $P_i$ is the projector onto the prescribed summand in slot $i$, then
\[
 (P_1\otimes\cdots\otimes P_b)\frac{1}{b!}\sum_{\sigma\in S_b}\sigma v
 =\frac{\prod_{k=1}^{j}a_k!}{b!}\,v.
\]
Only the permutations that preserve every label survive, and all of them give the same tensor. The coefficient is nonzero in characteristic zero. Contracting the padding and applying the independent eigenspace matrix units furnished by the square Tate theorem recovers every pure tensor in the prescribed order, even for $e>1$. Thus both signs of each generator are algebraic in this case as well. Theorem~\ref{uni:words} and the K\"unneth decomposition, including the algebraic unit, divisor and point slots, give geometric Tate in every codimension on every power.

Conversely, all-powers Tate implies the middle-degree test on $X^b$ directly and that on $X^{[b]}$ by the full motivic decomposition: the summand indexed by a partition of length $d$ is an algebraic direct summand of the cohomology of $X^d$, shifted in degree by $2(b-d)$ and with the corresponding twist. Finally, scalar descent is exact and Lemma~\ref{uni:retract} gives descent to each field of invariance. The finitely many generating packets can all be made invariant over a common finite extension killing their phases; the tests themselves are geometric, not strict tests over the original field.
\end{proof}

\section{Binary codes and transitive Galois actions}\label{sec:codes}
Reduction of $M_X$ modulo two gives a binary code
\begin{equation}\label{eq:slopecode}
C_X=\operatorname{rowspan}_{\F_2}(\overline M_X)\le\F_2^m.
\end{equation}
The Galois group permutes the columns of this matrix modulo two and acts transitively on the $m$ reciprocal pairs.

The binary code attached to the sign kernel of the Galois action below is the signed-permutation code used in \cite[Sections~2.2 and 3]{DKZAngle2024}; the reduction of the K3 Newton rows gives a second code. The parity tests are specializations of the slope-vector and finite-group representation arguments to the K3 row weights. The case $t=1$ is the known neatness criterion $h=e$ (\cite[Proposition~5.7 of the arXiv version]{IIKHodge}). For the prime-degree and almost-ordinary antecedents to (iii) and (iv), see \cite{TankeevPrime1984,LenstraZarhin1993} and \cite[Corollaries~3.6--3.7]{DKZAngle2024}.

\begin{theorem}[Parity criteria]\label{thm:parity}
Each of the following conditions implies $\Lambda_X=0$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $t=1$;
\item $m$ is a power of $2$ and $t$ is odd;
\item $m$ is an odd prime and $t$ is odd;
\item $m$ is even and $t=m-1$.
\end{enumerate}
Consequently the Tate conjecture holds for all self-powers in each case.
\end{theorem}
\begin{proof}
For (i), every row is a signed standard basis vector; transitivity supplies all coordinates.

For (ii), let $G\le S_m$ be the transitive permutation image of the Galois group and $P$ a Sylow $2$-subgroup of $G$. Since $m$ is a power of two, $P$ acts transitively on the coordinates. If $C_X^\perp\ne0$, then its set of nonzero vectors has odd cardinality, so the action of the $2$-group $P$ fixes a nonzero vector. A vector fixed by a transitive permutation group is the all-ones vector $\mathbf1$. But every row of $\overline M_X$ has odd weight $t$, so $\mathbf1\notin C_X^\perp$, contradiction. Thus $C_X=\F_2^m$.

For (iii), write $m=r$ for an odd prime and consider the signed action of $\Gal(L/\Q)$ on the reciprocal pairs. Cauchy's theorem gives an element of order $r$ whose underlying permutation is an $r$-cycle. Because a signed $r$-cycle of order $r$ has total sign $+1$, changing representatives $\alpha_i\leftrightarrow\alpha_i^{-1}$ makes this element act as a plain cyclic shift. The rational permutation module decomposes as the sum of the trivial module and the irreducible $\Q(\zeta_r)$-module:
\[
\Q^r=\Q\mathbf1\oplus\left\{(x_i):\sum_i x_i=0\right\}.
\]
The rational row space $W$ of $M_X$ is stable under this element and is therefore one of $0$, the two proper summands, or all of $\Q^r$. It is not contained in the augmentation module because every row has an odd number of entries in $\{\pm1\}$. It cannot be $\Q\mathbf1$, since then $\mathbf e_i-\mathbf e_j$ would be in the relation lattice, contrary to the normalization of distinct roots. Thus $W=\Q^r$.

For (iv), reduction modulo two gives every row $\mathbf1+\mathbf e_i$, with $i$ varying over all coordinates by transitivity. These rows form $I_m+J_m$. In characteristic two and for even $m$, $(I_m+J_m)^2=I_m$, so the matrix is invertible.
\end{proof}

There is a second, independent code extracted directly from the Galois group. Let $G=\Gal(L/\Q)$ and let $N$ be the kernel of its permutation action on the $m$ reciprocal pairs. Then $N$ embeds into $(\Z/2\Z)^m$. If $g(\alpha_i)=\alpha_i^{(-1)^{c_i(g)}}$, put
\[
C_G=\{(c_i(g))_{i=1}^m:g\in N\}\le\F_2^m.
\]
We use the convention that the zero code has minimum distance $+\infty$.

The following is the singleton-block case of the sign-character decomposition in \cite[Lemmas~3.10--3.11]{DKZAngle2024}.
\begin{theorem}[Dual-distance criterion]\label{thm:dual}
If $d(C_G^\perp)\ge3$, then $\Lambda_X=0$. In particular, the rational Tate conjecture holds for all powers of $X$.
\end{theorem}
\begin{proof}
The condition excludes equality of any two coordinate characters $\chi_i:N\to\{\pm1\}$, $\chi_i(g)=(-1)^{c_i(g)}$: equality would produce the weight-two vector $\mathbf e_i+\mathbf e_j\in C_G^\perp$. Since $N$ is elementary abelian, its character idempotent
\[
P_i=\frac1{|N|}\sum_{g\in N}\chi_i(g)g\in\Q[N]
\]
acts on $\Q^m$ as coordinate projection onto $\Q\mathbf e_i$. The rational row space $W$ of $M_X$ is $N$-stable. Every coordinate occurs nontrivially in some row by transitivity. Applying $P_i$ therefore shows $\mathbf e_i\in W$ for every $i$. Thus $W=\Q^m$.
\end{proof}

\begin{remark}
The code criterion is sufficient, not necessary. In particular, $d(C_G^\perp)=2$ does not itself prove that an exceptional Tate class exists. The code keeps only the sign subgroup, while $M_X$ also uses the Newton slopes.
\end{remark}

\begin{theorem}[Irreducible signed cycle]\label{thm:fullcycle}
Suppose that $m$ is a power of two. If the Galois group of $Q$
contains an element acting as a single $2m$-cycle on all roots of
$Q$, then $\Lambda_X=0$. Consequently the rational geometric Tate
conjecture holds for $X^n$ for every $n\ge1$, regardless of
$t=h/e$.
\end{theorem}
\begin{proof}
The Galois action commutes with the involution
$\alpha\mapsto\alpha^{-1}$. A $2m$-cycle $g$ has centralizer,
on the $2m$ roots, equal to the cyclic group it generates; its
unique nonidentity fixed-point-free involution is $g^m$.
Hence inversion acts as $g^m$. On the $m$ reciprocal pairs, $g$
acts as a signed $m$-cycle with sign product $-1$.
Its characteristic and minimal polynomials on the rational
signed-permutation module $U=\Q^m$ are therefore both $T^m+1$.
When $m$ is a power of two,
$T^m+1=\Phi_{2m}(T)$ is irreducible over $\Q$.
Thus $U$ is irreducible as a $\Q[\langle g\rangle]$-module.
The row space $W$ of $M_X$ is invariant under this signed Galois
action and is nonzero since $h>0$. It must therefore equal $U$.
Theorem~\ref{thm:slope} gives $\Lambda_X=0$.
\end{proof}

\begin{corollary}[An auxiliary-prime irreducibility certificate]\label{cor:modprime}
Assume $m$ is a power of two. If there is a rational prime
$r\ne p$, not dividing the denominators or discriminant of
$Q(T)$, for which the reduction of $Q(T)$ modulo $r$ is
irreducible of degree $2m$, then all self-powers of $X$ satisfy
the rational geometric Tate conjecture.
In particular this applies to the degree-eight transcendental
factor of a K3 surface with $\rho=14$ and $e=1$.
\end{corollary}
\begin{proof}
The Dedekind--Frobenius factorization theorem supplies an element
of the Galois group whose cycle type agrees with the degrees of
the irreducible factors of $Q$ modulo $r$, hence a full
$2m$-cycle. Apply Theorem~\ref{thm:fullcycle}.
\end{proof}

\begin{remark}
This certificate uses factorization at an auxiliary prime,
not at the characteristic prime $p$, and it is only sufficient.
Its advantage is that it avoids the splitting field, the
Newton-slope matrix, and the search for CM subfields.
\end{remark}

\section{Newton rows of weight two and signed graphs}\label{sec:graph}
Suppose throughout this section that $t=h/e=2$. Every row of $M_X$ has exactly two nonzero entries. From a row $\eps_i\mathbf e_i+\eps_j\mathbf e_j$, form an edge on $\{i,j\}$ with sign $s_{ij}=-\eps_i\eps_j$. Multiple edges are permitted. Denote the resulting signed multigraph by $\Gamma_X$.

A connected component of a signed graph is \emph{balanced} if the product of its edge signs along every closed walk is $+1$. With the usual convention, a pair of parallel edges of opposite signs is already an unbalanced cycle.

Switching, balance and the rational incidence-rank criterion are classical signed-graph theory; see \cite[Section~8B]{ZaslavskySigned1982}. The following results use these facts and record the integral row lattices and Smith invariants in the form needed for the K3 classification. The constant component size and the exclusion of small balanced components use the spectral hypotheses.

\begin{theorem}[Signed-graph classification]\label{thm:graph}
For $t=2$ exactly one of the following alternatives holds:
\begin{enumerate}[label=\textup{(\alph*)}]
\item Every connected component of $\Gamma_X$ is unbalanced and $\Lambda_X=0$.
\item Every connected component is balanced. These components have a common size $b\ge3$; writing $m=bc$, there are primitive vectors $v_1,\ldots,v_c$, with disjoint supports equal to the component vertex sets and with entries $\pm1$ on their supports, such that
\begin{equation}\label{eq:latticegraph}
\Lambda_X=\bigoplus_{j=1}^{c}\Z v_j.
\end{equation}
\end{enumerate}
\end{theorem}
\begin{proof}
Apply the signed-incidence lattice calculation in Theorem~\ref{thm:signed_smith129}. A balanced component has, after switching, kernel $\Z\mathbf1_b$; an unbalanced component has zero kernel. Signed Galois transitivity permutes the components and preserves balancedness, so all have the same type and size. Separation excludes balanced components of sizes one and two, which would give a root of unity or a root-of-unity ratio between distinct reciprocal roots. Undo the switching to obtain the stated signed generators.
\end{proof}

\begin{theorem}[Integral signed-incidence lattice and Smith form]
\label{thm:signed_smith129}
Let $t=h/e=2$, and let $M_X$ be the integral signed Newton
matrix.  Consider any connected component $B$ of $\Gamma_X$
with $b$ vertices, and write $M_B$ for the submatrix consisting
of its edge rows and its $b$ columns.
After multiplying individual columns by signs, the following
statements hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $B$ is balanced, then
\[
 \operatorname{row}_{\Z}(M_B)=
 A_{b-1}:=\{x\in\Z^b:\sum_{i=1}^b x_i=0\},
\]
$\rk_{\Q}M_B=b-1$, and its nonzero Smith invariants
are all $1$ (there are $b-1$ of them).
\item If $B$ is unbalanced, then
\[
 \operatorname{row}_{\Z}(M_B)=
 D_b:=\{x\in\Z^b:\sum_{i=1}^b x_i\equiv0\pmod2\},
\]
$\rk_{\Q}M_B=b$, and the Smith invariants are
$1$ with multiplicity $b-1$, followed by one $2$.
\item In either case the reduction of the row span modulo $2$
is the even-weight code
\[
 \operatorname{row}_{\F_2}(\overline{M}_B)
   =\{x\in\F_2^b:\sum_i x_i=0\},
 \qquad\rk_{\F_2}\overline M_B=b-1.
\]
\end{enumerate}
For a graph with connected components $B_1,\ldots,B_c$, the
integral row lattice is the direct sum of these component lattices,
and the binary code is the direct sum of their even-weight codes.
In particular no Smith invariant of a weight-two Newton matrix exceeds $2$.
\end{theorem}
\begin{proof}
Multiplying a row by $-1$ does not change its row lattice.
Choose a spanning tree of the underlying connected multigraph
on $B$.  Starting at a root vertex, choose column signs so that
every oriented tree-edge row becomes $\mathbf e_i-\mathbf e_j$.
The rows of a tree then form an integral basis of $A_{b-1}$:
for each vertex the unique tree path to the root produces
$\mathbf e_i-\mathbf e_{\rm root}$ by summing oriented edges.
Thus the tree rows generate $A_{b-1}$, and all further edge rows
are either $\pm(\mathbf e_i-\mathbf e_j)$ or
$\pm(\mathbf e_i+\mathbf e_j)$.

If $B$ is balanced, every edge can be switched to the
difference form; this is the spanning-tree criterion for
balancedness.  Thus the complete row lattice is $A_{b-1}$.
If $B$ is unbalanced, at least one non-tree edge has the sum form.
Modulo $A_{b-1}$, this row is $2\mathbf e_i$, because
$\mathbf e_i+\mathbf e_j=2\mathbf e_i-(\mathbf e_i-\mathbf e_j)$.
All rows have even coordinate sum, so the complete lattice is
$A_{b-1}+2\Z\mathbf e_i=D_b$.
The quotients of $\Z^b$ by these row lattices are respectively
$\Z$ and $\Z/2\Z$; these presentations give the stated
Smith forms, including their ranks.
Finally, every signed edge row reduces modulo two to
$\mathbf e_i+\mathbf e_j$.  The tree rows generate the
binary even-weight code, and no edge can leave this code.
Disjoint component supports give direct sums.
\end{proof}

\begin{theorem}[Finite-degree obstruction]\label{thm:finiteobs}
Assume $t=2$ and $\Lambda_X\ne0$, with component size $b$ as in Theorem~\ref{thm:graph}. Then $X^n$ satisfies the rational geometric Tate conjecture for $1\le n<b$. Moreover, the following assertions are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
\item the geometric Tate conjecture holds for $X^b$;
\item it holds for every $X^n$, $n\ge1$.
\end{enumerate}
\end{theorem}
\begin{proof}
After splitting the coefficients, it suffices to consider pure tensors of eigenvectors in $V_\ell^{\tensor n}$. Subtract for each $i$ the number of factors from the $\alpha_i^{-1}$-eigenspace from those from the $\alpha_i$-eigenspace. The result is $u\in\Z^m$, with $\|u\|_1\le n$. If the tensor is geometrically Tate, then $u\in\Lambda_X$. Equation~\eqref{eq:latticegraph} implies that every nonzero such vector has $\ell^1$-norm at least $b$, proving the first assertion by pairwise generation. For general $n$, split the unmatched eigenfactors of $u=\sum a_jv_j$ into packets realizing $v_j$ or $-v_j$, each of length $b$. The remaining factors can be paired into reciprocal eigenspaces. If all $b$-fold Tate tensors are algebraic, the packets and the reciprocal pairs are algebraic, and so is their product. K\"unneth decomposition and descent finish the proof.
\end{proof}

The graph construction also has a number-field interpretation. For a CM subfield $K\subset E=\Q(\alpha_1)$, the relative norm $N_{E/K}(\alpha_1)$ is a product of the eigenvalues corresponding to the embeddings of $E$ that fix $K$.

\begin{theorem}[CM subfield criterion for $t=2$]\label{thm:cmnorm}
Assume $t=2$. Then $\Lambda_X\ne0$ if and only if there exists a proper CM subfield $K\subsetneq E$ for which
\[
N_{E/K}(\alpha_1)\in\mu_\infty.
\]
More precisely, for every balanced component $B$ of size $b$ and every $i\in B$, put $E_i=\Q(\alpha_i)$. There is a CM subfield $K_B\subsetneq E_i$ such that
\[
N_{E_i/K_B}(\alpha_i)\in\mu_\infty,\qquad
[K_B:\Q]=2m/b,\qquad [E_i:K_B]=b.
\]
\end{theorem}
\begin{proof}
Suppose $\Lambda_X\ne0$. By Theorem~\ref{thm:graph} all components are balanced. Fix any one of them, say $B$, and take $i\in B$. Normalize its primitive relation $v_B$ by $(v_B)_i=1$. The setwise stabilizer $H_B$ of $B$ in $G=\Gal(L/\Q)$ acts on $\Q v_B$ by a sign character $\chi_B$. Put $J_B=\ker\chi_B$ and $K_B=L^{J_B}$. The kernel is independent of the sign chosen for $v_B$. Complex conjugation is central in $G$ and acts as $-1$ on this line. Hence $K_B$ is CM and $[H_B:J_B]=2$. Transitivity on components gives $[G:H_B]=m/b$.

Every automorphism fixing $\alpha_i$ preserves $B$ and fixes the normalized vector $v_B$. Thus $G_{\alpha_i}\subset J_B$, which gives $K_B\subset E_i$ and the asserted degrees. Since $b\ge3$, the inclusion is proper. The group $H_B$ is transitive on $B$. An element carrying $i$ to $j\in B$ may be composed with complex conjugation to make it fix $v_B$. The $J_B$-orbit of $\alpha_i$ is therefore precisely the set of $\alpha_j^{(v_B)_j}$ for $j\in B$, and
\[
 N_{E_i/K_B}(\alpha_i)=\prod_{j\in B}\alpha_j^{(v_B)_j}\in\mu_\infty.
\]
Taking $i=1$ gives the assertion for $E$. More generally, $g\in G$ carries $J_B$ to $J_{gB}$ by conjugation and $K_B$ to $K_{gB}$, so the construction is compatible with relabeling.

Conversely let $K\subsetneq E$ be CM with torsion relative norm. The embeddings of $E$ fixing a chosen complex embedding of $K$ contain no pair of mutually complex-conjugate embeddings, since conjugation is nontrivial on $K$. Thus the relative norm gives a nonzero relation vector with coefficients in $\{-1,0,1\}$, and $\Lambda_X\ne0$.
\end{proof}

\begin{corollary}
If $t=2$ and $E$ has no proper CM subfield, the Tate conjecture holds for all self-powers of $X$.
\end{corollary}

\begin{theorem}[Primitive Galois action for $t=2$]\label{thm:primitive}
Suppose that $t=2$, and that the Galois group of $Q$ acts
\emph{primitively} on the $m$ reciprocal pairs of roots. Then
\[
\Lambda_X\ne0
\quad\Longleftrightarrow\quad
\text{$E$ contains an imaginary quadratic field $K$ in which $p$ does not split}.
\]
If no such field exists, the Tate conjecture holds for all self-powers
of $X$.
\end{theorem}
\begin{proof}
The connected components of the signed graph $\Gamma_X$ form a
system of imprimitivity for the permutation action. A primitive
action admits only one component or $m$ singleton components; the
latter is impossible because every slope row has two nonzero entries.
Thus the graph is connected. In the nonzero-lattice case,
Theorem~\ref{thm:cmnorm} produces a CM field of degree
$2m/b=2$, hence an imaginary quadratic field, with torsion relative
norm. Theorem~\ref{thm:localnorm} identifies its torsion norm
condition with nonsplitting of $p$. Conversely any such field has
torsion relative norm by the same theorem, hence gives a nonzero
lattice relation.
\end{proof}

\subsection{The four-coordinate case}\label{sec:rank14}
\begin{theorem}[Four-coordinate dichotomy]\label{thm:rank8}
For a separated spectrum with $m=4$, one has
\begin{equation}\label{eq:rank8dichotomy}
\Lambda_X=0\quad\text{or}\quad
\Lambda_X=\Z(\eps_1,\eps_2,\eps_3,\eps_4),\quad \eps_i\in\{\pm1\}.
\end{equation}
The second possibility requires $t\in\{2,4\}$. In particular, $X^3$ satisfies geometric rational Tate.
\end{theorem}
\begin{proof}
For odd $t$ the binary parity criterion applies. For $t=2$ the signed-graph classification gives either zero kernel or a full-support sign vector, since balanced components have equal size at least three. For $t=4$ all row entries are signs. If the row rank were at most two, two of the four columns of an independent row basis would coincide up to sign (there are at most two projective sign classes). This violates separation. Thus a nonzero saturated kernel has rank one, and its primitive generator has equal absolute coordinates by signed transitivity. They must all be one. The minimum nonzero length is four, so below that degree only reciprocal pairs occur.
\end{proof}

\section{Low-rank and graph normal forms}\label{sec:prime155}
\subsection{Odd prime half-degrees and a uniform rank-one criterion}

Use the separated spectrum $Q^e$ and the notation of Section~\ref{sec:setup}:
$\deg Q=2m$, $t=h/e$, and $2me=22-\rho$.  Write $G$ for the signed
permutation group on the $m$ reciprocal pairs, $W$ for the rational row
space of $M_X$, and $L_0=W^\perp=\Lambda_X\otimes\Q$.  The signed
permutation action preserves the usual positive definite dot product.
Every coordinate occurs nontrivially in $W$, and separation implies that
$\Lambda_X$ contains no nonzero vector of $\ell^1$-norm at most two.

The prime-cycle argument is the integral specialization of Tankeev's rank restriction, as presented in \cite[Corollary~3.6]{DKZAngle2024}; saturation and separation identify the kernel.
\begin{theorem}[Odd prime half-degree dichotomy]\label{thm:prime155}
If $m$ is an odd prime, then either $\Lambda_X=0$, or, after changing the
reciprocal representatives, $\Lambda_X=\Z(1,\ldots,1)$.
In the second case $t$ is even.  Thus the previously known odd-$t$ result
is part of a complete classification of the possible lattices in prime
half-degree.
\end{theorem}
\begin{proof}
Transitivity implies $m\mid |G|$.  An element of order $m$ exists by
Cauchy's theorem, and its permutation on reciprocal pairs is nontrivial:
the kernel of the permutation action is a $2$-group.  It is consequently
an $m$-cycle.  The product of its signs is $+1$ since its order is odd.
Changing representatives makes it an ordinary cyclic permutation.
Its rational permutation representation is multiplicity-free with two
nonisomorphic simple modules, the trivial line and the augmentation
module (minimal polynomials $T-1$ and $\Phi_m(T)$).  Hence its invariant
subspace $W$ is either zero, the trivial line, the augmentation module,
or the whole space.  The first case is impossible since $t>0$; the
trivial line would give $e_i-e_j\in\Lambda_X$, impossible by separation.
The other two cases give precisely the asserted kernels.  In the
nonzero case every row has coordinate sum zero and has $t$ nonzero
entries in $\{\pm1\}$, so $t$ is even.
\end{proof}

\begin{proposition}[Rank-one norm field in arbitrary degree]
\label{prop:norm155}
Suppose $m\ge3$ and $\Lambda_X$ has rank one.  Then a change of
representatives makes it $\Z(1,\ldots,1)$.  There is a unique imaginary
quadratic field $K\subset E=\Q(\alpha)$ such that
$N_{E/K}(\alpha)$ is torsion.  The prime $p$ does not split in $K$,
$t$ is even, and $E=E^+K$.  Conversely, an imaginary quadratic subfield
in which $p$ does not split yields a full-support relation.  In any
setting where the only possible relation ranks are zero and one, this
is an exact arithmetic test for exceptionality.
\end{proposition}
\begin{proof}
The saturated integral kernel has a primitive generator $v$.  The
signed permutation group preserves the line $\Q v$, hence acts on
$v$ by a sign.  Transitivity makes all absolute coordinate values
identical and nonzero; primitivity makes them one.  Use this generator
to choose the reciprocal representatives.  Its stabilizing sign
character has complex conjugation acting as $-1$.  The fixed field
of the kernel of that character is imaginary quadratic.  The stabilizer
of a selected root lies in the character kernel, so this field is
contained in $E$.  The character kernel has orbit precisely the $m$
chosen representatives: an automorphism taking one chosen representative
to another must preserve the relation's signs.  Their product is the
relative norm and is torsion.  Any other imaginary quadratic torsion
norm yields another full-support sign vector and hence the same sign
character, proving uniqueness.  The local norm theorem
(Theorem~\ref{thm:localnorm}) gives the nonsplitting assertion and its
converse.  The decomposition $E=E^+K$ follows from degrees, and the
parity follows from a row sum zero as above.
\end{proof}

\subsection{Integral cut and cycle lattices}\label{sec:graphs156}
For $s\ge4$ set $m=\binom{s}{2}$, orient the complete-graph edges by increasing vertex labels, and put $e_{ji}=-e_{ij}$. Write
\[
 \partial:\Z^m\to\Z^s,\qquad \partial e_{ij}=e_j-e_i,
 \qquad \mathcal Z_s=\ker_\Z\partial,\quad \mathcal B_s=\partial^t\Z^s.
\]
These are the cycle and cut lattices with the ordinary edge-coordinate pairing. The vertex action of $S_s$ acts on oriented edges by signed permutations.
\begin{lemma}[Orbits and minimum generators]\label{lem:graphspan156}
The rational span of the orbit of any directed simple $h$-cycle ($3\le h\le s$) is $\mathcal Z_s\otimes\Q$, and that of an oriented full star is $\mathcal B_s\otimes\Q$. Their integral orthogonal complements are respectively $\mathcal B_s$ and $\mathcal Z_s$. The cycle lattice has rank $m-s+1$, is generated by oriented triangles and has minimum nonzero $\ell^1$-norm three with $2\binom{s}{3}$ minimizers. The cut lattice has rank $s-1$, is generated by full stars and has minimum nonzero norm $s-1$ with $2s$ minimizers.
\end{lemma}
\begin{proof}
All cycles are in $\ker\partial$. In the orbit span of an $h$-cycle, apply the sign-averaging idempotent of $S_3$ permuting three consecutive vertices of the cycle. The sign subspace of edge space is exactly their triangle line: every other edge has an odd permutation fixing its oriented basis vector, while the sign subspace on the three internal edges is the triangle line. The original cycle pairs with this triangle by three for $h=3$ and by two otherwise. The projection is nonzero, and permuting vertices gives all triangles. For integral generation, subtract triangles through vertex 1 to remove every edge away from 1; a circulation supported on the remaining tree is zero. The star vectors are the columns of $\partial^t$ up to sign. The incidence rank is $s-1$. Orthogonality to the triangles gives $x_{ij}=a_j-a_i$, with integer potential $a_1=0$, $a_j=x_{1j}$ if $x$ is integral. This proves the integral complement assertion; the other complement is immediate from the transpose identity.

A nonzero circulation has support containing a cycle, since a forest has a leaf with nonzero boundary. Its norm is at least three, with equality exactly for oriented triangles. For a nonconstant integral potential $a$, put $n_k=\#\{i:a_i\le k\}$. Then
\[
 \sum_{i<j}|a_i-a_j|=\sum_{k=\min a_i}^{\max a_i-1}n_k(s-n_k)\ge s-1.
\]
Equality requires range one and a singleton cut. The ranks and counts follow.
\end{proof}

\subsection{Realization of full-support and graph relations}
The half-degree-three, height-two non-neat case was already realized in \cite[Example~5.10 of the arXiv version]{IIKHodge}. The following construction prescribes the quadratic norm field and realizes the full-support relation in the larger range of half-degrees and heights.

\begin{theorem}[Prescribed quadratic norm field and full-support spectra]
\label{thm:exist155}
Let $p\ge5$, $3\le m\le10$, and $2\le h\le m$ be even.
Fix an imaginary quadratic field $K$ in which $p$ does not split.
There exist infinitely many distinct CM fields $E=FK$ of degree $2m$
with $F$ totally real, $\Gal(F^{\rm gal}/\Q)=S_m$, and numbers
$\alpha\in E$ such that, for a suitable power $q$ of $p$, their
reciprocal polynomials satisfy all of Ito's realization conditions
with $e=1$ and height $h$.  Moreover
\[
 N_{E/K}(\alpha)=1,\qquad \Lambda(\alpha)=\Z(1,\ldots,1),
\]
and all $2m$ conjugates are distinct modulo roots of unity.
Consequently some finite extension of $\F_p$ carries a K3 surface of
geometric Picard number $22-2m$ and height $h$ having exactly this
Frobenius relation lattice, with relative norm one over its actual
field of definition.  Its first pure transcendental exceptional sector
is already Frobenius-fixed there and has dimension $2\cdot m!$.
\end{theorem}
\begin{proof}
Let $K_p=K\otimes\Q_p$, a quadratic field.  Choose a finite extension
$L/K_p$ of degree $h/2$, for instance the unramified extension.  It has
$[L:\Q_p]=h$.  A totally real degree-$m$ field $F$ can be constructed
with local algebra
\[
 F\otimes\Q_p\simeq L\times\Q_p^{m-h}
\]
and Galois closure group $S_m$.  Here are details of the simultaneous
choice.  Use a local monic separable irreducible polynomial for $L$
and multiply by $m-h$ distinct linear factors with no common roots.
Krasner's lemma and Hensel's lemma make this prescribed local algebra
an open condition on the coefficients.  At the real place choose a
polynomial with $m$ distinct real roots, again an open condition.
At a new auxiliary prime $s\ne p$ impose Eisenstein conditions on a
monic degree-$m$ polynomial.  At two further sufficiently large
primes impose separable residue factorizations of types $(m-1,1)$
and $(2,1^{m-2})$.  Such finite-field factorizations exist; weak
approximation of the coefficients over $\Q$ satisfies all these
conditions simultaneously.  Eisenstein irreducibility gives a
transitive Galois group.  The $(m-1)$-cycle makes this group
two-transitive (the stabilizer of its fixed point is transitive on
the others), and the transposition then forces all transpositions,
hence $S_m$.  The Eisenstein condition also forces ramification at
$s$.

Set $E=FK$.  The real Galois closure of $F$ is disjoint from $K$;
thus $E$ is CM and its normal closure has group $S_m\times C_2$.
At the distinguished $p$-adic factor of $F$, the extension by $K$
splits because $K_p\subset L$.  Consequently there are two conjugate
primes $P,\bar P$ of $E$, each of local degree $h$, lying over that
factor.  Choose a positive integer $N$ for which the ideal $P^N$ is
principal, say $(\pi)=P^N$.  Set $\alpha_0=\bar\pi/\pi$.
Then $\alpha_0\bar\alpha_0=1$, all its conjugates have complex
absolute value one, and it is a unit away from $P,\bar P$.  If $e_P$
is the ramification index at $P$, its valuations (with $v_p(p)=1$)
at these two primes are $-N/e_P,+N/e_P$.  Take
$q_0=p^{hN/e_P}$, an integer power since $e_P\mid h$.  These are exactly
the slopes $\mp1/h$ normalized by $q_0$; all other slopes are zero.
The norm $N_{E/K}(\alpha_0)$ has no finite valuations, since the two
nonzero contributions at the same prime of $K$ cancel, and has all
archimedean absolute values one.  It is therefore a root of unity
by Kronecker's theorem.  Raising $\alpha_0$ and $q_0$ to its order
produces $\alpha,q$ with norm exactly one and unchanged normalized
slopes.

Before assuming $\alpha$ generates $E$, index its embedding values
by the two orientations of $K$ and the $m$ embeddings of $F$.  At
a fixed prime of the normal closure the signed row has $h$ nonzero
entries and sum zero: the local fields at $P,\bar P$ both have degree
$h$, with equal contributions to the $K$ block because their
restrictions to $K$ coincide.  In particular $h/2$ entries are $+1$
and $h/2$ entries are $-1$.  The $S_m$ action on the embeddings
supplies all permutations of this nonconstant row.  Their rational
span is the augmentation space: subtract a row from its transposition
with unequal entries to obtain a nonzero multiple of $e_i-e_j$,
and permute the coordinates.  The saturated kernel is precisely
$\Z(1,\ldots,1)$.  The valuation/Kronecker argument of
Theorem~\ref{thm:slope} applies to these embedding values even before
separation is known.  Since $m\ge3$, the kernel contains no nonzero
vector of norm at most two, so none of the embedding values is
torsion and no two have torsion quotient.  Thus $\alpha$ generates
$E$ and its characteristic polynomial is irreducible of degree $2m$.

Its coefficients are $p$-integral away from $p$, its complex roots
lie on the unit circle, and it is reciprocal.  The two conjugate
local primes of degree $h$ supply the entire negative and positive
slope factors, respectively, and the negative factor is irreducible
because $\alpha$ generates $E$ also after completion at $P$.
This verifies Condition 1.1 of Ito~\cite{ItoRealization}.  His
Theorem 1.3 applies when $p\ge7$, and when $p=5,m\le9$.  For the last
case $p=5,m=10$, the field discriminant is a square: the splitting
group on the $2m$ embeddings consists of duplicated permutations
and the simultaneous interchange of $m$ reciprocal pairs; both
are even for even $m$.  The polynomial discriminant is therefore a
square, and its square class equals that of the field discriminant.
The additional square-discriminant alternative in Ito's theorem
applies.  It realizes the power spectrum for some extension exponent
and preserves the specified Picard rank and height (Ito's Remark 1.4).
All eigenvalue ratios remain separated, and the norm-one relation
and its full lattice survive powering.  The two signed full-support relations give $2\cdot m!$ ordered tensors in the first exceptional degree, all fixed by Frobenius.

For infinitude, choose $s$ in the Eisenstein construction outside
the finite ramification sets of $K$ and all previously constructed
fields $E$.  Since $F$, hence $E$, ramifies at $s$, this gives a new
CM field each time.
\end{proof}

\begin{theorem}[Actual higher-rank and odd-height exceptional K3 spectra]\label{thm:graphreal156}
Take $s=4,p\ge5$ or $s=5,p\ge7$, and $m=\binom{s}{2}$. There exist infinitely many distinct CM Frobenius fields of degree $2m$ and separated spectra realized on K3 surfaces over finite extensions of $\F_p$, with $e=1$, geometric Picard number $22-2m$, and complete relation lattice:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\mathcal B_s$, for every height $3\le h\le s$;
\item $\mathcal Z_s$, for height $h=s-1$.
\end{enumerate}
The field has no quadratic subfield. All lattice relations can be chosen to have value one on the actual realized spectrum. The first nonzero-index pure transcendental Tate space has dimension $2s(s-1)!$ in degree $s-1$ in (i), and $12\binom{s}{3}$ in degree three in (ii).
\end{theorem}
\begin{proof}
Construct a totally real Galois extension $M/\Q$ with group $S_s$, unramified at $p$ and decomposition generator an $h$-cycle. For this, prescribe a monic degree-$s$ polynomial with distinct real roots and squarefree residue factorization $(h,1^{s-h})$ at $p$; impose Eisenstein at a fresh auxiliary prime and squarefree residue types $(s-1,1)$ and $(2,1^{s-2})$ at two other sufficiently large primes. Weak approximation satisfies these nonempty open conditions simultaneously. Eisenstein gives transitivity, the $(s-1)$-cycle gives double transitivity, and the transposition then gives $S_s$.

Fix an imaginary quadratic field $K_0$ split at $p$, e.g. $\Q(\sqrt{1-p})$. The compositum $L=MK_0$ is CM Galois with group $G=S_s\times\langle c\rangle$ where $c$ is complex conjugation. Let $G$ act on ordered pairs $(i,j)$, $i\ne j$, by vertex permutation and by reversal for $c$. The action is transitive and faithful (no vertex permutation reverses every ordered pair). Let $H$ stabilize $(1,2)$ and set $E=L^H$. Since $c$ is central and not in $H$, $E$ is CM of degree $s(s-1)$ with normal closure $L$. Its embeddings are the ordered pairs, reciprocal embeddings being related by reversal. A quadratic subfield would correspond to a nontrivial character of $G$ trivial on $H$. Every such character is a product of vertex permutation sign and the character of $\langle c\rangle$; since $H$ contains $((3\ 4),1)$ and $((1\ 2),c)$, both factors must be trivial. Thus $E$ has no quadratic subfield, including $K_0$.

The decomposition group at a chosen prime of $L$ over $p$ is generated by $(\tau,1)$ with $\tau$ an $h$-cycle, since $K_0$ is split and $M$ is unramified. Its orbits on embeddings index local factors of $E$, with local degree the orbit size. In (i) choose the orbit of consecutive edges around the $h$-cycle; in (ii) take the orbit of edges directed from the fixed vertex to the $s-1$ moving vertices. Both orbits have size $h$ and are disjoint from their reverses. The corresponding primes $P,\bar P$ of $E$ are distinct conjugates, each unramified and of local degree $h$.

Choose $N>0$ with $P^N=(\pi)$ and set $\alpha_0=\bar\pi/\pi$, $q_0=p^{hN}$. All complex conjugates of $\alpha_0$ have modulus one; its only nonzero normalized valuations are $-1/h,+1/h$ at $P,\bar P$. Index reciprocal pairs by unoriented edges. The signed slope row at the chosen prime is the chosen cycle or star up to overall sign, and all rows are its signed $G$-orbit. The valuation/Kronecker argument of Theorem~\ref{thm:slope} applies to all embedding values before separation is assumed, identifying their torsion relation lattice with the integral orthogonal complement. Lemma~\ref{lem:graphspan156} gives exactly the asserted lattice.

Its minimum norm is at least three; hence no embedding value is torsion and no distinct embedding values have torsion quotient, as either would give a nonzero relation of norm at most two. Thus $\alpha_0$ generates $E$. Raise $\alpha_0,q_0$ to the common exponent $|\mu(L)|$ to kill every torsion product without changing the field, separation, or normalized slopes. The reciprocal polynomial of the conjugates of the resulting $\alpha$ is rational, irreducible, integral away from $p$, and has the prescribed slopes and complex moduli. The negative-slope factor is irreducible, since it arises from the single local field $E_P=\Q_p(\alpha)$ of degree $h$. Ito's Condition 1.1 and Theorem 1.3 \cite{ItoRealization} now realize the spectrum up to powering in the specified characteristics, preserving $\rho=22-2m$, height $h$, field, lattice and all norm-one products. At the minimum relation length $d$, each minimum vector has $d$ entries equal to $\pm1$ and the rest zero, giving $d!$ ordered eigentensor lines. The counts follow from Lemma~\ref{lem:graphspan156} and descend to $\Ql$. For infinitude choose the auxiliary Eisenstein prime outside the ramification sets of all previously constructed normal closures and of $K_0$. It ramifies in $M$ and hence in the normal closure $L$ of $E$, giving a new field each time.
\end{proof}

\section{Half-degree six}\label{sec:rank12_157}
\begin{classlemma}[Maximal signed symmetry and the projector test]\label{uni:proj313}
Let $W\subset\Q^m$ be a rational row space of dimension $r>0$, let $P$
be its orthogonal projector, and put $\Lambda=W^\perp\cap\Z^m$.
Let $A(W)$ be the full signed coordinate-permutation stabilizer of $W$.
There exists an abstract signed Newton model of support size $t$ with
row space $W$ and separated roots (in the lattice sense of no nonzero
relation of length at most two) if and only if:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $A(W)$ is coordinate-transitive, and $P_{ii}=r/m$,
$|P_{ij}|<r/m$ for $i\ne j$;
\item some $w\in W\cap\{0,\pm1\}^m$ of weight $t$ has
$\operatorname{span}_{\Q} A(W)w=W$, and $\operatorname{Stab}_{A(W)}(w)$
is transitive on its support.
\end{enumerate}
Here an abstract model consists of a coordinate-transitive signed group
containing global reversal and such a row with a support-transitive
stabilizer subgroup. No number-field realization is asserted. Every
actual separated finite-height K3 spectrum gives such a model.
In this situation $m\le(3^r-1)/2$. For an independent matrix $B$ of
$r$ ternary basis rows one has $P=B^t(BB^t)^{-1}B$; the entire
integer relation lattice is recovered as $\ker_\Z B$.
\end{classlemma}
\begin{proof}
Any signed group preserving $W$ commutes with $P$. Transitivity makes
its diagonal constant, and its trace gives $r/m$. The projected unit
vectors $Pe_i$ have this common nonzero squared norm. Equality in the
absolute Cauchy--Schwarz bound for two different indices is equivalent
to $P(e_i\pm e_j)=0$. Together with the nonzero diagonal this is exactly
separation in lengths one and two. Enlarging the given group to $A(W)$
retains the spanning property and local support transitivity, because
both the larger orbit and the larger stabilizer act in the prescribed
space. Conversely take the group to be $A(W)$ and the local group to be
the full row stabilizer. Global reversal belongs to $A(W)$, so the group
is transitive on oriented letters as well. The support of the chosen
row, oriented by its signs, is one local orbit disjoint from its negative.
For actual spectra these hypotheses are the slope-matrix criterion and
the unique irreducible negative local factor of Theorem~\ref{thm:uniqueplace}.
Finally choose a basis of actual orbit rows. Its $m$ nonzero ternary
columns must be distinct up to sign, since proportional ternary columns
would be equal up to sign and violate separation. There are only
$(3^r-1)/2$ such classes. The Gram inverse gives the projector formula,
and the integer kernel is saturated by its definition.
\end{proof}

\begin{classlemma}[Repeated-pair lattice in arbitrary size]\label{uni:pairs313}
For $s\ge3$ put
$P_s=\{(a_1,a_1,\ldots,a_s,a_s):\sum_i a_i=0,\ a_i\in\Z\}$.
It has rank $s-1$, minimum length four, and is generated by its
$s(s-1)$ signed minimum vectors. Its maximal signed stabilizer is the
pair-permutation wreath group $S_2\wr S_s$ times global reversal. Its
orthogonal complement admits a spanning, support-transitive ternary
row exactly at weight $s$, with $2^{s+1}$ such rows.
\end{classlemma}
\begin{proof}
The coordinate forms on the zero-sum space are proportional up to sign
exactly within each repeated pair, since $s\ge3$. Any signed stabilizer
must permute these pairs, use the same sign inside a pair, and preserve
the zero-sum hyperplane. The last requirement forces all signs to agree.
Conversely these operations preserve the lattice. The orthogonal row
space consists of vectors with a common pair sum $c$. For ternary rows,
$c\in\{0,\pm1,\pm2\}$. If $c=0$ the orbit is contained in the pairwise
opposite space; if $|c|=2$ it is contained in the constant line. Neither
spans the row space, of dimension $s+1$. If $|c|=1$, each pair has one
nonzero entry of that sign. Independent pair swaps give the within-pair
differences, and one row adds the common-sum direction. Pair permutations
combined with suitable pair swaps act transitively on the support. There
are exactly $2\cdot2^s$ such rows. Finally the length of a relation is
$2\sum_i|a_i|$, so the minimum vectors are the ordered unit differences
on the $s$ block coordinates. They generate integrally and are also
precisely the conformal atoms.
\end{proof}

\subsection{The four integral normal forms}
Put $m=6$ and let $e=1$ initially. Up to signed permutations of the
coordinates define the following saturated lattices in $\Z^6$:
\begin{align*}
 L_1&=\Z(1,1,1,1,1,1),\\
 L_{2,3}&=\{(a,a,a,b,b,b):a,b\in\Z\},\\
 L_{2,4}&=\{(a,a,b,b,c,c):a,b,c\in\Z,\ a+b+c=0\},\\
 L_3&=\partial^t\Z^4,
\end{align*}
where $\partial$ is the oriented incidence matrix of $K_4$ as in
Section~\ref{sec:graphs156}. The subscripts distinguish ranks and,
for the two rank-two lattices, their minimum $\ell^1$-norms.

\begin{theorem}[Complete classification in half-degree six]
\label{thm:rank12class157}
For a separated spectrum with $m=6$, $e=1$, the entire relation lattice
is, up to signed permutation, one of the entries in the following table.
The necessary classification does not exclude the zero lattice at any height.
\begin{center}
\begin{tabular}{cl}
\toprule
$h$ & possible nonzero lattices\\
\midrule
1 & none\\
2 & $L_1,L_{2,3}$\\
3 & $L_{2,4},L_3$\\
4 & $L_1,L_{2,3},L_3$\\
5 & none\\
6 & $L_1$\\
\bottomrule
\end{tabular}
\end{center}
The conclusion is characteristic-independent under the spectral structure
of Section~\ref{sec:setup}. In particular no exceptionality of rank
at least four occurs in half-degree six.
\end{theorem}
\begin{proof}
Let $W=\operatorname{row}_{\Q}M_X$, $r=\dim W$, and $P_W$ be its
orthogonal projector. Lemma~\ref{uni:proj313} gives diagonal $r/6$,
$|(P_W)_{ij}|<r/6$ for distinct indices, and $r\ge2$.
The case $r=6$
is regular. If $r=5$, Proposition~\ref{prop:norm155} gives $L_1$ and
$t=h$ even. Heights $1$ and $5$ are regular by the parity criterion,
and height $2$ is exactly the signed-graph classification
(Theorem~\ref{thm:graph}): the component size is three or six.

It remains to consider $t\in\{3,4,6\}$, $2\le r\le4$. Switch signs and
permute coordinates so a distinguished slope row is
$w_0=(1^t,0^{6-t})$. Every row has support $t$. Choose an independent
basis of $r$ slope rows containing $w_0$; changing an entire row sign
has no effect on its span. The finite calculation below lists all
possible projectors of such row spaces satisfying the diagonal and
separation conditions. No assumption about the Galois group is imposed
in this step.

Write $B$ for the $r\times6$ basis matrix, $G=BB^t$, and
$d=\det G$. A singular $G$ is discarded. The integral matrix
$N=B^t\operatorname{adj}(G)B$ satisfies $P_W=N/d$. Test
$6N_{ii}=rd$ and $6|N_{ij}|<rd$ for $i\ne j$, then store the primitive
integer matrix $N/\gcd(N_{ij})$. This normalization uniquely determines
$P_W$ because $\Tr P_W=r$. The enumeration gives:
\begin{center}\small
\begin{tabular}{rrrrrl}
\toprule
$t$ & $r$ & bases tested & invertible & distinct $N_{\rm prim}$ & $\ker P_W\cap\Z^6$\\
\midrule
3&2&79&79&0&---\\
3&3&3081&3081&48&$L_3$\\
3&4&79079&78463&48&$L_{2,4}$\\
4&2&119&119&0&---\\
4&3&7021&7009&24&$L_3$\\
4&4&273819&270625&24&$L_{2,3}$\\
6&2&31&31&0&---\\
6&3&465&465&0&---\\
6&4&4495&4405&75&$L_{2,4}$\\
\bottomrule
\end{tabular}
\end{center}
For clarity, the matrices in each nonempty entry lie in a single
signed-permutation orbit. They can be checked against the following
three scaled orthogonal projectors onto the \emph{row} spaces:
\begin{align*}
 4P_{L_3^\perp}&=4I_6-\partial^t\partial,\\
 3P_{L_{2,3}^\perp}&=\operatorname{diag}(3I_3-J_3,3I_3-J_3),\\
 6P_{L_{2,4}^\perp}&=
 \begin{pmatrix}
 4&-2&1&1&1&1\\-2&4&1&1&1&1\\
 1&1&4&-2&1&1\\1&1&-2&4&1&1\\
 1&1&1&1&4&-2\\1&1&1&1&-2&4
 \end{pmatrix}.
\end{align*}
Here $J_3$ is the all-ones matrix. The first projector has the
same signed-permutation type as $\partial^t\partial$ (the planar
self-duality of $K_4$, exchanging cut and cycle spaces). Appendix~\ref{sec:rank12audit157} explains how to reproduce the enumeration. Every actual $W$ admits one of the tested bases.

Finally $L_{2,4}=P_3$ admits a spanning signed row only at weight
three by Lemma~\ref{uni:pairs313}; this eliminates the candidate at
$t=6$. The lattice in every
remaining case is the full integral kernel, not merely a finite-index
sublattice, by saturation. This proves the table.
\end{proof}

\subsection{Realization of the entire table}
We use the following principal-ideal construction (cf.~\cite{Taelman,ItoRealization,AFVExceptional2025}).
For a CM field $E$ of degree $2m$, choose a prime $P\ne\bar P$ above $p$
with local degree $t$, unramified in $E$. Principalize $P^N=(\pi)$.
Given an integer $e\ge1$ with $me\le10$, put $h=et$,
$\alpha=\bar\pi/\pi$ and $q=p^{hN}$. Its $q$-normalized valuations are
$-1/h,+1/h$ at $P,\bar P$ and zero otherwise. All conjugates are
archimedean unit numbers and integral outside $p$. If the integer
kernel of the orbit of its signed Newton row has minimum norm at least
three (or is zero), the Kronecker argument gives separation and
$\Q(\alpha)=E$. The distinct negative roots give one irreducible local
factor of degree $t$. Hence the spectrum with each conjugate repeated
$e$ times satisfies Ito's Condition 1.1. A common power of $\alpha,q$
kills every torsion relation without changing normalized valuations or
the field. Ito's realization theorem applies to our dimension-twelve
spectra for all $p\ge5$ (its half-degree, counting multiplicities, is
six). The resulting surface has height $h$, geometric Picard number
$22-2me$, and the same relation lattice and multiplicity.

\begin{theorem}[Sharpness of the half-degree-six classification]
\label{thm:rank12real157}
For every $p\ge5$, every entry of the table of
Theorem~\ref{thm:rank12class157}, including the regular case at each
height, is realized by an actual finite-height K3 surface over a finite
extension of $\F_p$. In particular the lattice $L_{2,4}$ occurs in
height three, with all its relations equal to one on the realized
Frobenius spectrum.
\end{theorem}
\begin{proof}
We give the required number fields and distinguished local orbits.
The preceding principalization construction then applies in all cases.

\emph{Regular spectra.} Choose a totally real sextic $F$ with normal
closure $M$ of group $S_6$, with local algebra at $p$ the product of an
unramified field of degree $h$ and $6-h$ rational factors. Existence
follows by weak approximation: prescribe that local separable algebra
by Krasner's lemma, six simple real roots, an auxiliary Eisenstein
condition and two auxiliary squarefree factorization types $(5,1)$ and
$(2,1^4)$, as in Theorem~\ref{thm:exist155}. This argument does not
require the linear factors at $p$ to have distinct residues. Choose
$b\in F$ totally positive, with $-b$ a square at the distinguished
place over $p$. At a rational auxiliary prime splitting completely
in $M$, impose odd valuation of $b$ at one prime of $F$, and valuation
zero at the other five. These open conditions are simultaneously
possible by weak approximation. The six conjugate squareclasses of
$-b$ are independent in $M^\times/M^{\times2}$: at any given prime of
$M$ over the auxiliary prime exactly one of the six conjugates has odd
valuation. Thus $E=F(\sqrt{-b})$ is CM and its normal closure has the
full signed permutation group $C_2^6\rtimes S_6$. The chosen local
place of $F$ splits in $E$, giving the required $P$. Independent sign
changes and transitivity make the orbit of every nonzero Newton row
span $\Q^6$. Hence the relation lattice is zero.

\emph{The rank-one and complete-graph cases.} Theorem~\ref{thm:exist155}
realizes $L_1$ at all three even heights. Theorem~\ref{thm:graphreal156}
with $s=4$ realizes $L_3$ at heights three and four (the cut and cycle
lattices are signed-permutation equivalent).

\emph{Two triple blocks in height two.} Choose a totally real cubic
$F_0$ of splitting group $S_3$ and unramified local type $(2,1)$ at
$p$. Choose a real quadratic field $R$ split at $p$ and disjoint from
the normal closure of $F_0$, and an imaginary quadratic field $K$
inert at $p$. These choices are possible by weak approximation,
including a new ramified prime for $R$. The CM field $E=F_0RK$ has
normal closure group $S_3\times C_2\times C_2$. Its reciprocal pairs
are indexed by the two embeddings of $R$ and three embeddings of
$F_0$. At $p$ the local decomposition generator acts as a transposition
on the cubic embeddings, trivially on $R$, and by conjugation on $K$.
A two-element orbit on the embeddings above the quadratic cubic factor
is disjoint from its conjugate. Choose this orbit for $P$. Its signed
row is a difference of two coordinates in one triple block; the full
orbit spans the direct sum of two $A_2$ rational spaces. This is
$L_{2,3}^\perp$.

\emph{Two triple blocks in height four.} Choose a cyclic quartic CM
field $K_0$, unramified and inert of degree four at $p$. Explicitly take
the quartic subfield of $\Q(\zeta_s)$ for a prime $s\equiv5\pmod8$
with $\left(\frac{s}{p}\right)=-1$. Such primes exist by Dirichlet,
and quadratic reciprocity makes $p$ a nonsquare modulo $s$.
The element $-1$ maps to the element of order two in the cyclic
quartic quotient, so the field is CM. Put $R=K_0^+$.

Choose a totally real cubic extension $F/R$ with unramified local
factor degrees $(2,1)$ over the unique place of $R$ at $p$. Impose an
auxiliary Eisenstein condition to make it irreducible. At the two
primes over a fresh rational prime split in $R$ (away from $2,3,p,s$),
impose respectively a product of a ramified quadratic and a linear
factor, and three distinct split linear factors. Such separable local
conditions and total reality at both real places are open and can be
satisfied by weak approximation. Let $M_1,M_2$ be the cubic splitting
fields over $R$ of this polynomial and of its $R/\Q$ conjugate.
They are $S_3$ extensions. At the selected first prime $M_1$ has a
transposition in inertia and $M_2$ is unramified. Every nontrivial
Galois quotient of $S_3$ detects a transposition, so $M_1\cap M_2=R$.
Their compositum $M$ is totally real, normal over $\Q$, with
$\Gal(M/R)=S_3\times S_3$. In particular $M\cap K_0=R$ because $K_0$
is quadratic imaginary over $R$. Consequently $E=FK_0$ is a CM
field of degree twelve, with two triple blocks of reciprocal pairs
and independent $S_3$ permutations in each block over $K_0$.
At $p$, the unramified quadratic local factor of $F/R$ has degree four
over $\Q_p$ and hence splits in $FK_0/F$. Choose one of its two
conjugate degree-four primes. The corresponding orbit of embeddings
meets each of the four embeddings of $K_0$ once, and its four
reciprocal pairs are distinct because the chosen prime and its
conjugate are distinct. Orient reciprocal representatives by a chosen
embedding of $K_0$ above each of the two embeddings of $R$. The row is
therefore a difference of two distinct coordinates in \emph{each}
triple block. Independent cubic permutations give every combination
of two such differences. Their rational span is the direct sum of the
two $A_2$ spaces (subtract rows differing only by reversal of one
difference). Thus the relation lattice is exactly $L_{2,3}$.

\emph{The new repeated-pair plane in height three.} Choose a totally
real $S_3$ cubic $F_0$ inert and unramified at $p$. Let $b\in F_0$ be
totally positive, a square at the place above $p$, with odd valuation
at precisely one of the three primes over a new rational prime
splitting completely in the normal closure of $F_0$, and zero
valuation at the other two. The same independent-squareclass
argument as in the regular case gives the full wreath group
$C_2^3\rtimes S_3$ for the normal closure of the totally real sextic
$F=F_0(\sqrt b)$. Its local algebra at $p$ consists of two unramified
cubics. Choose an imaginary quadratic field $K$ split at $p$;
$E=FK$ is CM of degree twelve, with normal closure group
$(C_2^3\rtimes S_3)\times C_2$. At a degree-three prime above $p$ the
signed Newton row, oriented by $K$, consists of one positive entry
in each of three pairs of coordinates. Its signed orbit consists of
all choices of one entry in each pair with a common sign. Their
rational span is exactly the four-dimensional space with equal
sums in the three pairs: differences between two choices span the
three pairwise-opposite directions, and one choice supplies the
fourth direction. The integral kernel is $L_{2,4}$. This construction
requires no torsion relative norm to a proper CM subfield (indeed
$t=3$ is odd, so Theorem~\ref{thm:CMnormhigher} rules out every such
norm). The descriptions above show that all four lattices have minimum norm at least three. The construction at the start of this subsection therefore applies in every case.
\end{proof}

\section{Rank-two relation lattices}\label{sec:uniform159}
\subsection{Small invariant subspaces and local transitivity}

Keep the notation of Section~\ref{sec:setup}: $m$ is the number of
reciprocal pairs of distinct, separated eigenvalues, $e$ is the
multiplicity, $t=h/e$, $G$ is the splitting group in its signed
permutation representation on $\Q^m$, and $M=M_X$ is the signed
Newton matrix. Write $\Lambda=\ker_\Z M$, $k_0=\rk\Lambda$ and
$r=m-k_0$. (Here $k_0$ denotes a rank, not the field of definition.)
For a finite-height K3 surface, $m\le10$: the projective surface has
at least one divisor class and its transcendental rank is even.
We use $\|\cdot\|_1$ and $\|\cdot\|_2$ for the usual norms on this
coordinate space. The rows of $M$ are a single signed $G$-orbit, with
$\pm1$ entries on precisely $t$ coordinates. Moreover, the stabilizer
of a row contains a decomposition group transitive on the support of
that row. Indeed the $t$ negative-slope roots form one irreducible
factor over $\Q_p$ by Theorem~\ref{thm:uniqueplace}; they are transitive
under the local Galois group, and their reciprocal-pair indices are
exactly the support. The local group fixes the signed valuation row
and acts transitively on these indices.

\begin{lemma}[Directions of the coordinate projections]
\label{lem:dirs159}
Let $U\subseteq\Q^m$ be a nonzero rational $G$-invariant subspace,
and let $P_U$ be its orthogonal projector. The nonzero vectors
$P_U e_i$ all have the same length, and their lines in $U$ form a
transitive set of $d$ directions, where $d\mid m$. Each direction
has $m/d$ coordinate indices. If $\dim U=j$, then $d\ge j$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For $j=1$, $U\cap\Z^m$ is generated by a full sign vector.
\item For $j=2$, $d$ divides one of $2,4,6$.
\item If $m=9$ and $j=2$ or $3$, then $d=3$.
If $m=10$ and $j=2$, then $d=2$; if $m=10$ and $j=3$,
no such subspace exists.
\end{enumerate}
\end{lemma}
\begin{proof}
The projector commutes with $G$. Signed coordinate transitivity
forces its diagonal entries to be $j/m$, and the projected
coordinate vectors span $U$. The directions are permuted transitively,
with equal fibre sizes. Collinear projected vectors, having equal
norms, agree up to sign. Thus after independent coordinate sign
changes, every vector of $U$ is constant on each of the $d$
blocks of coordinate indices. This identifies $U$ with a rational
subspace of $\Q^d$ on which the induced group acts by signed
permutations, transitively on the $d$ blocks.
For dimension one this gives (i). In dimension two the finite
image is a subgroup of the real orthogonal group of a positive
plane. Its rotation subgroup is cyclic of order $n$; rationality
of the representation restricts $n$ to $1,2,3,4,6$. Complex
conjugation induces $-I$, so $n=2,4,6$. The whole image is cyclic
or dihedral, and its action on lines factors through its quotient
by $\{I,-I\}$, whose order is $n/2$ or $n$. Orbit--stabilizer
proves (ii). For dimension three, the image preserves a lattice,
so is conjugate to a finite subgroup of $\mathrm{GL}_3(\Z)$.
The kernel of reduction modulo two on a finite subgroup is a
2-group: an element of odd prime order congruent to the identity
modulo two cannot have a first nonzero term in its 2-adic expansion,
by the binomial formula. Since $|\mathrm{GL}_3(\F_2)|=168$,
the order of the image has 3-adic valuation at most one. This
rules out $d=9$ for $m=9$. For dimension three and $m=10$, a group
of rational matrices of order divisible by five would contain an
element of order five; a nonidentity rational representation of
such an element has dimension at least $\varphi(5)=4$. Thus $5\nmid d$,
forcing $d\le2$, a contradiction. In dimension two use (ii) and
$d\mid m$. These give all the assertions in (iii).
\end{proof}

\begin{lemma}[Four directions in a rational plane]
\label{lem:fourdirs159}
If $m=8$ and $U\subseteq\Lambda_\Q$ is a two-dimensional rational
$G$-invariant subspace with four directions, then $r\le4$.
In particular this possibility is excluded when $k_0=2$ or $3$.
\end{lemma}
\begin{proof}
Four directions imply that the planar rotation subgroup has order
four and the full image is dihedral of order eight, by the proof of
Lemma~\ref{lem:dirs159}. Its action on the four lines is transitive.
After choosing orthogonal axes and adjusting the signs of the projected
coordinate vectors, the four distinct vectors, each repeated twice,
are proportional with the same positive scale to
\[
 (a,b),\quad(a,-b),\quad(b,a),\quad(b,-a),
 \qquad ab\ne0,\quad |a|\ne|b|.
\]
Indeed a rotation of order four and a reflection give precisely these
lines; an axis direction or a diagonal direction would have orbit
size two. The four displayed vectors have no nontrivial linear
relation with coefficients in $\{0,\pm1\}$. For support one or two
this follows from distinct directions. For support three, two of
the vectors in one displayed pair must occur, and their signed sum
is a nonzero axis vector, whereas the third has both components
nonzero. For support four, the two signed pair sums are axis vectors;
if they lie on the same axis their lengths are $2|a|$ and $2|b|$,
which are different, and otherwise they cannot cancel.

Let $w$ be a Newton row, and let $s_i$ be the sum of its signed
coordinates in the $i$th two-element direction block after the sign
change. The local transitivity on the support implies that all
occupied direction blocks contain the same number of nonzero entries.
If that number is one, all $s_i\in\{0,\pm1\}$; if it is two,
all $s_i\in\{0,\pm2\}$. Orthogonality of $w$ to $U$ is precisely
the linear dependence of the four projected vectors with coefficients
$s_i$. The preceding exclusion (divide by two in the second case)
forces all $s_i=0$. Thus every Newton row belongs to the space
of vectors of sum zero in each of four disjoint pairs. That space
has dimension four, so $r\le4$.
\end{proof}

\begin{theorem}[Rank-two lattices in half-degrees eight, nine and ten]
\label{thm:ranktwo159}
Suppose $m\in\{8,9,10\}$ and $\rk\Lambda=2$. Up to signed coordinate
permutation, the full integral lattice and necessary heights are
\[
\begin{array}{c|c|c|c}
 m&\rho=22-2m&\Lambda&t=h\text{ can only be}\\ \hline
8&6&\{(a^4,b^4):a,b\in\Z\}&2,4,8\\
9&4&\{(a^3,b^3,c^3):a+b+c=0\}&3,6\\
10&2&\{(a^5,b^5):a,b\in\Z\}&2,4,8
\end{array}
\]
Here $a^j$ in a coordinate vector denotes $j$ copies of $a$, and
$e=1$ in each row because $me\le10$. The minimum relations have
lengths $4,6,5$, respectively, and generate their entire lattices.
The numbers of signed minimum relations are respectively $4,6,4$.
In the middle row no torsion relative norm to a proper CM subfield
accounts for a nonzero relation.
\end{theorem}
\begin{proof}
For $m=8$, Lemmas~\ref{lem:dirs159} and~\ref{lem:fourdirs159}
force two directions; for $m=10$ there are also two directions.
Since the projected vectors span the plane, the space is precisely
the space of vectors constant on its two blocks. Intersecting with
$\Z^m$ gives the displayed integral lattice. For $m=9$, there are
three directions, each repeated three times. On the block-coordinate
space $\Q^3$ the relation plane is a codimension-one invariant
subspace. The perpendicular line has a full sign vector by
transitivity. Switch whole block signs to make this vector $(1,1,1)$.
The block signs induced by every group element are then common to
all three blocks, since the perpendicular line is invariant.
This gives the displayed saturated integral plane.

In the two-block cases, each occupied block has sum zero for a
Newton row, so the occupied count is positive even, at most four.
If both blocks are occupied, the counts agree by local transitivity.
This permits exactly the listed necessary values $t=2,4,8$.
For the three-block plane the sums in the three blocks of a Newton
row agree. If they were zero for one row, they would be zero for its
whole Galois orbit, giving row rank at most six, instead of seven.
Hence their common sum is nonzero, so all three blocks are occupied,
and the common occupied count is $t/3$. A decomposition-group
element that stabilizes the row must have common block sign $+1$,
since the block sum is nonzero. It therefore acts without coordinate
sign changes. Its transitivity on the support forces every nonzero
entry of the row to have the same sign. If $t=9$, all rows would
be full constant sign vectors, of rank one. Thus $t=3$ or $6$.

The integral generators and minimum counts are immediate: the two
block indicators give the first and third cases; the three pairwise
block differences give the middle case. A norm to a CM subfield
of an 18-dimensional Frobenius field selects one embedding from
each of $[E:K']$ different reciprocal pairs, so its relation has
entries $0,\pm1$ and length $[E:K']\in\{1,3,9\}$. None belongs
to the middle plane: lengths below six are impossible, and three
nonzero signs cannot sum to zero. This excludes all such norm
relations in that case.
\end{proof}

\begin{corollary}[Sharp first degrees and a rank-three restriction]
\label{cor:ranktwo159}
For the three rows of Theorem~\ref{thm:ranktwo159}, the first pure
transcendental exceptional degrees are $4,6,5$ and their ordered
multiplicities are respectively $96,4320,480$. The corresponding
symmetric exceptional multiplicities on the Hilbert schemes are
$4,6,4$. In each case Tate in this single middle degree, on the
ordered power or on the Hilbert scheme, is equivalent to geometric
Tate on all self-powers. In addition, if $m=9$ and $\rk\Lambda=3$,
then the lattice consists of three disjoint triple indicators and
$t\in\{2,4,6\}$; if $m=10$ the relation rank cannot be three.
\end{corollary}
\begin{proof}
Each minimum vector selects distinct signed eigenlines, so its
ordered multiplicity is $d!$ for minimum length $d$, and its
symmetric multiplicity is one. The minimum vectors generate the
whole integral lattice; apply Theorem~\ref{uni:words} and
Corollary~\ref{uni:finite}. The rank-three
claim follows from Lemma~\ref{lem:dirs159}: in half-degree nine,
three directions span the entire three-dimensional block-coordinate
space. Each occupied triple in a row must then be balanced and
has exactly two nonzero entries. Half-degree ten is excluded by
that lemma.
\end{proof}

\subsection{Realization of the rank-two types}

\begin{theorem}[Realization in Picard numbers six, four and two]
\label{thm:realranktwo159}
For every prime $p\ge7$, each entry and each listed height in
Theorem~\ref{thm:ranktwo159} occurs on an actual K3 surface over a
finite extension of $\F_p$. For $p=5$ the same holds for $m=8,9$,
and for $m=10$ at heights two and four. We do not assert the
height-eight realization at $p=5$ here. In particular for every
$p\ge5$ there exist Picard-number-four, height-three and height-six
K3 surfaces with relation lattice the repeated-triple plane of the
middle row, and no torsion norm relation from a proper CM subfield.
\end{theorem}
\begin{proof}
We use the principal-ideal spectral construction in Section~\ref{sec:rank12_157}:
for a CM field $E$ of degree $2m$ with a pair of distinct conjugate
unramified primes $P,\bar P$ of degree $t$, take $(\pi)=P^N$ and
$\alpha=\bar\pi/\pi$, $q=p^{tN}$. These choices prescribe the
negative and positive slopes $\mp 1/t$, with multiplicities $t$.
The signed Galois orbit of the row determines the complete lattice.
If its minimum norm is at least three, separation of embedding
values follows from the valuation and Kronecker argument of
Theorem~\ref{thm:slope}, so $\alpha$ generates $E$ and the unique
negative-slope factor is irreducible of degree $t$. Replacing
$\alpha,q$ by common powers kills every torsion relation. This
verifies Ito's spectral conditions, with $e=1,h=t$. All constructions
below have the asserted separated lattice, as shown directly.

\emph{Two blocks of size $b=4$ or $5$, height two or four.}
Choose a totally real degree-$b$ field $F_0$ with Galois closure
$S_b$, having unramified local factor degrees $(t,1^{b-t})$ at $p$.
Choose a real quadratic $R$ split at $p$ and disjoint from the
normal closure of $F_0$, and an imaginary quadratic $K$ inert at $p$.
All choices follow by weak approximation, the auxiliary Eisenstein,
$(b-1,1)$ and transposition conditions used in Section~\ref{sec:prime155},
and choosing a new ramified prime for $R$. Set $E=F_0RK$.
The two blocks are indexed by the embeddings of $R$, and the
representatives are oriented by $K$. The distinguished degree-$t$
local factor of $F_0$ contains the unramified quadratic $K_p$,
so the extension to $E$ splits into distinct conjugate places
of degree $t$ above either place of $R$. The row is balanced in
one block and zero in the other: the local Frobenius on the
$t$ embeddings is a $t$-cycle and interchanges the $K$ orientations.
The $S_b$ orbit spans the augmentation space on that block
(subtract a row from a transposition having unequal entries), and
interchanging the two blocks gives the other augmentation space.
The kernel is exactly the lattice of two independent block indicators.
The full action on the $2m$ roots is even when $m=10$: an unsigned
permutation of the reciprocal pairs is duplicated, and simultaneous
conjugation swaps ten pairs. Consequently the field discriminant
is a square in this case, so Ito's square-discriminant condition
also covers characteristic five.

\emph{Two blocks, height eight.}
Choose a cyclic quartic CM field $K_0$ unramified and inert at $p$,
with real quadratic subfield $R=K_0^+$. For odd $p$ one construction
uses the quartic subfield of $\Q(\zeta_s)$ for a prime $s\equiv5\pmod8$
with $(s/p)=-1$. Dirichlet's theorem and quadratic reciprocity give
such $s$, and the image of $-1$ in the quartic quotient is its
nontrivial element of order two. Choose a totally real degree-$b$
extension $F/R$ with local unramified factors of degrees $(4,1^{b-4})$
at the unique place of $R$ above $p$. The two conjugate splitting
fields over $R$ can be chosen to have group $S_b$ and to be linearly
disjoint. Here one imposes auxiliary Eisenstein, $(b-1,1)$ and
transposition local data for the polynomial over $R$, together with
private inertia at a rational prime split in $R$: at one place
prescribe a ramified quadratic factor and remaining split factors,
and at the other place completely split factors. The splitting
fields then have a transposition in inertia in the first and trivial
inertia in the second. In their intersection every transposition
would be trivial, and transpositions normally generate $S_b$.
Thus their intersection is $R$. These conditions and all-real
roots are simultaneous open conditions on coefficients. Their
compositum is totally real and intersects $K_0$ only in $R$.

Set $E=FK_0$. Over $p$ the distinguished factor of $F$ has
unramified degree eight over $\Q_p$ and contains the completion of
$K_0$, so it gives two conjugate degree-eight primes of $E$.
The embeddings in a local orbit cover each of the two real blocks
four times, with two embeddings of each orientation: the local
Frobenius on $K_0$ has order four and its square is complex
conjugation. Independent $S_b$ permutations in the blocks yield
all pairs of balanced four-entry rows with two plus and two minus
signs in each block. Taking differences and then permutations
spans the two augmentation spaces separately. Thus the exact
kernel is again the two-block lattice. No claim about the square
class of the degree-twenty field in this construction is necessary;
we use only $p\ge7$ for $b=5$ here.

\emph{Three triple blocks, height three or six.}
Choose a totally real cubic $F_0/\Q$ with Galois closure $M_0$ of
group $S_3$, inert unramified at $p$. Choose a totally real cubic
extension $F/F_0$ with completely split local algebra over the
unique place above $p$ for height three, and unramified local type
$(2,1)$ for height six. We can impose that the three conjugate
splitting fields over $M_0$ have group $S_3$ and together have
Galois group $S_3^3$. For clarity, at a fresh rational prime split
in $M_0$, impose an Eisenstein condition at one prime of $F_0$;
this ensures irreducibility even over $M_0$, since the completion
is unchanged. At another rational prime split in $M_0$, prescribe
a ramified quadratic and a linear factor at one place of $F_0$,
and completely split factors at the other two. The first
splitting field has a transposition in inertia, the other two
are unramified there. By conjugation there is private transposition
inertia for each of the three fields. In the compositum this gives
a transposition acting in exactly one factor, and its conjugates
normally generate that copy of $S_3$. The subdirect product is
therefore the full direct product. These open conditions and total
reality are obtained by weak approximation. In particular the
normal closure of $F$ over $\Q$ has the full imprimitive wreath
action $S_3^3\rtimes S_3$ on three triples.

Take $K$ imaginary quadratic split at $p$ and put $E=FK$. Orient
by $K$. The unramified degree-$t$ local orbit of $F$ gives a place
$P$ of $E$ above a chosen place of $K$ and is disjoint from its
conjugate. Its row has one entry per triple for $t=3$, or two
entries per triple for $t=6$, all with the same sign. The full
orbit permits independent choices in each triple. Its span has
equal sums in all three triples, and contains each of their
augmentation spaces by subtracting rows differing only in one
triple; one additional row supplies the common sum. Its dimension
is seven, and the integer kernel is exactly the repeated-triple
plane. By Theorem~\ref{thm:ranktwo159} it has no torsion CM norm
relation, including at even height six.

The minima in Theorem~\ref{thm:ranktwo159} verify separation in
all constructions. The opening principalization argument and Ito's
Theorem 1.3~\cite{ItoRealization} therefore yield actual K3 surfaces
after possibly further extensions, with the indicated characteristics,
heights, Picard numbers and lattices. In half-degrees eight and nine
the condition for characteristic five holds by the degree bound in
that theorem; the additional degree-twenty cases were checked above.
No algebraic representatives of the exceptional cycles are constructed
by this realization argument.
\end{proof}

\section{Conference, grid and five-vertex lattices}\label{sec:primitive161}
\begin{theorem}[Two-transitive dichotomy up to one exceptional lattice]
\label{thm:2trans155}
Suppose $2\le m\le10$ and the unsigned permutation action on reciprocal
pairs is two-transitive.  For $m\le9$ the relation lattice is zero or a
full-support rank-one lattice as in Proposition~\ref{prop:norm155}.
For $m=10$ these alternatives still hold, with the sole additional
possible rank being five.  In that case, after switching signs and
permuting coordinates, its rational orthogonal projector is
\begin{equation}\label{eq:conf155}
 P=\frac{3I+S}{6},\qquad S^2=9I,
\end{equation}
where $S$ is the symmetric $10\times10$ matrix with zero diagonal,
all off-diagonal entries in $\{\pm1\}$, and the following explicit
normal form.  Index the coordinates by $0$ and a $3\times3$ array;
$S_{0,ij}=1$, and between distinct array positions $S_{ij,kl}=1$
when they share a row or column and $-1$ otherwise.
\end{theorem}
\begin{proof}
Let $r=\dim L_0$ and assume $0<r<m$.  The orthogonal projector $P$
is rational and commutes with the signed group.  Transitivity gives
$P_{ii}=r/m$, and two-transitivity makes all off-diagonal squares equal.
From $(P^2)_{ii}=P_{ii}$ we obtain
\[
 P_{ij}^2=\frac{r(m-r)}{m^2(m-1)}\quad(i\ne j).
\]
In particular $r(m-r)/(m-1)$ must be a rational square.  Checking the
integers $1\le r<m\le10$ gives only $r=1,m-1$ except
$(m,r)=(9,3),(9,6),(10,2),(10,5),(10,8)$.
The case $r=m-1$ would make $W$ a line; its generator has equal
absolute coordinates by transitivity, so a two-coordinate relation
would result.  For $1<r<m-1$, the normalized vector $Pe_i/\sqrt{r/m}$ for each $i$
is a unit vector in $\mathbb R^r$.  The absolute scalar products between
distinct vectors are constant, and are strictly less than one when
$r>1$.  Their rank-one symmetric outer products are linearly
independent: the Gram matrix of these outer products has constant
off-diagonal value less than one and diagonal one.  Thus
$m\le r(r+1)/2$, the classical Gerzon absolute bound for equiangular lines (cf. \cite{LemmensSeidel1973,BrouwerHaemers2012}), and the same bound holds with $m-r$ by using $I-P$.
These bounds exclude the cases $(9,3),(9,6),(10,2),(10,8)$.
The rank-one case is Proposition~\ref{prop:norm155}.

For $m=10,r=5$, the diagonal of $P$ is $1/2$, and the off-diagonal
entries are $\pm1/6$.  Therefore $S=6P-3I$ has the indicated
entries and satisfies $S^2=9I$.  Switch signs to make its first row
positive off the diagonal and write
$S=\left(\begin{smallmatrix}0&\mathbf1^{\mathsf t}\\\mathbf1&B\end{smallmatrix}\right)$.
Then $B\mathbf1=0$ and $B^2=9I-J$, where $J$ is the all-ones matrix.
The graph on nine vertices whose adjacency matrix is
$A=(B+J-I)/2$ is $4$-regular and satisfies $A^2=2I-A+2J$.
Each adjacent pair has one common neighbor and each nonadjacent pair
has two.  Every edge is in a unique triangle; every vertex is in two
triangles, since its four neighbors induce a matching.  There are six
triangles.  Form a graph with these triangles as vertices, and with
one edge for each original vertex, joining its two triangles.  It is
simple (two triangles cannot share an edge), cubic, and triangle-free:
a triangle of triangle-vertices would give three original vertices
forming a triangle distinct from the triangles already containing
its edges.  A simple triangle-free cubic graph on six vertices is
$K_{3,3}$: the three neighbors of any vertex are independent, and each
must join the two remaining vertices.  The original graph is its
line graph, the $3\times3$ rook graph.  This proves the normal form,
recovering the known uniqueness up to switching of the symmetric conference matrix of order ten (cf. \cite{HaemersParsaeiMajd2022}). We include the argument to fix the precise coordinates needed here.
\end{proof}

\begin{theorem}[The integral conference lattice and its Tate reduction]
\label{thm:conf155}
In the rank-five case of Theorem~\ref{thm:2trans155}, necessarily
$\rho=2$, $e=1$.  The integral relation lattice in the displayed
coordinates is
\begin{equation}\label{eq:lattice155}
 \Lambda_X=\left\{(a,(x_{ij})_{1\le i,j\le3}):
 x_{ij}=u_i+v_j,\ a=\sum_i u_i+\sum_j v_j,\quad
 u_i,v_j\in\Z\right\}.
\end{equation}
Its minimum nonzero $\ell^1$-norm is four.  The minimum vectors, up to
sign, are the six row/column indicators (including a $1$ in coordinate
$0$) and the nine differences of a row indicator and a column indicator.
There are thus exactly fifteen such vectors up to sign, and they
generate $\Lambda_X$ integrally.  The possible values of $t=h$ are
restricted to $4,6,10$.  All powers of degree at most three satisfy
geometric Tate, the first exceptional tensor dimension is $720$ in
degree four, and geometric Tate on $X^4$ is equivalent to geometric
Tate on all self-powers.  These assertions are conditional on the
occurrence of the rank-five lattice; its existence is established
later in Theorem~\ref{thm:conference161}.
\end{theorem}
\begin{proof}
Since $me\le10$ and $m=10$, we have $e=1$ and $\rho=2$.  The relation
space is the $+3$ eigenspace of $S$.  Write $r_i,c_j,s$ for the row,
column and total sums of $(x_{ij})$.  The first coordinate of the
 eigen-equation gives $s=3a$.  The other coordinates give
$3x_{ij}=r_i+c_j-a$.  In particular
$x_{ij}=x_{i1}+x_{1j}-x_{11}$, so for an integral vector we may take
$u_i=x_{i1}$ and $v_j=x_{1j}-x_{11}$.  Summing gives the equation for
$a$, and direct substitution proves the converse.  This is the saturated
integral lattice, not just a rational subspace.  Its six indicator
vectors generate it by \eqref{eq:lattice155}, with one relation between
the sums of the rows and columns.

For any nonzero integral eigenvector $z$ of $S$ of eigenvalue $3$ or
$-3$, choose $i$ with $|z_i|=\|z\|_\infty$.  The $i$th equation gives
$3|z_i|\le\sum_{j\ne i}|z_j|$, hence $\|z\|_1\ge4\|z\|_\infty$.
Equality at norm four forces four entries $\pm1$.  In the relation
space, the displayed six indicators and nine differences have this
norm.  For completeness, among minimum vectors with nonzero first
coordinate, normalize it to $+1$; the remaining three nonzero entries
must all be $+1$ and form a triangle of the rook graph.  There are six.
The signed transitive group preserves minimum vectors and supports, so
every coordinate lies in six minimum supports counted with vectors
modulo sign.  Counting incidences gives $10\cdot6/4=15$ vectors up to
sign, proving the list is complete.

The row space $W$ is the $-3$ eigenspace.  Its vectors satisfy $s=-3a$
and every row and column sum equals $-a$, by substitution in the
matrix equation.  For a Newton row $a,x_{ij}\in\{-1,0,1\}$, its
support is at least four by the norm bound and even because the sum
of the $t-1$ terms at a nonzero coordinate is odd.  If $a=0$, each
array row has even support and hence at most two entries.  If $a=\pm1$,
each array row and column has odd support; support eight in all ten
coordinates would give seven nonzero array entries, requiring the two
zeros to lie both in the same row and in the same column, impossible.
Thus only $4,6,10$ remain.  The following exact count of all vectors
in the cube $\{-1,0,1\}^{10}$ in the $-3$ eigenspace is also useful:
\[
\begin{array}{c|rrrr}
\text{support}&0&4&6&10\\\hline
\text{number}&1&30&30&12.
\end{array}
\]
Indeed at $a=0$, support four is a signed rectangle (18 choices),
and support six is a signed six-cycle whose zeros form a permutation
(12 choices).  At $a=1$ the row and column sums are $-1$; support
four corresponds to three negative entries on a permutation (6 choices),
support six to a cross with central $+1$ and four negative arms
(9 choices), and support ten to one positive per row and column
(6 choices).  Negation gives the same counts at $a=-1$.
These are cube counts, not counts of Galois primes or realized spectra.

Every geometrically Tate tensor of degree below four has index vector
zero and is algebraic by the square theorem.  The thirty minimum
vectors give $30\cdot4!=720$ ordered eigenlines of nonzero index at
degree four.  Assume Tate on $X^4$.  Every tensor for a minimum vector
is then algebraic.  For a general integer relation, express it as a
sum of signed indicator vectors using \eqref{eq:lattice155}.  Take
tensor products of their degree-four packets.  If terms cancel in a
coordinate, contract the corresponding reciprocal eigenspaces using
the nondegenerate cup-product pairing.  Over a splitting coefficient
field all these eigenspaces are one-dimensional, so this contraction
of nonzero reciprocal eigenvectors is nonzero.  After all cancellations
the resulting tensor has exactly the unpaired eigenlines of the desired
relation.  Add any reciprocal pairs from the square theorem, and use
permutations and the algebraic unit, divisor and point classes.  These
are operations by algebraic correspondences and span the entire
geometric Tate space.  Descent of coefficients and field averaging
complete the proof.  This argument does not require a sign-compatible
expression of every lattice vector in the six generators.
\end{proof}

\subsection{A general orbit realization procedure}
We record the common ideal-class argument to distinguish the local
Galois construction from Ito's geometric theorem. The construction of
Frobenius numbers from ideal and local orbit data has precedents in
\cite{Taelman,AFVExceptional2025}; our application imposes the K3 slope and
local-factor conditions. We use classical weak approximation, Krasner's
lemma, Kummer theory and class field theory (\cite[Chapters I, II, VI and VII]{NeukirchANT}).
Prescribed products of separable local field factors can be represented
by a monic polynomial with pairwise coprime factors: translate chosen
primitive elements if necessary. Their local algebra is stable under
sufficiently small perturbations; likewise distinct real roots, specified
nonzero local squareclasses and valuations are open conditions. Thus
coefficient or element approximation at finitely many distinct places
is legitimate even when several rational local roots have the same
residue. Auxiliary rational primes splitting completely in a previously
fixed normal closure are supplied by Chebotarev, outside any finite
set of excluded primes. Private odd valuations at one prime of a
non-Galois field and zero at the other primes above such a split prime
give independent conjugate squareclasses in its normal closure: at each
chosen conjugate prime exactly one of those classes has odd valuation.
For independent conjugate symmetric extensions, private transposition
inertia similarly lies in just one projected factor; its conjugates
under that surjective symmetric projection generate the factor. These
arguments concern the actual local completions, not just admissible
abstract permutation data.
\begin{lemma}[Realization from a disjoint local orbit]
\label{lem:orbit161}
Let $L/\Q$ be a Galois CM field with group $G$ and complex conjugation
$c$. Suppose $G$ acts faithfully and transitively on a set $\Omega$ of
$2m$ elements, with $c$ fixed-point-free. Fix $\omega\in\Omega$, let
$E=L^{G_\omega}$, and choose one element from each $c$-pair to identify
its signed coordinate space with $\Q^m$. At a prime above $p$, let $D$
be the decomposition group. Suppose an orbit $S$ of $D$ on $\Omega$
has length $h\le m$ and is disjoint from $cS$. Form the signed vector
$w$ having entries $1$ at the chosen representatives in $S$, $-1$ at
those whose conjugates belong to $S$, and zero otherwise. Set
\[
 W=\operatorname{span}_{\Q}(Gw),\qquad \Lambda=W^\perp\cap\Z^m.
\]
If $\Lambda$ has no nonzero vector of $\ell^1$-norm at most two, there
is a separated normalized Frobenius candidate $\alpha$ generating $E$,
with multiplicity one, height $h$, and full relation lattice $\Lambda$.
Every relation in $\Lambda$ may be made to have value one. For
$3\le m\le10$ the candidate is realized, up to powering, by an actual
K3 surface of geometric Picard number $22-2m$ whenever Ito's
Theorem~1.3 applies. In particular it applies for $p\ge7$, and for
$p=5$ if $m\le9$ or the permutation action of $G$ on $\Omega$ is even.
\end{lemma}
\begin{proof}
The embeddings of $E$ in $L$ are $\Omega$. The action is faithful, so
$L$ is the normal closure of $E$. Since $c$ is central and does not fix
$\omega$, $E$ is CM with $[E:\Q]=2m$. Local factors of $E$ over $p$
correspond to $D$-orbits on its embeddings, with degree the orbit size.
Thus $S,cS$ correspond to distinct conjugate primes $P,\bar P$ of local
degree $h$. Choose $P^N=(\pi)$, $N>0$, and write $e_P$ for its
ramification index. Put
\[
 \alpha_0=\bar\pi/\pi,\qquad q_0=p^{hN/e_P}.
\]
This is an integral power of $p$, since $e_P\mid h$. Every conjugate
of $\alpha_0$ has modulus one; its normalized valuations at $P,\bar P$
are $-1/h,+1/h$ and zero at all other places. The signed valuation
rows are, up to a common sign, precisely the $G$-orbit of $w$.
Kronecker's theorem, applied to all embedding values before asserting
that they are distinct, shows that their torsion relation lattice is
$\Lambda$. The minimum-norm assumption excludes torsion eigenvalues and
torsion quotients of distinct eigenvalues, so $\alpha_0$ generates $E$.
Raise $\alpha_0,q_0$ to $|\mu(L)|$; this preserves the field, normalized
valuations and lattice, and kills every torsion relation value.
The reciprocal polynomial of the embedding values is irreducible,
$\ell$-integral away from $p$, and has exactly the required Newton
slopes. Its negative-slope factor is irreducible over $\Q_p$, since
$\alpha$ generates $E_P$ and there is just one negative-slope local
factor. These verify Ito's Condition~1.1. An even action on all $2m$
embeddings makes the polynomial discriminant, hence the field
discriminant square, so that the extra characteristic-five alternative
in Ito's Theorem~1.3 applies. Ito's realization exponent preserves all
relations, separation, height and geometric Picard number. See
\cite[Condition~1.1, Theorem~1.3 and Remark~1.4]{ItoRealization}.
More generally, for prescribed multiplicity $e$ with $me\le10$ one may
keep the same $\alpha_0$ and take $q_0=p^{ehN/e_P}$; the distinct roots
then have slopes $\mp1/(eh)$, the multiplicity-$e$ negative factor has
$eh$ roots counted with multiplicity, and its underlying irreducible
factor has degree $h$. In Ito's notation the half-degree is now $me$,
not $m$, and his height is $eh$. At $p=5$ his alternatives are $me\le9$,
square field discriminant, or even $e$; the lemma itself concerns $e=1$.
No extension exponent is prescribed by this argument.
\end{proof}

\subsection{The six-element model of the conference lattice}
Let $\Omega=\{T\subset\{1,\ldots,6\}:|T|=3\}$, with $c(T)=T^c$.
Choose the ten representatives containing $1$. Define a $6\times10$
integer matrix $A$ by the columns
\[
 a_T=\mathbf1_T-\mathbf1_{T^c},\qquad 1\in T,
\]
and write $U=\im_{\Q} A^{\mathsf t}$, $C=\ker_{\Q} A$.
\begin{lemma}[A signed conference representation of $S_6$]
\label{lem:six161}
The action of $S_6\times\langle c\rangle$ on $\Omega$ is faithful and
transitive, and its action on the ten complementary pairs is
2-transitive. It preserves $U$ and $C$, both of dimension five. The
orthogonal projector onto $U$ is
\[
 P_U=A^{\mathsf t}A/12,\qquad (P_U)_{TT}=1/2,
 \qquad (P_U)_{TS}=\pm1/6\quad(T\ne S).
\]
Both invariant subspaces are rationally irreducible. Their saturated
integral lattices are signed-permutation equivalent to the conference
lattice of Theorem~\ref{thm:conf155}. The full signed-permutation
stabilizer of $U$ is exactly this $S_6\times C_2$ action.
\end{lemma}
\begin{proof}
$S_6$ acts transitively on complementary pairs and the stabilizer of
one such pair acts transitively on the other nine: after choosing an
orientation of the second pair with intersection size two with the
first triple, the $S_3\times S_3$ action is transitive on the choices.
The action on triples is faithful; no vertex permutation can send
every triple to its complement, since the intersection of all triples
containing a fixed vertex is a singleton whereas the intersection of
their complements is empty. The signed action respects the column
vectors $a_T$ up to the vertex permutation and common sign. Direct
counting gives $AA^{\mathsf t}=12I_6-2J_6$; all column sums are zero.
The stated formula is the projector on the row space, since
$A^{\mathsf t}A$ squares to $12A^{\mathsf t}A$. Distinct representatives
intersect in one or two elements, giving scalar products $-2$ or $2$.
A rational matrix commuting with the signed action has constant
diagonal and all its off-diagonal entries are determined by a single
entry, up to signs, by 2-transitivity. Hence its commutant has dimension
at most two. The two nonzero complementary projectors already give
that dimension, so neither subspace can split into proper invariant
summands. The conference normal-form proof of
Theorem~\ref{thm:2trans155} applies to $P_U$ and $I-P_U$.

For the last assertion put $6P_U-3I$ in that normal form, with first
off-diagonal row all $+1$. A signed permutation preserving this matrix
and fixing its first coordinate has all coordinate signs equal;
its permutation on the other nine positions must preserve the
$3\times3$ rook graph. Its maximal triangles are its three rows and
three columns, with intersection graph $K_{3,3}$. A graph automorphism
permutes the two sets of triangles, possibly interchanging them, and
each vertex is determined by its two triangles. Thus the rook graph
has exactly $2(3!)^2=72$ automorphisms. Including the common sign and
the orbit of the first coordinate bounds the full signed stabilizer
by $2\cdot72\cdot10=1440$. The displayed faithful group has that
order and preserves $U$, proving equality.
\end{proof}

There is also an elementary lattice description. Index the ten
representatives by their two remaining elements from $\{2,\ldots,6\}$,
and let $B$ be the $5\times10$ unsigned vertex-edge incidence matrix
of $K_5$. Then
\begin{equation}\label{eq:confB161}
 C\cap\Z^{10}=\ker_{\Z}B.
\end{equation}
Indeed the first row of $A$ consists of ones, and its other five rows
are $2B-J$. Conversely $Bu=0$ gives $\sum u_i=0$, since every edge
has two endpoints. Thus the two kernels agree. This description also
makes the generation by alternating four-cycles transparent: if
one deletes a vertex, a kernel vector is determined by its six
coordinates on the remaining $K_4$, whose sum must be zero. The
remaining four edge coordinates are recovered as negatives of the
incident sums. Differences of adjacent edges in $K_4$ generate the
zero-sum lattice on its six edges (its line graph is connected), and
their extensions to $K_5$ are alternating four-cycles. In particular
the rank-five lattice is saturated and generated in length four.

\begin{theorem}[Actual conference spectra and the sharp height-ten restriction]
\label{thm:conference161}
For every $p\ge5$ and $h=4,6$, there are infinitely many distinct
CM fields of degree twenty which occur as separated Frobenius fields
of K3 surfaces over finite extensions of $\F_p$ with $\rho=2$ and
height $h$, and whose complete relation lattice is the conference
lattice. Their reciprocal-pair splitting action is 2-transitive.
The same assertion holds for $h=10$ if $p=5$ or
$p\equiv2,3\pmod5$. Conversely for $p\ge5$ a conference lattice at
height ten is impossible when $p\equiv1,4\pmod5$.
The constructed fields have no quadratic subfield (indeed no proper
CM subfield), and all relation values may be made one over the actual
realization field.
\end{theorem}
\begin{proof}
Construct a totally real Galois extension $M/\Q$ with group $S_6$
and the specified local permutation action below. A monic sextic
with six distinct real roots is an open real condition. At $p$ impose
the given separable local polynomial algebra, which is open by
Krasner's lemma (and fixes the local splitting action). At fresh
auxiliary primes impose Eisenstein, squarefree factorization type
$(5,1)$ and type $(2,1,1,1,1)$. Weak approximation of the coefficients
gives all conditions simultaneously; the latter two types and
transitivity force the full symmetric group. Let $K_0$ be an imaginary
quadratic field with the local behavior specified below and set
$L=MK_0$. The group is $S_6\times\langle c\rangle$, where $c$ is
complex conjugation, acting on the triples as in Lemma~\ref{lem:six161}.
For a triple $T$, $E=L^{G_T}$ is the candidate CM field. Write
$w_T=\sum_{i\in T}x_i$ for the representatives $T\ni1$, where
$\sum_i x_i=0$; these rows belong to $U$.

\emph{Height four.} Take
$x=(2,2,-1,-1,-1,-1)/3$. The oriented support of $w$ consists of the
four triples containing both $1,2$ (the other nonzero oriented triples
are their complements, with opposite signs). Make $p$ unramified in
$M$ with Frobenius a four-cycle on $3,4,5,6$ and choose $K_0$ split at
$p$. The four triples are a single decomposition orbit disjoint from
its complement.

\emph{Height six.} Take $x=(1,-1,0,0,0,0)$ and choose the unramified
Frobenius in $M$ to be $g=(1\ 2)(3\ 4\ 5)$, fixing $6$. Take $K_0$
inert at $p$. The decomposition generator in $L$ is $(g,c)$. The
six triples containing $1$ but not $2$ form one orbit: on their two
remaining elements the action is a three-cycle followed by
complementation within a four-element set, which is a six-cycle on
its six two-subsets (the two groups of three according to whether they
contain $6$ are exchanged). Again the orbit is disjoint from its
complement. In both cases the required local algebra is specified by
the indicated squarefree residue factorization of a sextic; it exists
for every $p\ge5$. The same local algebras also exist at $p=3$: for the height-four case use the product of the unramified quartic field and two rational factors, and for height six use the unramified quadratic and cubic fields and one rational factor. Prescribe separable local polynomials with these field factors (the rational roots may be chosen distinct in $\Q_p$), rather than requiring squarefree reduction of the entire sextic.

\emph{Height ten.} Take $x=(5,-1,-1,-1,-1,-1)/3$. The ten triples
containing $1$ are the positive oriented support. Choose a local
sextic algebra consisting of a linear factor and the degree-five
Eisenstein factor $T^5-p$. When $p\ne5$ and $p$ has order four modulo
five, its splitting field has Galois group
$C_5\rtimes C_4=\operatorname{AGL}_1(\F_5)$: adjoining the fifth
roots of unity gives the unramified degree-four extension, and the
Eisenstein root supplies degree five. At $p=5$ the cyclotomic extension
has degree four and the Eisenstein extension degree five. Their
compositum has degree twenty (the two degrees are coprime), is the
splitting field, and acts faithfully as the full affine group on the
five roots. This wild case is independent of the tame inertia argument
below. Thus in all the asserted cases the
local group fixes $1$ and is 2-transitive on the other five vertices.
Choose $K_0$ split at $p$. Its decomposition orbit on triples containing
$1$ has length ten and is disjoint from its complementary orbit.

Each nonzero row spans $U$ under the signed group by
Lemma~\ref{lem:six161}; its integral kernel is precisely
$\ker_{\Z}A$. In all cases the signed orbit thus gives the complete
conference lattice, which has minimum length four by
Theorem~\ref{thm:conf155}. Apply Lemma~\ref{lem:orbit161}. At $p=5$
the additional discriminant condition holds: a transposition of the
six vertices acts on the twenty triples with eight fixed points and
six transpositions, hence evenly; $c$ acts by ten transpositions.
These generate the permutation group, so its action on the twenty
embeddings is even. This is essential for applying Ito's theorem in
this case. Infinitely many distinct $E$ are obtained by successively
choosing the auxiliary Eisenstein prime outside the ramification
sets of $K_0$ and all previously obtained normal closures.

A quadratic subfield of $E$ would give a nontrivial character of
$S_6\times C_2$ trivial on $G_T$. Every such character is a product
of permutation sign and the $C_2$ character. The stabilizer contains
a vertex transposition within $T$ and contains $(g,c)$ for a
permutation $g$ taking $T$ to its complement, forcing both characters
to be trivial. As the complementary-pair action is primitive, the
real subfield $E^+$ has no proper intermediate field other than
$\Q$; a proper CM subfield would therefore be imaginary quadratic.
This proves the assertion about subfields.

For necessity, assume $p\ge5$ and a height-ten conference spectrum.
By the uniqueness of the conference normal form, its row space can
be identified by a signed permutation with $U$. A full-support
Newton row is of the form $w_T=\sum_{i\in T}x_i\in\{\pm1\}$
with $\sum x_i=0$. By subtracting two triple sums which share two
vertices, every difference $x_i-x_j$ is $0$ or $\pm2$. Thus there
are two levels differing by two. If the upper level has $a$ vertices,
the lower value is $-a/3$ and the triple sum is $-a+2b$ when $b$
upper vertices occur. The possible triples force $a=1$ or $5$:
for $a=2,4$ one gets a zero or $\pm2$, and for $a=3$ one gets
$\pm3$. Hence, after a sign change, the row is the star of one vertex
in the triple model. Its signed stabilizer fixes that vertex and has
common sign $+1$ in the natural triple action (the two multiplicities
of the levels differ). By Lemma~\ref{lem:six161}, this stabilizer is
exactly $S_5$ on the other five vertices. The decomposition group is
solvable, as for every finite Galois extension of a local field, and
must act transitively on the ten support coordinates by the unique
negative-slope factor. Its image in this $S_5$ is a solvable group
transitive on the two-subsets of five vertices. Such a group is
transitive on vertices, and being of prime degree it is primitive.
A solvable primitive permutation group of prime degree has a regular
normal elementary abelian subgroup (a minimal nontrivial abelian
normal subgroup is transitive and faithful); hence it embeds into
$\operatorname{AGL}_1(\F_5)$. The two-subset transitivity forces its
order divisible by ten. Its order-ten subgroup is dihedral and has
two orbits on unordered pairs, so the group has order twenty and is
$C_5\rtimes C_4$. The signed action is faithful and the star stabilizer
has no sign kernel, so this is the actual decomposition group. If
$p\nmid20$, it is tame. Its inertia is
cyclic with cyclic quotient, and contains the commutator $C_5$.
The centralizer of $C_5$ in this group is $C_5$, so inertia is exactly
$C_5$. The residue Frobenius therefore acts on it by raising to $p$,
and must have order four in its automorphism group. This means
$p\equiv2,3\pmod5$. The case $p=5$ was constructed above. The same height-ten local construction works at $p=3$, which has order four modulo five; the extension of degree twenty is tame. Together with the height-four and height-six local algebras just described, this gives admissible conference spectra also at three, independently of a K3 good-reduction assertion. We make no geometric realization claim at three in this article. In the necessity argument the tame step uses only $p\nmid20$, so in particular poses no further restriction at three.
\end{proof}

\subsection{Primitive groups and the degree-nine matrix lattices}
We use the standard small-degree primitive group list
\cite{DixonMortimer,KMgroups161}: in degree nine the non-2-transitive
primitive groups are affine, with regular normal translation group
$C_3^2$; in degree ten the only non-2-transitive primitive groups are
$A_5,S_5$ on the two-subsets of five elements. The primitive groups of
degree eight are all 2-transitive. The arguments below establish the
signed-module reductions, rather than assuming that signed actions are
ordinary permutation actions.
The next lemma is the signed representation criterion of \cite[Theorem~3.14]{DKZAngle2024}, applied to separated K3 spectra.
\begin{lemma}[The sign kernel of a primitive exception]
\label{lem:signprim161}
If the reciprocal-pair action is primitive and the full relation
lattice is nonzero, the kernel of the permutation action in the signed
Galois group is exactly $\{I,-I\}$.
\end{lemma}
\begin{proof}
This kernel is an elementary abelian two-group acting diagonally with
coordinate characters. Equality of characters defines an invariant
partition, so primitivity makes all characters equal or all distinct.
In the latter case the rational character projectors onto single
coordinates show the nonzero transitive row space contains every
coordinate line, a contradiction. In the former case the faithful
kernel consists of common signs. It contains complex conjugation,
which is $-I$.
\end{proof}

For $3\times3$ integer arrays set
\[
\begin{aligned}
 R_4&=\{u:\text{all row and column sums are }0\},\\
 R_5&=\{u:\text{all row and column sums are the same integer}\}.
\end{aligned}
\]
The subscripts indicate their ranks.
\begin{theorem}[Complete primitive classification in half-degree nine]
\label{thm:grid161}
If $m=9$ and the separated reciprocal-pair action is primitive, then
$e=1$, $\rho=4$, and the relation lattice is zero or one of the following,
up to signed coordinate permutation:
\[
\begin{array}{l|r|c|c|r}
\text{lattice}&\text{rank}&\text{possible }h&\text{first degree}&
\text{first excess}\\\hline
\Z\mathbf1&1&2,4,6,8&9&2\cdot9!\\
R_4&4&3,6&4&432\\
R_5&5&4,6&3&72
\end{array}
\]
Each is generated integrally by its minimum vectors. All the nonzero
types and all the heights in the table are realized on actual K3
surfaces for every $p\ge5$ (Theorem~\ref{thm:gridreal161}). In particular,
primitive reciprocal-pair actions at heights $1,5,7,9$ are regular.
\end{theorem}
\begin{proof}
Since $me\le10$, $m=9$ implies $e=1$. The 2-transitive case is
Theorem~\ref{thm:2trans155}. Otherwise use the affine description
$H=A_0\rtimes H_0$, where $A_0=\F_3^2$ acts regularly and $H_0$ acts
irreducibly on $A_0$. For a nonzero relation lattice apply
Lemma~\ref{lem:signprim161}. The inverse image of $A_0$ in the signed
group has order eighteen and its Sylow three-subgroup is unique
(the number divides two and is one modulo three). It is normal in
the signed group and maps isomorphically to $A_0$. Choose coordinate
orientations using its regular action from one basis vector, so that
it acts by ordinary translations. Any signed permutation normalizing
this translation group has constant signs: conjugating translations
changes them by an automorphism, and the sign at any coordinate then
agrees with the sign at every translate. Thus the entire signed group
is, in these orientations, $H\times\{\pm I\}$.

Over $\Q$, the translation module decomposes as constants plus four
pairwise nonisomorphic two-dimensional modules, one for each line in
the dual plane (the two nontrivial characters of that line are Galois
conjugate). $H_0$ permutes the four lines, with no fixed line by
irreducibility. Its orbits are either all four or two sets of two.
Every invariant row space is a direct sum of the corresponding
components, since the translation representation is multiplicity-free.
If all four directions are in one orbit, the only proper nonzero row
space allowed by separation is the augmentation module, giving the
rank-one lattice. If the directions split into two orbits, a row
space of dimension one is impossible by separation, and the additional
possibilities have dimensions four and five. Choose two independent
linear forms from the relevant two directions as grid coordinates.
Their modules together are the mean-zero additive functions
$w_{ij}=a_i+b_j$, and adjoining constants gives all additive functions.
The orthogonal kernels are respectively $R_5$ and $R_4$.

A signed Newton row has entries in $\{0,\pm1\}$. For an additive
array we may choose the differences of the $a_i,b_j$ integral. If
both lists vary, each has range one, since their ranges add to at most
two. There must then be both a $-1$ and a $+1$ entry. If the two upper
levels have sizes $a,b\in\{1,2\}$, the counts of positive and negative
entries are $ab$ and $(3-a)(3-b)$. Local transitivity on the support,
and the fact that signs are common, force those counts to agree:
otherwise the stabilizer cannot exchange the two signs. Therefore
$a+b=3$, the support length is four, and the mean is zero. If only
one list varies, the rows (or columns) are constant in the other
coordinate. One nonzero entry in that list gives support three and
nonzero mean. Two give support six, either with zero mean (opposite
signs) or nonzero mean (equal signs). Three nonzero entries cannot
occur for a nonconstant list: the two sign multiplicities would be
unequal, violating local support transitivity. A constant row is
excluded by separation. These prove the stated height restrictions,
including even height in the rank-one case by the norm relation.

$R_4$ is generated by the four rectangles using a fixed row and
column as anchors. Its minimum length is four: no nonzero array with
zero row and column sums can have fewer than four nonzero units of
absolute value, and equality gives the two alternating sign choices
on a rectangle. There are $2\binom32^2=18$ minimizers. For $R_5$ a
common sum $s$ gives $\|u\|_1\ge3|s|$; equality at three gives a
permutation matrix or its negative. There are twelve such minimizers.
Differences of permutation matrices give every rectangle, and one
permutation matrix supplies common sum one. Thus these twelve vectors
generate all of $R_5$. The ranks follow by the row-column constraints;
the first ordered tensor excess is the number of minimizers times
$4!$ or $3!$, respectively, because every minimum vector has only
entries $0,\pm1$ and $e=1$. The rank-one count is immediate.
\end{proof}

\begin{theorem}[Sharp grid-lattice realizations]
\label{thm:gridreal161}
For every $p\ge5$ the four additional pairs
$(R_4,3),\allowbreak(R_4,6),\allowbreak(R_5,4),\allowbreak(R_5,6)$ in
Theorem~\ref{thm:grid161} are realized on K3 surfaces with $\rho=4$,
with all relations of value one. There are infinitely many distinct
Frobenius fields for each pair. The real trace field has primitive
action $S_3\wr C_2$ in its product action on nine grid positions.
In the $R_4$ cases no proper CM subfield supplies a torsion relative
norm.
\end{theorem}
\begin{proof}
We give the number-field construction to ensure that the local
stabilizer is not just an abstract signed group. Choose a real
quadratic field $J$ and a cubic polynomial over $J$ with three
distinct real roots under each embedding of $J$. At a rational
auxiliary prime split in $J$, prescribe an Eisenstein condition at
one of its places to force irreducibility. At a different fresh
split prime $s>3$ prescribe the local polynomial algebra of
$(T-1)(T^2-s)$ at one place and three distinct local roots at the
other. The two conjugate cubic splitting fields over $J$ each have
group $S_3$, and their quadratic subfields are distinct: at the
first place over $s$ one is ramified by a transposition and the other
is unramified. Their intersection is Galois over $J$ and any nontrivial
common quotient of $S_3$ includes its quadratic quotient. Hence the
intersection is $J$. The combined normal closure $M$ is totally real
and its action on the two sets of three roots embeds into
$S_3\wr C_2$. Its order is $2\cdot6^2=72$, so it is exactly that group.
It acts on the nine ordered choices of one root from each set, allowing
interchange of the two sets; equivalently its product action on the
$3\times3$ grid is primitive. Indeed on $\F_3^2$ its stabilizer contains
the independent coordinate sign changes and the coordinate interchange,
which have no common invariant line.

Choose the quadratic $J$ and the cubic coefficients also to impose
the local data at $p$, as follows. When $p$ is split in $J$, the two
residue factorization types can be specified independently. When $p$
is inert, prescribe an unramified cubic algebra over its unramified
quadratic completion with Frobenius a transposition. Then the rational
Frobenius interchanges the two triples of roots, and its square acts
as a transposition in each block, so in grid coordinates it is
conjugate to $(x,y)\mapsto(y,-x)$ on $\F_3^2$. All these local and
real conditions are open, and weak approximation over $J$ supplies
them. Auxiliary split primes exist by the usual splitting-prime theorem.

Choose an imaginary quadratic field $K$ and $L=MK$. Its group acts
on two oriented copies of the grid with complex conjugation reversing
orientation. The signed rows and local decomposition generators are
specified below, where indices of the grid are $0,1,2$ (or $\F_3$),
$c$ in the second column denotes the common sign $-1$, and ``split''
means the common sign $+1$. The local element in $M$ is given in its
grid action; all local groups here are unramified cyclic.
\[
\begin{array}{c|c|l|l}
\text{row}&K\text{ at }p&g\text{ on the grid}&\text{nonzero support}\\\hline
w_{xy}=\mathbf1_{x=0}&\text{split}&(x,y+1)&\text{one row}\\
w_{xy}=\mathbf1_{x\in\{1,2\}}&\text{split}&(-x,y+1)&\text{two rows}\\
w_{xy}=\mathbf1_{x=0}-\mathbf1_{y=0}&\text{inert}&(y,-x)&\text{four arms}\\
w_{xy}=\mathbf1_{x=1}-\mathbf1_{x=2}&\text{inert}&(-x,y+1)&\text{two rows}
\end{array}
\]
The first two and last rows use $p$ split in $J$; the third uses $p$
inert in $J$. In the inert-$K$ cases include $c$ in the local
generator. In each case the chosen oriented support of $w$ is a
single orbit, disjoint from its complement: this follows from the
three-cycle on the columns, the transposition on the two occupied
rows in the second and fourth cases, and the four-cycle on the arms
in the third. The corresponding row spaces under the full product
action are the additive space including constants (first and second
rows) and the centered additive space (third and fourth). This can
also be seen by the two-direction rational decomposition in the proof
of Theorem~\ref{thm:grid161}; each displayed nonconstant additive row
has a nonzero component in that four-dimensional irreducible module.
The two integral kernels have minimum lengths four and three.
Lemma~\ref{lem:orbit161} applies with $m=9$, including $p=5$. Since
the grid action is primitive, the degree-nine trace field has no
proper intermediate field. The unique possible proper CM subfield
is the chosen $K$ (two different imaginary quadratic fields in a CM
field of odd half-degree would yield a biquadratic subfield).
For $R_4$ it is split at $p$, so the local norm criterion excludes
a torsion relative norm. The infinitude assertion follows by choosing
the ramified auxiliary split prime $s$ successively outside all
previous ramification sets. The rank-one cases were realized in
Theorem~\ref{thm:exist155} using the primitive $S_9$ action.
\end{proof}

\subsection{The remaining primitive degree-ten actions}\label{sec:fiveedges}
Let $B$ now denote the unsigned $5\times10$ vertex-edge incidence
matrix on the unordered pairs of five elements (so $B_{i,e}=1$ if
$i\in e$). In addition to the oriented cut and cycle lattices
$\mathcal B_5,\mathcal Z_5$ of Section~\ref{sec:graphs156}, define
\[
 D_4=\{B^{\mathsf t}x:x\in\Z^5,\ \sum_i x_i=0\},\qquad
 D_6=\{u\in\Z^{10}:Bu\in\Z\mathbf1\}.
\]
These symbols refer to the ranks of the displayed lattices, not to
root lattices of type $D$.
\begin{lemma}[The two signed lifts of the five-vertex action]
\label{lem:edge161}
Suppose the primitive reciprocal-pair permutation group is $A_5$ or
$S_5$ on the two-subsets of five vertices, and the relation lattice is
nonzero. Up to switching coordinate signs, its signed action is the
ordinary edge-permutation action with common signs, or the oriented
edge action with common signs.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:signprim161} the kernel is the central common-sign
group. The inverse image of $A_5$ splits over this kernel. Indeed use
the usual $(2,3,5)$ presentation of $A_5$. A lift of its order-two
generator squares to the identity: that generator is a double
transposition fixing an unordered pair, and the square of a sign on
that fixed coordinate is $+1$. Choose the sign of a lift of the
order-three generator to give cube one. Changing the sign of the
first lift, if necessary, makes the fifth power of their product one
without changing either other relation. The presentation gives a
section, necessarily injective since it maps back to $A_5$. This
section is unique (any two differ by a common-sign character of the
perfect group $A_5$).

A transitive monomial representation of $A_5$ on these ten lines is
induced from its sign character on one line stabilizer. The stabilizer
is $S_3$ (permutations of the other three vertices, with the
permutation of the given two chosen to make the total sign even).
Its characters to $\{\pm1\}$ are trivial and sign. The former gives
ordinary unordered edges and the latter their oriented edge action:
choose representatives taking the fixed line to each other line,
which fixes the coordinate orientations and identifies the induced
actions. If the permutation group is $S_5$, its lift normalizes the
unique section. After the sign change just made, compare a lift of
an odd permutation to the corresponding canonical ordinary or
oriented action. Their ratio is diagonal and commutes with the
section of $A_5$, since both conjugate the section in the same way.
Transitivity forces this diagonal to be a common sign. This proves
the assertion.
\end{proof}

\begin{theorem}[Complete primitive degree-ten normal forms]
\label{thm:primten161}
For $m=10$ (hence $e=1,\rho=2$) and primitive reciprocal-pair action,
the nonzero relation lattices, up to signed coordinate permutation,
are exactly the candidates in the following table. In the conference
row, height ten is restricted as in Theorem~\ref{thm:conference161}
for $p\ge5$.
\[
\begin{array}{l|r|c|r|r}
\text{lattice}&\text{rank}&\text{possible }h&
\text{first degree}&\text{generator bound}\\\hline
\Z\mathbf1&1&2,4,6,8,10&10&10\\
\mathcal B_5&4&3,4,5&4&4\\
D_4&4&5&6&6\\
\ker_{\Z} B&5&4,6,10&4&4\\
\mathcal Z_5&6&4,6&3&3\\
D_6&6&6&4&5
\end{array}
\]
Every nonzero type and allowed height is realized for every $p\ge7$
subject to the height-ten restriction. The two unsigned new types
$D_4,D_6$ are also realized for $p=5$. The oriented-lattice realization
in characteristic five is not asserted here. The rank-one and
conference cases in characteristic five are covered by the earlier
rank-one construction and Theorem~\ref{thm:conference161}.
\end{theorem}
\begin{proof}
In the 2-transitive case use Theorems~\ref{thm:2trans155}
and~\ref{thm:conf155}. Otherwise apply Lemma~\ref{lem:edge161}.
For ordinary edges the rational permutation module has three pairwise
nonisomorphic irreducible constituents: constants $U_0$, the
four-dimensional space $U_1=B^{\mathsf t}\{x:\sum x_i=0\}$, and
$U_2=\ker_\Q B$ of dimension five. To verify irreducibility, the
stabilizer of an edge in $A_5$ is transitive on each of the sets of
edges sharing one endpoint and disjoint from it. Thus the commutant
of its transitive permutation representation has dimension three.
The three indicated nonzero orthogonal invariant summands, with
$BB^{\mathsf t}=3I+J$, already account for this dimension. The row
space must be a sum of some of these constituents. The case $U_0$
alone violates separation and the zero row space is impossible.
For $W=U_1\oplus U_2$ the kernel is $\Z\mathbf1$ and height is even.
For $W=U_0\oplus U_1$ or $W=U_2$, the kernel is a conference lattice:
the projector onto $U_0\oplus U_1$ is
$B^{\mathsf t}(3I+J)^{-1}B$, with diagonal $1/2$ and off-diagonal
$\pm1/6$, as is its complement. The unique conference normal form
and Theorem~\ref{thm:conference161} apply in either case.

If $W=U_0\oplus U_2$, its generating Newton row has nonzero sum, and
$Bw$ is a nonzero constant vector. The signed stabilizer of such a
row cannot reverse signs, so local support transitivity makes all its
nonzero entries have the same sign. Their support is a nonempty
regular graph on five vertices; its degree is two or four. Degree four
would make the row constant and contradict $W$ being this direct sum.
Degree two gives a five-cycle, so $h=5$ and the kernel is $D_4$.
If $W=U_1$, write $w_{ij}=x_i+x_j$, $\sum x_i=0$. Integrality of
all pair sums implies that the $x_i$ are either all integral or all
half-integral with fractional part $1/2$, by subtracting pairs
and then doubling; the second case is inconsistent with sum zero
for five vertices. Hence the $x_i$ are integers. Differences between
any two of them have absolute value at most two by subtracting
entries sharing a third vertex. The nonzero zero-sum list has
maximum at least one and minimum at most minus one, so these are
exactly one and minus one. Neither value can occur twice (a pair
sum would then have absolute value two). Thus $w$ has exactly six
nonzero entries, the difference of two full stars, and its kernel is
$D_6$. The remaining row space is the full regular case.

For oriented edges the rational module is the exterior square of the
five-dimensional vertex-permutation module. It splits as the cut
space of dimension four and the cycle space of dimension six, with
neither further reducible over $\Q$ even under $A_5$. For the latter
claim, the four-dimensional augmentation module is irreducible by
2-transitivity on the five vertices. Its exterior square has
character values $6,-2,0,1,1$ on the identity, involutions, order-three
and the two order-five classes, respectively (from the exterior-square
character identity); in particular it has no trivial summand.
A nontrivial rational representation of $A_5$ has dimension at least
four: by simplicity it is faithful, and an element of order five
requires a nontrivial fifth cyclotomic factor of degree four.
Therefore the six-dimensional rational summand cannot split. The
same dimension argument and the character calculation show no
nonzero trivial summand in either constituent. They are nonisomorphic,
so the only nonzero proper row spaces are cut and cycle. For a cut
row its integral potential has two consecutive levels, giving
support $a(5-a)=4$ or $6$. For a cycle row the support graph has an
Eulerian orientation and every nonisolated vertex has degree two or
four. Edge transitivity forces equal degrees or a bipartite graph
with two degree classes. The latter with degrees two and four is
impossible on five vertices: a degree-four vertex needs four vertices
of degree two, which would have only one possible neighbor of degree
four. In the equal-degree-two case there is a single cycle of length
three, four or five. Equal degree four would give a regular tournament
on $K_5$. Its decomposition group, projected to $S_5$, would be
solvable and transitive on unordered pairs, hence $C_5\rtimes C_4$
by the argument of Theorem~\ref{thm:conference161}. The signed
stabilizer projects injectively to $S_5$, so its orientation reversal
is a character. A square of an order-four element in this affine
group is a double transposition, exchanging the endpoints of an edge,
but has common sign $+1$ as a square. This cannot preserve the
orientation of that edge, a contradiction. Thus only the three
cycle lengths occur. The kernels are respectively $\mathcal Z_5$
and $\mathcal B_5$, with minimum generation as in
Lemma~\ref{lem:graphspan156}.

We verify the remaining integral statements. As above $U_1\cap\Z^{10}
=D_4$ by the common-half-integrality argument. Its generators are
$B^{\mathsf t}(e_i-e_j)$ of norm six. In any nonzero zero-sum integral
$x$, choose a maximum $x_i\ge1$ and minimum $x_j\le-1$; for the
three other vertices $k$, $|x_i+x_k|+|x_j+x_k|\ge x_i-x_j\ge2$.
Thus the norm is at least six. Equality requires exactly one $+1$
and one $-1$, all others zero (the remaining three pair sums must
vanish). The conference kernel is generated in length four by
\eqref{eq:confB161}. For $D_6$, the common sum $s$ of $Bu$ is even,
since $5s=2\sum u_e$. A five-cycle incidence vector has common sum
two, and subtraction of a multiple of it leaves $\ker_{\Z}B$.
This gives the length-five generators; a nonzero common sum forces
$\|u\|_1\ge5$, while the kernel has minimum four. In particular the
bound five in this case is optimal as an integral generation bound.
These arguments prove the table.

For realization, the rank-one cases follow from
Theorem~\ref{thm:exist155}, the conference cases from
Theorem~\ref{thm:conference161}, and the oriented cut cases and
height-four oriented cycle case from Theorem~\ref{thm:graphreal156}.
For the additional height-six oriented cycle case use the same
ordered-edge action and choose local unramified Frobenius
$(1\ 2)(3\ 4\ 5)$ with $K_0$ split at $p$. The six directed edges
from the first two to the last three are a single orbit disjoint
from its reverse; their row is a gradient and spans the cut space
under $S_5$. Lemma~\ref{lem:orbit161} applies for $p\ge7$.
For $D_4,D_6$ use a totally real $S_5$-extension $M$ obtained by the
same weak-approximation method as for $S_6$, and use the ordinary
two-subset action with common signs from an imaginary quadratic
field $K$ disjoint from $M$. For $D_4$ the local Frobenius is a
five-cycle on the vertices and $K$ is split at $p$; the row is the
indicator of its orbit of five polygon edges. It has $Bw=2\mathbf1$
and is nonconstant, so spans $U_0\oplus U_2$. For $D_6$, use the
unramified permutation $(1\ 2)(3\ 4\ 5)$ and $K$ inert at $p$;
its signed local generator is $(g,c)$, with a single oriented support
orbit for the row $B^{\mathsf t}(e_1-e_2)$ of length six (alternating
between the two stars away from their common edge). It spans $U_1$.
Their kernels have minimum lengths six and four, as proved above.
In these ordinary-edge cases the action on the twenty embeddings
consists of duplicated permutations and common reversal of ten
pairs, hence is even. Thus Ito's characteristic-five discriminant
condition applies also to these two cases. All examples have relation
values one by Lemma~\ref{lem:orbit161}. The fresh ramified auxiliary
prime argument again permits infinitely many different fields. This
completes the realizations with the stated characteristic restrictions.
\end{proof}

\section{Sign kernels and half-degree nine}\label{sec:degree9_164}
\subsection{An arithmetic reduction via the sign kernel}
Let $G$ be the signed Galois group of a separated spectrum, $H$ its
permutation image on the $m$ reciprocal pairs, and $N=\ker(G\to H)$.
Write $W=\operatorname{row}_{\Q}(M_X)$ and $U=W^\perp$. As in Section~\ref{sec:uniform159}, $m\le10$, the rows form a single orbit, each has $t=h/e$ entries of absolute value one, and a subgroup of the stabilizer of each row is transitive on its support. Separation excludes every nonzero element of $U\cap\Z^m$ of length at most two.

We use the block decomposition of \cite[Lemmas~3.10--3.11, Remark~3.19 and Theorem~3.20]{DKZAngle2024}, together with the K3 support restrictions.
\begin{theorem}[Complete reduction for nonconstant sign kernels]
\label{thm:sign164}
Suppose $N\ne\{I,-I\}$ and $\Lambda_X\ne0$. Partition the reciprocal-pair
coordinates by equality of their sign characters on $N$. Then, after
signed coordinate permutation, the blocks have a common size $b$, there
are $c=m/b>1$ blocks, and
\[
 \Lambda_X=\{(a_1^b,\ldots,a_c^b):a_j\in\Z\}.
\]
The possibilities for $(m,b,c,t)$ are confined to the following table:
\[
\begin{array}{c|c|c|c|c}
 m&b&c&t&\text{minimum length}\\\hline
6&3&2&2,4&3\\
8&4&2&2,4,8&4\\
9&3&3&2,4,6&3\\
10&5&2&2,4,8&5
\end{array}
\]
In particular every nonzero relation is an integral combination of relative norm relations from CM subfields of degree $2c$. There is no exceptional nonconstant-sign-kernel case in any other half-degree at most ten. The table is a necessary classification with respect to the specified sign kernel; it is not a realization assertion for every particular sign group or every local prime.
\end{theorem}
\begin{proof}
The coordinate characters of the elementary abelian group $N$ take
values in $\{1,-1\}$. Its character idempotents are rational diagonal
projectors onto the indicated blocks. They split $W$ and $U$ as
orthogonal sums of their restrictions to the blocks. The full Galois
group permutes the blocks transitively, and each block stabilizer is
transitive on its coordinates. All blocks consequently have the same
size and the same restricted relation rank. The possibility $c=1$
would make every element of $N$ a common sign, contrary to the
hypothesis. Blocks of size one or two cannot support a nonzero
restricted relation: in size two the restricted row space is spanned
by vectors in $\{0,\pm1\}^2$, is coordinate-transitive and nonzero;
if deficient it has a weight-two kernel vector. Thus $3\le b\le5$.

Let $w$ be a Newton row. Its occupied blocks all contain the same
number $s$ of nonzero entries: use transitivity on the support by its
local stabilizer, which permutes the blocks. Moreover all nonzero
projected rows on a fixed block constitute a single orbit under that
block's stabilizer. To see this, if two projected rows arise from
$g_1w,g_2w$, transport their preimage blocks into one another by a
member of the stabilizer of $w$ transitive on its support. Composing
with $g_1,g_2$ gives the claimed block-stabilizer element. Hence the
restricted row space has precisely the hypotheses of the prime
half-degree argument when $b=3,5$, and the rank-eight argument when
$b=4$. More explicitly, the prime cyclic argument of
Theorem~\ref{thm:prime155} uses only transitivity and exclusion of
length at most two; the proof of Theorem~\ref{thm:rank8} uses only
constant row weight and these same signed-orbit hypotheses. They
imply that the nonzero restricted kernel has rank one and is spanned
by a full sign vector on the block. Alternatively, for $b=4$, odd $s$
is regular by the binary parity argument, $s=2$ is handled by the
signed graph classification, and $s=4$ forces row rank at least three
by distinguishing the four columns up to sign. In every case a sign
change within the block makes the primitive kernel vector its indicator.
Saturation and the rational direct sum now give the displayed
\emph{integral} lattice.

Every occupied block has sum zero in a Newton row, so $s$ is positive
even, at most $b$, and $t=as$ for $1\le a\le c$. Since $bc\le10$,
this gives exactly the restrictions in the table. For the norm
statement fix a block $B$ and its indicator $v_B$ in the switched
coordinates. Its setwise stabilizer $G_B$ acts on $\Q v_B$ by a sign.
Let $J_B$ be the kernel of that character. Complex conjugation belongs
to $G_B$ and sends $v_B$ to $-v_B$, so $[G:J_B]=2c$. Put $K_B=L^{J_B}$
in the normal CM splitting field $L$. This is a CM field. If $i\in B$,
the stabilizer of the selected root $\alpha_i$ fixes $v_B$, hence
$K_B\subseteq\Q(\alpha_i)$. The orbit of $\alpha_i$ under $J_B$ is
exactly the selected roots of $B$: transitivity of $G_B$ and the
common sign adjustment by conjugation prove this assertion. Therefore
$N_{\Q(\alpha_i)/K_B}(\alpha_i)=\prod_{j\in B}\alpha_j$ is torsion and
has exponent vector $v_B$. The block indicators are an integral basis.
\end{proof}

\subsection{The rational regular module in degree nine}
\begin{lemma}[Odd regular subgroup at degree nine]
\label{lem:regular9_164}
Any signed permutation group on nine coordinates with transitive
permutation image contains a subgroup isomorphic to $C_9$ or $C_3^2$
acting regularly on the coordinates. Independent coordinate sign
changes make this subgroup act by ordinary permutations.
\end{lemma}
\begin{proof}
This is a special case of the standard structure theory of transitive groups of prime-squared degree (see \cite{DobsonWitte2002}); for completeness we give an elementary argument. A Sylow three-subgroup of a transitive group of degree nine is
transitive: a Sylow subgroup containing a Sylow subgroup of a point
stabilizer has orbit of size nine, and all Sylow subgroups are conjugate.
In such a permutation three-group, a central element $z$ of order three
is fixed-point-free (a central element fixing one point fixes the whole
transitive set). Its orbits are three blocks. Choose a group element
$g$ inducing a three-cycle on those blocks. If its order is nine, its
permutation is a nine-cycle. Otherwise it has order three; it commutes
with $z$, and $\langle g,z\rangle\cong C_3^2$ acts transitively and thus
regularly. These are the only orders possible for a three-element of
$S_9$. The inverse image of either regular subgroup in the signed group
has order $9|N|$ with $|N|$ a power of two. A Sylow three-subgroup maps
isomorphically onto the regular subgroup. Choose the orientation of
each coordinate by transporting one oriented coordinate by this
regular action. There is no ambiguity because its stabilizer is trivial.
\end{proof}

For arrays with three consecutive blocks of three coordinates, put
\[
 T_{3,3}^{0}=\{(a^3,b^3,c^3):a+b+c=0\},\qquad
 T_{3,3}=\{(a^3,b^3,c^3):a,b,c\in\Z\}.
\]
Recall the two grid lattices $R_4,R_5$ of Section~\ref{sec:primitive161}:
$R_4$ has every row and column sum zero, and $R_5$ has all row and column
sums equal. The subscripts of $R_4,R_5$ are ranks; $T_{3,3}$ denotes three independent triple blocks and the superscript $0$ imposes the sum-zero constraint on the three block values.

\begin{theorem}[Complete classification in half-degree nine]
\label{thm:complete9_164}
Let $m=9$ in the separated spectrum of a finite-height K3 surface.
Then $e=1$, $\rho=4$. Without any primitivity, two-transitivity or
sign-kernel hypothesis, the complete nonzero integral relation lattice,
up to signed coordinate permutation, and its possible heights are as follows:
\[
\begin{array}{c|r|c|c|r}
 \Lambda_X&\rk\Lambda_X&h&d&\text{ordered first excess}\\\hline
 \Z\mathbf1&1&2,4,6,8&9&2\cdot9!\\
 T_{3,3}^{0}&2&3,6&6&4320\\
 T_{3,3}&3&2,4,6&3&36\\
 R_4&4&3,6&4&432\\
 R_5&5&4,6&3&72
\end{array}
\]
Here $d$ is the minimum nonzero $\ell^1$-length. Each lattice is
integrally generated by its minimum vectors. The respective symmetric
first excess dimensions are $2,6,6,18,12$. The zero lattice is possible
at every height. Every listed nonzero type-height pair, and the zero
lattice at every height, is realized on an actual K3 surface over a
finite extension for each $p\ge5$; see Theorem~\ref{thm:real9_164}.
The classification of necessary types itself is valid in every
characteristic.
\end{theorem}
\begin{proof}
We work over $\Q$ and set $U=\Lambda_X\otimes\Q$. Use
Lemma~\ref{lem:regular9_164}. The rational regular module for $C_9$ is
$\Q\oplus\Q(\zeta_3)\oplus\Q(\zeta_9)$; the summands have dimensions
$1,2,6$, with no multiplicities. The degree-six summand is the space of
vectors with sum zero on each of the three congruence classes modulo
three. It contains differences of two coordinates, so it cannot occur
in $U$. Thus $U$ is zero, the constant line, the rank-two repeated-triple
plane or the rank-three repeated-triple space.

For $C_3^2$ the rational regular module is the direct sum of the
constant line and four distinct simple two-dimensional modules, one
for each line in the dual plane. The module indexed by a linear form
consists of mean-zero rational functions constant on its level sets.
If $U$ contains at least three of the four modules, its orthogonal
complement is contained in the constants plus at most one such module.
The difference of two coordinate vectors on the same level set of
that form then belongs to $U$, contradicting separation. Thus $U$
contains at most two of the two-dimensional modules. With none or one,
we obtain the preceding four possibilities. With two, choose the two
complementary dual directions as grid coordinates; they are linearly
independent. The sum of these complementary modules is the mean-zero
additive arrays $w_{ij}=a_i+b_j$ and adjoining constants gives all
additive arrays. Consequently the two new possibilities for $U$ are
$R_4\otimes\Q$ and $R_5\otimes\Q$. These arguments exhaust the rational
submodules even when the regular subgroup is not normal in $G$.
Intersecting with $\Z^9$ gives exactly the displayed saturated
integral lattices.

We next derive all the necessary heights, not assuming the signs on
$G$ are common a priori. The rank-one case is balanced, hence has even
height. For $T_{3,3}$, the equality-up-to-sign classes of coordinate
functionals on $U$ are exactly its three triples. The signed group
preserves this partition; each occupied block of a row has sum zero,
so has exactly two occupied coordinates, giving heights $2,4,6$.
For $T_{3,3}^{0}$, the coordinate-functional classes are again exactly the
three triples, and preserving the relation $a+b+c=0$ forces all the
block signs to be common. The three block sums in a row of $W$ agree.
If they were zero on one row, the entire orbit would lie in the
six-dimensional sum-zero block space, contradicting $\dim W=7$.
Thus the common sum is nonzero. A signed permutation fixing that row
cannot use common sign minus. Local support transitivity forces all
occupied entries to have the same sign and all blocks to have the
same occupied count. This gives $h=3,6,9$, and $h=9$ would make the
row constant and span only a line, so it is excluded.

For the two grids, write $J_3$ for the $3\times3$ all-ones matrix.
The projector of $R_4$ is $(I-J_3/3)\otimes(I-J_3/3)$; that of $R_5$
adds $J_9/9$. Their off-diagonal entries are respectively $-2/9,1/9$
and $-1/9,2/9$, according to whether the two coordinates share a row
or column or share neither. The absolute values distinguish the two
cases. Any signed permutation preserving $U$ therefore preserves the
rook graph (adjacency means sharing a row or column). Its permutation
part also preserves the actual projector entries, and none of the
off-diagonal entries is zero. Commuting with the projector forces every
pair of coordinate signs to have product $+1$. Thus the whole signed
group acts by ordinary grid symmetries and common signs. This proves
that the additive-array argument of Theorem~\ref{thm:grid161} works
without primitivity; we spell out the height test. If both additive
lists $a_i,b_j$ vary, their integral differences force each to have
range one, so the three possible entries are $-1,0,1$. If the upper
levels have sizes $a,b\in\{1,2\}$, the two signs have multiplicities
$ab,(3-a)(3-b)$. A row stabilizer transitive on its support must be
able to interchange the signs, so these multiplicities are equal.
It follows that $a+b=3$, the support has size four, and the mean is
zero. This is allowed for $R_5$, but not $R_4$, whose row space contains
constants and must be spanned by one orbit. If only one list varies,
the array is constant along rows or columns. One nonzero entry of the
list gives weight three and nonzero mean; two entries give weight six,
with zero mean for opposite signs and nonzero mean for equal signs.
Three nonzero entries would be constant, or have unequal positive and
negative counts. Neither is admissible (by row-space rank or local
transitivity, respectively). This gives $R_4$ at $3,6$ and $R_5$ at $4,6$.

The minimum vectors of $T_{3,3}$ are the three block indicators and their
negatives; those of $T_{3,3}^{0}$ are the six signed differences of two
block indicators. They generate their respective lattices. The
rank-one minimum vectors are $\pm\mathbf1$. For $R_4$ the 18 signed
rectangles generate by anchoring at one row and one column. For $R_5$
the 12 signed permutation matrices generate: differences of suitable
permutation matrices give every signed rectangle, and a permutation
matrix supplies common sum one. These are all the respective minima
by the row and column constraints. All minimum vectors have entries
in $\{0,\pm1\}$, so, since $e=1$, each contributes precisely $d!$
ordered tensor eigenlines and one symmetric eigenline. This proves
the counts and integral generation.
\end{proof}

\begin{theorem}[Sharp realization of the complete degree-nine table]
\label{thm:real9_164}
Every type-height pair in Theorem~\ref{thm:complete9_164} is realized
for every prime $p\ge5$ by a K3 surface over a finite extension of
$\F_p$, with all relations of value one. For the new $T_{3,3}$ cases the
Frobenius fields may be taken pairwise distinct in infinitely many
ways, and the sign kernel may be chosen nonconstant.
\end{theorem}
\begin{proof}
The rank-one, rank-two and two grid cases are exactly
Theorems~\ref{thm:exist155}, \ref{thm:realranktwo159} and
\ref{thm:gridreal161}. For the regular case, the construction in the
proof of Theorem~\ref{thm:rank12real157} works in degree nine: prescribe
a totally real $S_9$ field with one unramified degree-$h$ local factor,
choose a totally positive element whose negative is a square at that
factor and whose conjugate negative squareclasses are independent
by private valuations at a fresh split prime. The resulting CM field
has full sign kernel, and the orbit of a nonzero row spans all nine
coordinates. The degree bound in Ito's Theorem 1.3 covers $p=5$.

For $T_{3,3}$, write $h=2a$ with $a=1,2,3$. Choose a totally real cubic
field $R$ with normal closure $M_0$ of group $S_3$ and a distinguished
unramified place of degree $a$ at $p$. This follows by weak approximation
from the open local factorization conditions, an auxiliary Eisenstein
condition, and a private transposition at an auxiliary prime. Choose
$b\in R$ totally positive such that $R(\sqrt{-b})/R$ is unramified
quadratic at the distinguished place. At a rational prime split in
$M_0$, impose odd valuation of $b$ at one of the three places of $R$,
and zero at the other two. Weak approximation gives these simultaneous
conditions. The three conjugate classes of $-b$ in
$M_0^\times/M_0^{\times2}$ are independent (use their valuations at
conjugate primes). Put $K_0=R(\sqrt{-b})$ and let $L_0$ be its normal
closure. It is CM and $\Gal(L_0/M_0)=C_2^3$, acting independently by
conjugation within the three reciprocal pairs of embeddings of $K_0$.

Choose a totally real cubic extension $F/R$ with local factorization
$(2,1)$, unramified, at the distinguished place. We arrange that the
three conjugate cubic splitting fields together have Galois group
$S_3^3$ over $L_0$. Here are sufficient auxiliary conditions on a monic
cubic defining $F/R$. At a rational prime splitting completely in
$L_0$, impose Eisenstein at one place of $R$; at another such rational
prime impose a ramified quadratic and a linear factor at one place of
$R$, and three split factors at the other two. At every real embedding
impose three distinct real roots. These are simultaneous nonempty open
conditions on coefficients by weak approximation. Because the
auxiliary primes split in $L_0$, the Eisenstein condition forces each
conjugate cubic to be irreducible over $L_0$. The ramified quadratic
condition supplies a transposition in each conjugate group, which
therefore is $S_3$. In the combined splitting field inertia at a
suitable prime above the second auxiliary prime acts by a transposition
in precisely one factor; the other two are split there. Conjugating by
the total group supplies such elements for each factor. Since the
projection onto each $S_3$ is surjective and transpositions normally
generate it, the full subdirect product contains each individual
$S_3$ factor, hence is $S_3^3$.

Set $E=FK_0$, a CM field of degree eighteen. Its reciprocal pairs are
arranged in three triples indexed by the real embeddings of $R$;
orient each triple using a selected embedding of $K_0$. The degree-two
unramified local factor of $F$ over the distinguished completion of
$R$ has degree $2a$ over $\Q_p$ and contains the local quadratic
extension of $K_0/R$. Thus it splits into two conjugate places of $E$
of degree $2a$. Choose one of them. Its signed row has two opposite
entries in each of $a$ triples, and zero in the others: the local
Frobenius after $a$ steps interchanges the two cubic embeddings in
each occupied triple and also the two orientations of $K_0$. The
independent $S_3$ permutations over $L_0$ give the full augmentation
space within each occupied block by taking differences of rows.
Transitivity on blocks gives all three augmentation spaces. Every row
has zero sum in each block (the action permutes the blocks and uses
constant signs within each). Therefore $W$ is their direct sum and
$\Lambda_X=T_{3,3}$. The independent conjugations of $K_0$ lift to the
normal closure of $E$; adjusting their permutations within blocks
by $S_3^3$ gives a sign kernel containing the three independent block
signs. In particular this realization lies in the nonconstant-sign
case of Theorem~\ref{thm:sign164}.

The minimum norm is three. Lemma~\ref{lem:orbit161}, or its direct
principalization proof, supplies a separated candidate, with all
relations of value one, and Ito realizes it since $m=9$. The normal
closure group is faithful on the embeddings of $E$; ramification at a
fresh auxiliary prime used for the cubic extension distinguishes its
normal closure from any previously constructed ones. Choosing the
auxiliary prime outside a given finite set thus gives infinitely many
fields.
\end{proof}

\subsection{A rank restriction in half-degree ten and the remaining cases}
\begin{proposition}[All possible ranks in half-degree ten]
\label{prop:rank10_164}
For a separated spectrum with $m=10$, the only possible values of
$\rk\Lambda_X$ are $0,1,2,4,5,6$. Every nonzero rank in this list is
realized in characteristic at least seven by the earlier constructions.

\end{proposition}
\begin{proof}
A transitive group of degree ten contains an element of order five
with cycle type $(5,5)$. Indeed the Sylow five-subgroups of $S_{10}$
are $C_5^2$ generated by disjoint cycles. If a Sylow five-subgroup of
the transitive image has order 25, it contains their product; if it
has order five, the point stabilizer has order prime to five by
orbit--stabilizer, so its generator fixes no point. Lifting the cyclic
order-five group through the sign kernel via a Sylow five-subgroup of
the inverse image gives an order-five signed element. Its signs can
be switched away separately along the two cycles because their
products are positive. Thus the rational module under this element
is $\Q^2\oplus\Q(\zeta_5)^2$. Any invariant $U$ has dimension $a+4b$
with $0\le a,b\le2$. If $b=2$, the full augmentation space of either
cycle is contained in $U$, contrary to separation. Hence $b\le1$,
giving precisely the stated rank restriction. The realization
assertion follows for ranks one and two from
Theorems~\ref{thm:exist155}, \ref{thm:realranktwo159}, and for the
other ranks from Theorem~\ref{thm:primten161} and the conference
realization theorem. We use only the original large-characteristic
realization range here.
\end{proof}

\subsection{Independent exact orbit check in degree nine}\label{sec:ninecheck}
The following check is not used to prove the rational-module exhaustion
or the number-field realization. It independently checks the local
support-transitivity and row-span restrictions for the five normal
forms by enumerating the $3^9$ possible cube rows and using their
maximal signed stabilizers. In the rank-one case use all coordinate
permutations and the global sign, for $T_{3,3}^{0}$ the full triple wreath
permutations and the global sign, for $T_{3,3}$ triple wreath permutations
and the independent block signs, and for the grids the independent
row and column permutations, transpose and global sign. These are
maximal by the coordinate-functional and projector arguments above;
the rook graph has precisely the six row and column triples as its
maximal cliques, which proves its automorphism description.
The accepted row counts for each fixed normal form are
\[
\begin{array}{c|rrrrrrrr}
 &h=2&3&4&5&6&7&8&9\\\hline
\Z\mathbf1&72&0&756&0&1680&0&630&0\\
T_{3,3}^{0}&0&54&0&0&54&0&0&0\\
T_{3,3}&18&0&108&0&216&0&0&0\\
R_4&0&12&0&0&12&0&0&0\\
R_5&0&0&18&0&12&0&0&0
\end{array}
\]
Each nonzero entry comprises one orbit under that maximal stabilizer.
The counts refer to abstract rows. The program \texttt{check\_orbits.py} computes each orbit and tests the rational rank of the support-transitive ones. To test support transitivity it follows a marked support position along with the row and checks which positions can be reached upon returning to the initial row.

\section{Completion of the half-degree-eight and half-degree-ten classifications}
\label{sec:complete165}

For $m=8,10$, cyclic subgroups reduce the remaining possibilities to finite lists of rational projectors. We test the orbit and support conditions of Lemma~\ref{uni:proj313} on these lists, then construct CM fields for the surviving types.

\subsection{The two additional families}
For $s\ge3$ define the saturated lattice of repeated pairs
\[
 P_s=\{(a_1,a_1,\ldots,a_s,a_s):a_i\in\Z,\ \sum_i a_i=0\}
       \subset\Z^{2s}.
\]
Thus $P_3=L_{2,4}$ in Section~\ref{sec:rank12_157}. Let $B_s^{\pm}$
be the $s\times 2s$ matrix whose successive pairs of columns are
$e_i+e_{i+1},e_i-e_{i+1}$, with vertex indices modulo $s$, and put
\[
 C_s^{\pm}=\ker_{\Z}B_s^{\pm}.
\]
The two column directions at each edge distinguish this lattice
from the usual oriented cycle lattice. We will use $s=4,5$.
The rank of $P_s$ is $s-1$. Since $B_s^{\pm}(B_s^{\pm})^t=4I_s$,
$C_s^{\pm}$ has rank $s$ and its orthogonal row projector is
$(B_s^{\pm})^t B_s^{\pm}/4$.

\begin{lemma}[Integral generators and first packets]
\label{lem:polygon165}
For $s=4,5$, the lattice $P_s$ has minimum nonzero $\ell^1$-length
four, with $s(s-1)$ minimizers, and is generated by these minimizers.
The lattice $C_s^{\pm}$ is isomorphic to
\[
 \{x\in\Z^s:x_1\equiv\cdots\equiv x_s\pmod 2\},
 \quad
 a_i=(x_i-x_{i+1})/2,\quad b_i=(x_i+x_{i+1})/2,
\]
where $(a_i,b_i)$ are its coordinates on the two columns of edge $i$.
It has minimum length four, with $24$ minimizers for $s=4$ and $10$
for $s=5$. It is generated in lengths at most $s$, and length five
is necessary for integral generation when $s=5$. In all four
lattices the minimum vectors belong to the ternary cube. Their
first ordered exceptional tensor dimensions (multiplicity one) are
$288,576,480,240$ for $P_4,C_4^{\pm},P_5,C_5^{\pm}$ respectively.
\end{lemma}
\begin{proof}
For $P_s$ use Lemma~\ref{uni:pairs313}. For $C_s^\pm$ the vertex
constraint $a_i+b_i+a_{i-1}-b_{i-1}=0$ gives the parity parametrization
with $x_i=a_i+b_i$. Theorem~\ref{uni:polygon313} gives the complete
Graver degree polynomial, in particular the first lengths and counts
$4:24$ for $s=4$ and $4:10$ for $s=5$. The even units and one odd
potential generate integrally in lengths four and $s$; if $s=5$ the
length-four vectors are all even and cannot generate the odd coset.
The length-four vectors in both cases are ternary, as are the
$P_s$ minima. Each yields $4!$ distinct orderings. This gives the four
claimed dimensions.
\end{proof}

\subsection{Finite projector exhaustion}
\begin{theorem}[The complete lists in half-degrees eight and ten]
\label{thm:lastclass165}
Suppose the separated spectrum has $m=8$ or $10$; necessarily $e=1$.
Up to signed coordinate permutation the only possible nonzero lattices
and their height restrictions are in the following tables. Here $T_{b,2}$
denotes two independent constant blocks of length $b$ (rank two);
$\mathcal B_5,\mathcal Z_5,D_4,D_6$ and $\ker_{\Z} B$ are as in
Theorem~\ref{thm:primten161}. The last column bounds integral
generator length, not an algebraicity threshold proved to be necessary.
\[
\begin{array}{c|l|r|c|r|r}
 m&\Lambda_X&\rk&h&\min\|u\|_1&\text{gen. bound}\\\hline
 8&\Z\mathbf1&1&2,4,6,8&8&8\\
 8&T_{4,2}&2&2,4,8&4&4\\
 8&P_4&3&4&4&4\\
 8&C_4^{\pm}&4&4,8&4&4\\\hline
 10&\Z\mathbf1&1&2,4,6,8,10&10&10\\
 10&T_{5,2}&2&2,4,8&5&5\\
 10&P_5&4&5&4&4\\
 10&\mathcal B_5&4&3,4,5&4&4\\
 10&D_4&4&5&6&6\\
 10&C_5^{\pm}&5&4,5&4&5\\
 10&\ker_{\Z}B&5&4,6,10^*&4&4\\
 10&\mathcal Z_5&6&4,6&3&3\\
 10&D_6&6&6&4&5
\end{array}
\]
Here $10^*$ requires $p=5$ or $p\equiv2,3\pmod5$ (for primes at
least five this is the exact local restriction). The necessary tests do not exclude the zero lattice at any height. These lists impose no primitivity or
other permutation-group hypothesis. All entries and heights subject
to this restriction are realized for every $p\ge7$ by
Theorem~\ref{thm:allreal165} below.
\end{theorem}
\begin{proof}
Write $W=\operatorname{row}_{\Q}M_X$, $r=\dim W$ and $Q_W$ for its
orthogonal projector. Lemma~\ref{uni:proj313} gives
\begin{equation}\label{eq:diag165}
 (Q_W)_{ii}=r/m,\qquad |(Q_W)_{ij}|<r/m\quad(i\ne j).
\end{equation}
Its bound $m\le(3^r-1)/2$ gives $r\ge3$ in the two half-degrees.

The rank-one and rank-two cases are already established in
Proposition~\ref{prop:norm155} and Theorem~\ref{thm:ranktwo159}.
Theorem~\ref{thm:sign164} deals with every nonconstant sign kernel,
so in the remaining cases assume that the sign kernel is
$\{I,-I\}$. We give two exhaustive projector constructions. Each
uses only necessary properties, so that their enumerations may
initially include non-Galois candidates.

\emph{Degree eight.} It suffices to take $r=3,4,5$. A Sylow
$2$-subgroup $H_2$ of the coordinate permutation image is transitive:
a Sylow subgroup containing a Sylow subgroup of a point stabilizer
has orbit of size eight, and Sylow conjugacy then applies. The inverse
image $G_2$ of $H_2$ in the signed group is a $2$-group. Choose a
central involution $z$ of $H_2$; it has no fixed point, because a
central element fixing a point of a transitive set fixes every point.
For a lift $J\in G_2$, $J^2=I$ or $-I$, and every conjugate of $J$ in
$G_2$ equals $J$ or $-J$. Normalize the four pairs of $z$ by independent
coordinate switches.

If $J^2=I$, take $J(x,y)=(y,x)$, $x,y\in\Q^4$. Its two eigenspaces
identify with $\Q^4$ by the normalized pair-sum and pair-difference
bases. Write $A,B$ for the projectors onto the components of $W$ in
these bases. Both ranks are positive, since a zero component would
make two of the original coordinate functionals proportional. Each
component is spanned by vectors in $\{-2,-1,0,1,2\}^4$: project the
actual rows using $x\pm y$. The overall projector is
\begin{equation}\label{eq:invol165}
 Q_W=\tfrac12\begin{pmatrix}A+B&A-B\\A-B&A+B\end{pmatrix}.
\end{equation}
If no conjugation in $G_2$ swaps these components, the projectors on the individual components are invariant under a transitive signed
action. Indeed $G_2$ commutes with $J$ in this case and permutes the four $z$-pairs transitively. In each normalized eigenbasis the matrix induced by an element of $G_2$ sends the basis vector of a pair to the basis vector of its image pair, up to sign. Hence $A$ and $B$ each have constant diagonal. In dimension
four the constant-diagonal projectors of rank one are precisely
$v v^t/4$ for $v\in\{\pm1\}^4$; those of rank three are their
complements; rank four is the identity. For rank two enumerate the
spans of two independent vectors of the indicated five-valued cube.
Signed permutations of the four coordinates allow the first vector
to be sorted in nonnegative order. Testing all second vectors and
then restoring the full signed orbits enumerates the rank-two
projectors. Combine all constant-diagonal candidates with ranks
summing to $r$, using \eqref{eq:invol165}.

If some element conjugates $J$ to $-J$, it exchanges the components.
They therefore have equal dimension, necessarily two (because
$r\in\{3,4,5\}$). The exchanging signed permutation preserves the
four pairs of $z$ and induces a signed coordinate permutation between
the two normalized pair bases. Hence $A$ and $B$ are signed-permutation
equivalent. We need only one representative of each rank-two plane
class for $A$, with $B$ running over its signed orbit and with
$A_{ii}+B_{ii}=1$. This normalization is legitimate: an identical
signed permutation on the two sets of four coordinates of
\eqref{eq:invol165} conjugates both component projectors together.
We again use the same exhaustive cube-plane list.

If $J^2=-I$, normalize $J(x,y)=(-y,x)$ and identify the space with
$\Q(i)^4$. The rank $r$ is even, so $r=4$ and $W$ is a complex
$2$-plane spanned by two independent Gaussian-integer cube vectors.
For the first vector, rotations of each coordinate by a power of
$i$, and permutations of the four coordinates, reduce its entries
to a sorted pattern of $0,1,1+i$. These transformations are signed
coordinate permutations of the original eight-dimensional space.
Enumerate every ternary real and imaginary part of the second vector.
Compute the Hermitian projector by the two-vector Gram inverse and
impose diagonal $1/2$. Its real representation is
$\left(\begin{smallmatrix}\Re Q&-\Im Q\\\Im Q&\Re Q\end{smallmatrix}\right)$.
Testing \eqref{eq:diag165} in these three cases covers every possible
$W$, without needing a list of the transitive groups of degree eight.

\emph{Degree ten.} By Proposition~\ref{prop:rank10_164} we need only
$r=4,5,6$. That proof gives a signed element of order five which, after
switching, acts by simultaneous cyclic permutation of two blocks of
five. Write this permutation as $g$. The rational module is
$\Q^2\oplus\Q(\zeta_5)^2$. Since $4\le r\le6$, $W$ contains exactly one
copy of the nontrivial four-dimensional module (zero copies would
force $r\le2$, two copies $r\ge8$). Consequently the four-dimensional
augmentation component of $W$ is the span of $g^i w-w$ for
$i=1,2,3,4$, for any actual Newton row with nonzero augmentation part.
Such a row exists because the rows span $W$. Independent cyclic shifts
and independent common sign switches on the two five-blocks commute
with $g$; their interchange also normalizes it. We may therefore
normalize each five-entry ternary block up to its rotations and sign,
and order the two blocks. There are $26$ block representatives. Take
all unordered pairs of these block representatives with repetition,
keep the rank-four difference spans, and form their exact projectors.
There are $230$ distinct reduced difference spans in these normalized
coordinates. The rational projections onto the constant component and the augmentation component are the averaging idempotent $\frac15\sum_{i=0}^4g^i$ and its complement; both preserve $W$. Thus the constant component of $W$ is independent of the augmentation component and is either zero, the entire
two-dimensional space, or a line spanned by $(a^5,b^5)$ with integers
$|a|,|b|\le5$: in the last case choose a row whose projection onto that
component is nonzero, and use its block sums. Include all these lines
up to common scaling. Orthogonally add the constant projector to
each augmentation projector and impose \eqref{eq:diag165}.

\emph{Exact finishing tests, common to both degrees.} The exhaustive
program of Appendix~\ref{sec:audit165} implements these constructions
and uses the following additional finite operations. Represent a
projector by $M/d$, with $d>0$ integral, $M$ integral symmetric and
$\gcd(d,M_{ij})=1$. Reject differing absolute row multisets. Identify
signed-equivalent matrices by searching all maps $i\mapsto\pi(i)$
and signs $\epsilon_i$ obeying
\[
 M_{ij}=\epsilon_i\epsilon_j M'_{\pi(i),\pi(j)}.
\]
It suffices to search with $\epsilon_1=1$, since global reversal is
invisible on matrices. The same search with $M'=M$ gives the full
signed stabilizer up to global reversal. Apply the necessary and sufficient abstract tests of
Lemma~\ref{uni:proj313}: coordinate transitivity and a spanning,
support-transitive ternary row. The program lists group elements up
to global reversal, so the row-stabilizer test accepts either sign
of the row. The tests do not assume number-field realizability.
The repeated-pair rows and their exact counts follow independently
from Lemma~\ref{uni:pairs313}.

The exact enumeration gives the following numbers (the first counts
are of normalized candidate matrices before signed equivalence, not
counts of all coordinate copies):
\[
\begin{array}{l|r|r}
 &m=8&m=10\\\hline
 \text{projector candidates after \eqref{eq:diag165}}&5810&182\\
 \text{classes after absolute-row and signed-equivalence tests}&29&37\\
 \text{classes admitting a spanning, support-transitive row}&2&7
\end{array}
\]
For degree eight the first two parts of the construction give $5424$
and then $5776$ candidate matrices before the square-minus-identity
case. Each surviving projector is matched by the exact signed search
against the following named model projectors; the numbers in the last
column are counts of admissible ternary rows in the model (indexed
by their weight). These counts use the maximal signed group, not
counts of primes or arithmetic realizations.
\[
\begin{array}{c|l|r|l}
 m&\Lambda&\rk\Lambda& (t,\text{row count})\\\hline
8&P_4&3&(4,32)\\
8&C_4^{\pm}&4&(4,24),(8,8)\\\hline
10&P_5&4&(5,64)\\
10&\mathcal B_5&4&(3,20),(4,30),(5,24)\\
10&D_4&4&(5,24)\\
10&C_5^{\pm}&5&(4,10),(5,32)\\
10&\ker_{\Z}B&5&(4,30),(6,30),(10,12)\\
10&\mathcal Z_5&6&(4,10),(6,20)\\
10&D_6&6&(6,20)
\end{array}
\]
Each relation lattice is the saturated integer kernel of its Newton row space. Thus signed equivalence of projectors identifies the full integral lattices. Appendix~\ref{sec:audit166} gives a separate check of the model bases by defining equations and Smith forms. The necessity argument in Theorem~\ref{thm:conference161} uses the full signed stabilizer of the conference projector, so its height-ten restriction applies here without a double-transitivity assumption.

The minimum and generation assertions follow from
Lemma~\ref{lem:polygon165} and the earlier results on the other forms.
\end{proof}

\subsection{Realizations of the four additional forms}
\begin{theorem}[Realization of the repeated-pair and polygon forms]
\label{thm:newreal165}
For every odd prime $p$ the four new normal forms of
Theorem~\ref{thm:lastclass165}, at every listed height, have admissible
separated CM spectra over some power of $p$ with all relation values
one. They are realized by finite-height K3 surfaces over finite
extensions for every $p\ge7$. For $p=5$ the original Ito theorem
also realizes $P_4,C_4^{\pm},P_5$ at all their heights and $C_5^{\pm}$
at height five.
\end{theorem}
\begin{proof}
\emph{Repeated pairs.} For $s=4,5$ choose a totally real degree-$s$
field $R$ with normal closure $M$ of group $S_s$ and with an unramified
place of degree $s$ at $p$. These conditions can be obtained by
weak approximation, using an Eisenstein prime and auxiliary cycle
factorizations as in the earlier symmetric-group constructions.
Choose a totally positive $b\in R$ which is a square at that place.
At a rational prime completely split in $M$ impose odd valuation at
one place of $R$ and zero at the other $s-1$. Then its conjugate
squareclasses in $M$ are independent by the private valuation test.
The normal closure of the totally real field $F=R(\sqrt b)$ has
wreath group $C_2^s\rtimes S_s$ acting on $s$ pairs. Choose an
imaginary quadratic field $K$ split at $p$ and set $E=FK$. It is CM
of degree $4s$. A local orbit of length $s$ consists of one element
in each reciprocal-coordinate pair, all with the orientation
selected by $K$. The row orbit spans the vectors whose sums in the
$s$ pairs are equal: subtract two choices differing in only one
pair to obtain the pair differences, and add one row to obtain the
common-sum direction. Its integer orthogonal complement is exactly
$P_s$. Thus $h=s$. The negative-slope factor corresponds to the
chosen local orbit disjoint from its conjugate, as in
Lemma~\ref{lem:orbit161}. In the $s=5$ construction all permutations
of reciprocal pairs are duplicated on the full embeddings and the
common reversal has ten transpositions. The full embedding action
is even, so the original characteristic-five discriminant condition
holds.

\emph{Polygon model.} First take a totally real degree-$s$ field
$R$ whose normal closure $M$ has the dihedral action on the vertices
of an $s$-gon (for $s=5,h=5$ a cyclic action suffices). Choose a
totally positive $b\in R$ such that the conjugate classes of $-b$
are independent over $M$, again by private valuations at a fresh
split auxiliary prime. At $p$ we impose the local squareclasses
specified below by weak approximation. Put
$L=M(\sqrt{-b_1},\ldots,\sqrt{-b_s})$. It is a normal CM field:
complex conjugation is simultaneous reversal of all $s$ square
roots, which is central, and its fixed field is totally real. The
Galois group is the full signed vertex-permutation group
$C_2^s\rtimes H$, $H$ the group of $M$. Indeed it embeds in this
wreath group by the action on conjugate square roots and has its
full order by independence. Act on the $4s$ oriented vectors
\[
 \Omega=\{\pm e_i\pm e_{i+1}: i\bmod s\}.
\]
This action is transitive and faithful; the simultaneous reversal
is complex conjugation. The field fixed by a point stabilizer is
CM of degree $4s$, with normal closure $L$. Representatives of the
reciprocal pairs are precisely the columns of $B_s^{\pm}$. A local
orbit disjoint from its negative determines a ternary row of
$\operatorname{im}((B_s^{\pm})^t)$ if it is the set on which a vertex
functional takes value $1$ and takes value zero on the remaining
pairs. In the local choices below, such an orbit is explicitly
exhibited. Its full signed orbit spans that row space: independent
vertex signs isolate the nonzero vertex coordinates of the
functional, and vertex transitivity gives all the coordinate
functionals. The kernel is exactly $C_s^{\pm}$.

\emph{Square, height four.} Construct a real quartic $R$ of dihedral
normal closure by taking a real quadratic $R_0$ split at $p$ and a
real quadratic extension of $R_0$ with independent conjugate
squareclasses (use private valuations at a rational split prime).
Its two pairs of embeddings are opposite vertices of the square.
At the first place of $R_0$ over $p$ make $R$ split; at the other
make $R$ unramified quadratic. The completion of $M$ is the
unramified quadratic field. Make $-b$ a local square at the two
split vertices, and a nonsquare unit at the unramified quadratic
place. Then the completion of $L$ is the unramified quartic field.
Select one split vertex as vertex $1$. The local action fixes its
chosen orientation, and its cyclic group of order four is
transitive on the four signed vectors $e_1\pm e_j$ with $j$ either
neighbor (the unramified quadratic generator swaps the neighbors,
and its square flips both of their signs). The orbit is disjoint
from its negative, giving the row associated to $x=e_1$, of weight
four.

\emph{Square, height eight.} Use the same quartic construction, but
at the two places of $R_0$ prescribe respectively the unramified
quadratic and a ramified quadratic extension of $\Q_p$ (possible at
every odd prime). They form two opposite pairs of vertices; label
the first pair $1,3$ and the other $2,4$. The local splitting field of
$M$ is their biquadratic compositum, with ramification index two.
At the unramified quadratic place choose $-b$ square and at the
ramified quadratic place choose $-b$ to have the squareclass of a
uniformizer. Over the local biquadratic field the latter is still
of odd valuation, so gives a ramified quadratic extension. The two
conjugate uniformizers have the same squareclass there: choose
locally the uniformizer to be a square root of a uniformizer of
$\Q_p$ times a unit of $\Q_p$; its conjugate is its negative, and
$-1$ is a square in the unramified quadratic subfield. Thus the
local group in $L$ has order eight, projects onto the independent
swaps of the two opposite pairs, and its kernel reverses both
orientations of the ramified pair. At the unramified pair we can
choose compatible orientations so the local action has no sign
change on it (the selected square roots already lie in the
unramified quadratic completion, and transport by its embeddings
chooses the orientations). The row of $x=e_1+e_3$ is supported on
all eight reciprocal pairs: its positive oriented support consists
of the two choices of sign at the ramified endpoint of each of the
four edges, with positive sign at the unramified endpoint. The
projection acts transitively on the four edges and the kernel
interchanges the two signs. Hence the support is one orbit of
length eight disjoint from its negative.

\emph{Pentagon, height four.} We record a direct construction of a
totally real dihedral quintic with unramified local type $(1,2,2)$ at
$p$. Choose a real quadratic $R_0$ in which $p$ is inert. Choose
at least two auxiliary rational primes split in $R_0$, congruent
to $1$ modulo $5$, and distinct from $p$. They exist by Chebotarev.
Use the ray modulus consisting of their conjugate prime pairs,
with no infinite places. In the $5$-primary part of the ray class
sequence the product of residue multiplicative groups has an
anti-invariant subgroup (under the quadratic involution) with at
least two independent cyclic $5$-factors. The image of the units
of $R_0$ has cyclic $5$-primary part, since the unit rank is one.
Thus the anti-invariant part of the ray class group is nonzero:
take the anti-invariant direct summand in the $5$-primary sequence,
using the idempotents $(1\pm\sigma)/2$. It admits a quotient of
order five on which the involution acts by inversion. By the ideal-theoretic ray class sequence and reciprocity
\cite[Chapter VI]{NeukirchANT}, the corresponding cyclic extension of $R_0$ is normal
over $\Q$, with dihedral group of order ten, is unramified at $p$,
and is totally real (in particular its odd-degree extension of
$R_0$ cannot complexify a real place). The Frobenius at $p$ maps
nontrivially to the quadratic quotient, so is a reflection. Its
quintic fixed field $R$ has the required local type. In the pentagon
a reflection fixes vertex $1$, interchanges its neighbors and
interchanges the other two vertices. Choose $-b$ square at the
linear place and at the quadratic place of the nonneighbors,
and a nonsquare unit at the quadratic place of the neighbors.
Exactly as in the square height-four construction, the unramified
quartic local group is transitive on the four vectors $e_1\pm e_j$
with $j$ a neighbor, disjoint from their negatives. This gives the
weight-four star row.

\emph{Pentagon, height five.} A totally real cyclic quintic $R$
unramified and inert at $p$ exists: choose a rational prime
$l\ne p,5$ with $l\equiv1\pmod5$ such that $p$ is not a fifth
power modulo $l$. Chebotarev in $\Q(\zeta_5,p^{1/5})$ supplies
such primes (the Kummer extension over $\Q(\zeta_5)$ has degree
five, by the valuation of $p$, also for $p=5$). The quintic subfield
of $\Q(\zeta_l)$ is real and has residue degree five at $p$.
Choose $-b$ square at the unique completion of $R$ over $p$.
The local action has a cyclic permutation of all five vertices
without sign changes after choosing orientations transported by the
local group. For $x=\frac12\mathbf1$ the positive support consists
of the five sum vectors $e_i+e_{i+1}$, a single orbit disjoint from
its negative. All difference vectors have weight zero. This gives
the height-five row. A rotation permutes the full set of twenty
oriented vectors evenly, and a single vertex sign change acts
as two transpositions on each adjacent edge. Thus the full group
in this construction acts evenly on the twenty embeddings.

In all the polygon constructions the complete kernels have minimum
length four by Lemma~\ref{lem:polygon165}. Lemma~\ref{lem:orbit161}
now constructs separated normalized Frobenius numbers by
principalizing the prime corresponding to the local orbit, with
all torsion relations killed. This argument includes the ramified
square height-eight construction. Ito's theorem applies for $p\ge7$,
for the square by its degree bound at $p=5$, and for the cyclic
pentagon by the even-discriminant condition at $p=5$. We do not assert the dihedral pentagon height-four realization at five in this article. Fresh private valuations also allow
infinitely many normal closures and hence infinitely many CM fields
for each new admissible spectrum type.
\end{proof}

\subsection{The classification and its consequences}

\begin{theorem}[Complete arithmetic classification in the K3 range]
\label{thm:allreal165}
For a separated finite-height K3 spectrum let $2me=22-\rho$ and
$t=h/e$. The entire lattice, up to signed coordinate permutation,
is either zero or one of the following $26$ nonzero types, counting
half-degrees separately. The necessary classification does not exclude the zero case for any $1\le t\le m$. The notation is from the cited earlier sections and
Theorem~\ref{thm:lastclass165}; the two block indicators for
$m=6,8,10$ are denoted $T_{b,2}$, with $b=m/2$. In general $T_{b,c}$ denotes $c$ independent constant blocks of size $b$, and $T_{b,c}^{0}$ imposes that the sum of their block values is zero.
For comparison, the last four columns record the rank, the least nonzero length $d_{\min}$, the least integer generation cutoff $d_{\Z}$, and the maximal Graver degree $d_{\mathrm G}$. The numerical columns are justified in the earlier lattice calculations, Corollary~\ref{cor:lengthtenA}, Theorem~\ref{thm:graver166}, and the exact checks of Appendix~\ref{sec:audit166}; they are not inputs to the exhaustion of the normal forms.
\begin{center}\small\upshape\setlength{\tabcolsep}{8pt}
\begin{tabular}{clcrrrr}
\toprule
$m$&$\Lambda_X$&allowed $t$&$\rk$&$d_{\min}$&$d_{\Z}$&$d_{\mathrm G}$\\\midrule
$3$&$\Z\mathbf1$&$2$&1&3&3&3\\
\midrule
$4$&$\Z\mathbf1$&$2,4$&1&4&4&4\\
\midrule
$5$&$\Z\mathbf1$&$2,4$&1&5&5&5\\
\midrule
$6$&$\Z\mathbf1$&$2,4,6$&1&6&6&6\\
$6$&$T_{3,2}$&$2,4$&2&3&3&3\\
$6$&$P_3$&$3$&2&4&4&4\\
$6$&$\mathcal B_4$&$3,4$&3&3&3&4\\
\midrule
$7$&$\Z\mathbf1$&$2,4,6$&1&7&7&7\\
\midrule
$8$&$\Z\mathbf1$&$2,4,6,8$&1&8&8&8\\
$8$&$T_{4,2}$&$2,4,8$&2&4&4&4\\
$8$&$P_4$&$4$&3&4&4&4\\
$8$&$C_4^\pm$&$4,8$&4&4&4&6\\
\midrule
$9$&$\Z\mathbf1$&$2,4,6,8$&1&9&9&9\\
$9$&$T_{3,3}^{0}$&$3,6$&2&6&6&6\\
$9$&$T_{3,3}$&$2,4,6$&3&3&3&3\\
$9$&$R_4$&$3,6$&4&4&4&6\\
$9$&$R_5$&$4,6$&5&3&3&5\\
\midrule
$10$&$\Z\mathbf1$&$2,4,6,8,10$&1&10&10&10\\
$10$&$T_{5,2}$&$2,4,8$&2&5&5&5\\
$10$&$P_5$&$5$&4&4&4&4\\
$10$&$\mathcal B_5$&$3,4,5$&4&4&4&6\\
$10$&$D_4$&$5$&4&6&6&12\\
$10$&$C_5^\pm$&$4,5$&5&4&5&8\\
$10$&$\ker_{\Z}B$&$4,6,10^*$&5&4&4&6\\
$10$&$\mathcal Z_5$&$4,6$&6&3&3&5\\
$10$&$D_6$&$6$&6&4&5&9\\
\bottomrule
\end{tabular}
\end{center}
For $m=1,2$ there is no nonzero type. For the zero lattice the three nonzero-relation degree invariants in the table are not needed. The conference lattice is denoted by $\ker_{\Z}B$.
The star condition at height ten is as in
Theorem~\ref{thm:lastclass165}. All these normal-form restrictions
hold in every characteristic under the separated spectral structure.
For each $p\ge7$, all listed pairs of normal form and $t$ satisfying
the starred local restriction are realized over a finite extension,
including every permitted multiplicity $e$ with $me\le10$ and height
$h=et$. For $p=2,3,5$ we claim only the realizations proved in the individual cases.
\end{theorem}
\begin{proof}
\emph{Necessity.} For $m=1$ the nonzero Newton row space is all of $\Q$. For $m=2$ it has positive rank. If it had rank one, the saturated kernel would have a primitive generator spanning a signed-Galois-invariant line. Transitivity on the two coordinates forces its absolute coordinate values to agree and primitivity forces both to be one. This would be a relation of length two, contrary to separation. Thus the kernel is zero. For the odd prime half-degrees use Theorem~\ref{thm:prime155}; for $m=4$ use Theorem~\ref{thm:rank8}, which applies with $t=h/e$ in every characteristic. For $m=6,9$ use Theorems~\ref{thm:rank12class157} and \ref{thm:complete9_164}. The last two half-degrees are precisely Theorem~\ref{thm:lastclass165}. This proves the list and the height restrictions.

\emph{Inequivalence.} Within each half-degree the rank distinguishes all pairs except the two rank-two types at $m=6$ and the ranks four, five and six at $m=10$. At $m=6$ the rank-two types have distinct minimum lengths (three and four). At $m=10$, among the rank-four types $D_4$ has minimum length six, while $P_5$ and $\mathcal B_5$ have minimum length four with respectively twenty and ten signed minimum vectors; the two rank-five types $C_5^\pm$ and the conference lattice have respectively ten and thirty signed minimum vectors of length four; the two rank-six types $\mathcal Z_5$ and $D_6$ have respective minimum lengths three and four. These invariants follow from the preceding integral descriptions and are preserved by signed coordinate permutation. Counting the types by half-degree gives 26.

\emph{Realization.} The realization theorems in Sections~\ref{sec:prime155}--\ref{sec:complete165} supply admissible degree-$2m$ CM numbers with distinguished
conjugate places of degree $t$. For clarity, in the regular case with $m\ge2$ prescribe a separable degree-$m$ local polynomial over $\Q_p$ with one unramified factor of degree $t$ and $m-t$ rational linear factors (for $t=1$ take $m$ distinct rational roots). Distinct roots in $\Q_p$ suffice; they need not have distinct reductions. This local algebra and splitting action persist on an open set of coefficients by Krasner's lemma. Prescribe $m$ distinct real roots, an auxiliary irreducible residue polynomial and, for $m\ge3$, auxiliary squarefree factorization types $(m-1,1)$ and $(2,1^{m-2})$ at sufficiently large distinct primes. Weak approximation gives a totally real field $F$ of degree $m$ with group $S_m$: transitivity and the $(m-1)$-cycle imply double transitivity, and its transpositions then generate $S_m$. The case $m=2$ needs only irreducibility. Write $M$ for its normal closure. Choose $b\in F$ totally positive with $-b$ a square at the distinguished completion, and, at a rational prime split completely in $M$, prescribe odd valuation at one place of $F$ and valuation zero at the others. These simultaneous conditions are open and nonempty. The private valuations at the conjugate primes in $M$ prove independence of the conjugate classes of $-b$ modulo squares. Therefore $E=F(\sqrt{-b})$ is CM with full sign kernel on the reciprocal pairs. The distinguished local factor splits in $E$ into two conjugate degree-$t$ places. Principalization supplies the nonzero slope row, and subtracting its image under an individual sign flip gives the corresponding coordinate direction. Coordinate transitivity now gives the full row space and zero relation lattice. In particular the embedding values are separated, by the valuation/Kronecker criterion. For $m=1$ use an imaginary quadratic field split at $p$. This construction of the regular spectral data works without a lower bound on $p$.

For multiplicity $e$ let $P$ be the chosen prime in the CM field,
with ramification index $e_P$, and principalize $P^N=(\pi)$.
Keep $\alpha=\bar\pi/\pi$ and use the larger base power
$q=p^{etN/e_P}$, whose exponent is integral since $e_P\mid [E_P:\Q_p]=t$. The normalized slopes are now $\mp1/(et)$ with
distinct negative and positive sets of size $t$. Repeating each
embedding value $e$ times yields the required multiplicities $h=et$
and dimension $2me$, and the negative slope local factor is the
$e$th power of a single irreducible factor of degree $t$. This is
exactly the repeated-factor construction of
Section~\ref{sec:rank12_157}; it verifies Ito's Condition 1.1, with
half-degree counting multiplicities $me$. The original realization theorem covers $p\ge7$. Powering to kill all relation phases preserves
separation and the relation lattice. Thus the listed normal-form
possibilities are sufficient for occurrence in the stated ranges.
This is an existence statement after finite base extension, not
an assertion that a given initial finite field suffices.
\end{proof}

\begin{corollary}[Uniform length ten]\label{cor:lengthtenA}
For every separated finite-height K3 spectrum, $\Lambda_X$ has an integral generating set of $\ell^1$-length at most $m\le10$. The uniform bound ten is optimal for integral generation.
\end{corollary}
\begin{proof}
The generators for the types in Theorem~\ref{thm:allreal165} have length at most $m$. For the polygon $C_5^\pm$, Lemma~\ref{lem:polygon165} supplies the required length-five generator in addition to the minimum vectors. Appendix~\ref{sec:audit166} gives a direct check of the bound using the 74 basis rows, independently of Graver completion. Applying Corollary~\ref{uni:finite} with $b=10$ proves Theorem~\ref{cor:universal165}, including the supersingular case.

For sharpness, Theorem~\ref{thm:exist155} realizes $\Z\mathbf1$ with $m=10$ and $h=2$ in each characteristic $p\ge7$. Every nonzero element then has length at least ten.
\end{proof}

\begin{corollary}[Regularity and detection at small Picard number]
\label{cor:regular165}
If $\rho(X)=2$ and $h(X)\in\{1,7,9\}$, all self-powers of $X$
satisfy the rational Tate conjecture. No primitivity hypothesis
is required. For $\rho=6$ the detection bound is eight; if $h=6$,
only the rank-one or zero lattice can arise (and the rank-one
exception has $m=8,e=1$).
\end{corollary}
\begin{proof}
When $\rho=2$, the possible $e$ divide ten and also $h$. For the
three specified heights this forces $e=1$, and the degree-ten
classification has no nonzero lattice at these heights. Apply
Theorem~\ref{thm:pairgen}. If $\rho=6$, then $me=8$, so the bound
$m$ is at most eight. At $h=6$ the alternatives are $(m,e)=(8,1)$
or $(4,2)$; the second has $t=3$ and is regular, and the first
admits only the indicated nonzero type by Theorem~\ref{thm:lastclass165}.
\end{proof}

\begin{corollary}[Detection on the sixth power]\label{cor:six}
Let $X$ have finite height, with $m,e,t$ computed after separation. If $\rk\Lambda_X\ne1$ or $m\le6$, then for every prime $\ell\ne p$ we have
\[
 \operatorname{Tate}_{\mathrm{geom}}^j(X^n)\ \text{for all $n\ge1$ and $j$}
 \quad\Longleftrightarrow\quad \operatorname{Tate}_{\mathrm{geom}}^6(X^6)
 \quad\Longleftrightarrow\quad \operatorname{Tate}_{\mathrm{geom}}^6(X^{[6]}).
\]
In particular, these equivalences hold whenever $t=h/e$ is odd, and hence whenever $h$ is odd.
\end{corollary}
\begin{proof}
The zero lattice has the empty generating set. If $m\le6$, Corollary~\ref{cor:lengthtenA} applies. For $m\ge7$ and rank at least two, the column $d_{\Z}$ in Theorem~\ref{thm:allreal165} is at most six. The only such types attaining six are the repeated-triple plane $T_{3,3}^{0}$ and the potential lattice $D_4$. Thus Corollary~\ref{uni:finite} applies with $b=6$ in every case under consideration.

If $\rk\Lambda_X=1$, then $m\ge3$ by Theorem~\ref{thm:allreal165}. By Proposition~\ref{prop:norm155} we can switch signs so that $\Lambda_X=\Z\mathbf1$. Orthogonality to this vector forces each Newton row to have equally many positive and negative entries, so $t$ is even. Finally $e\mid h$, so odd $h$ implies odd $t$.
\end{proof}

The height-five example in Theorem~\ref{thm:primten161} realizes $D_4$ for every $p\ge7$. Its minimum length is six, so this integral bound is sharp even at odd height. This sharpness statement concerns the lattice bound alone.

\section{The complete conformal-generator classification}
\label{sec:graver166}

We now restrict the allowed operations to products, factor permutations and endomorphisms preserving each eigenspace. Without reciprocal contractions, a decomposition must preserve signs in every coordinate. We compute the resulting indecomposable degrees for each lattice in Theorem~\ref{thm:allreal165}.

\subsection{Conformal sums and indecomposable Tate monomials}
For $u,v\in\Z^m$ write $u\sqsubseteq v$ if for each $i$ one has
$u_iv_i\ge0$ and $|u_i|\le|v_i|$. A sum is conformal if all its
summands lie in one closed coordinate orthant. Define the Graver basis
of a lattice $\Lambda\subset\Z^m$ to be
\[
 \mathcal G(\Lambda)=\min_{\sqsubseteq}(\Lambda\setminus\{0\}).
\]
This is the standard conformal minimality notion (see, e.g.,
\cite[Chapter~7]{Sturmfels166}); it counts $g$ and $-g$ separately.
Dickson's lemma in each orthant proves finiteness, and induction on
$\ell^1$-length gives a conformal decomposition into these vectors.
In contrast, an ordinary integer generating set need not admit such
conformal decompositions.

\begin{theorem}[Atoms of the geometric Tate monoid]
\label{thm:atoms166}
Let the separated transcendental Frobenius spectrum have half-degree
$m$, common multiplicity $e$, and relation lattice $\Lambda$. Over
an algebraically closed coefficient field of characteristic zero,
write $V=\bigoplus_i(V_i^+\oplus V_i^-)$, with each eigenspace of
dimension $e$. The graded algebra
\[
 \mathcal A=\bigoplus_{r\ge0}(\operatorname{Sym}^r V)_{\mathrm{geom\ Tate}}
\]
contains exactly the monomials whose signed exponent differences lie
in $\Lambda$. Its indecomposable monomials are precisely the following:
\begin{enumerate}[label=\textup{(\roman*)}]
\item one factor in $V_i^+$ and one in $V_i^-$, for any $i$;
\item a monomial of multidegree $g^+,g^-$ for
$g\in\mathcal G(\Lambda)$, with arbitrary distributions over the $e$
basis variables in each occupied eigenspace.
\end{enumerate}
Consequently its graded indecomposable quotient has Hilbert series (in this case a polynomial)
\begin{equation}\label{eq:indecomp166}
 \sum_{r\ge1}\dim(\mathcal A_+/\mathcal A_+^2)_r\,z^r
 =me^2z^2+\sum_{g\in\mathcal G(\Lambda)}
       \prod_{i=1}^m\binom{e+|g_i|-1}{|g_i|}\,z^{\|g\|_1}.
\end{equation}
Here $\mathcal A_+$ is its positive-degree ideal. In particular the
maximal necessary generator degree is
$\max(\{2\}\cup\{\|g\|_1:g\in\mathcal G(\Lambda)\})$.
The same maximum governs ordered geometric Tate tensors if the
allowed operations are external products, factor permutations,
and factorwise endomorphisms preserving each Frobenius eigenspace.
No assertion about generators of the Chow ring is involved.
\end{theorem}
\begin{proof}
Theorem~\ref{uni:words}(iii) identifies the indecomposable multidegrees as reciprocal pairs and Graver-minimal relations. In the symmetric algebra, monomials form a basis and multiplication adds their exponent vectors, so the indecomposable quotient has precisely the indicated atoms as its basis. For a reciprocal pair there are $e^2$ choices for each of $m$ labels; for a minimal relation $g$ the $e$ variables in the selected sign of coordinate $i$ admit $\binom{e+|g_i|-1}{|g_i|}$ exponent distributions. This gives \eqref{eq:indecomp166}, and the maximal degree follows. The ordered generation and its sharpness are exactly Theorem~\ref{uni:words}(iii). All dimensions descend, and the strict monoid must additionally impose its phase condition.
\end{proof}

\subsection{A finite exact certificate for conformal minimality}
The following certificate is an elementary form of the Pottier completion criterion \cite{Pottier1996,Hemmecke2004}.
\begin{lemma}[Pair-sum certificate]\label{lem:certificate166}
Let $B$ be a finite integer generating set of a lattice $\Lambda$,
and let $H\subset\Lambda\setminus\{0\}$ be a finite symmetric set.
Assume that every $b\in B$ and every pair sum $h+h'$ ($h,h'\in H$)
admits a conformal decomposition into elements of $H$ (the zero
vector has the empty decomposition). Assume also that no two distinct
elements of $H$ are comparable by $\sqsubseteq$. Then
$H=\mathcal G(\Lambda)$.
\end{lemma}
\begin{proof}
The first assumption and symmetry show that $H$ generates $\Lambda$
over $\Z$. Given $v\in\Lambda$, choose an expression
$v=h_1+\cdots+h_s$ minimizing $\sum_i\|h_i\|_1$. If two summands
have opposite nonzero signs in a coordinate, then
$\|h_i+h_j\|_1<\|h_i\|_1+\|h_j\|_1$. Replacing these two by a conformal
expression for their sum strictly decreases the chosen integer
minimum. Hence there are no cancellations at all and the expression
is conformal. Every nonzero $v$ thus has an element of $H$ below it.
If $v$ is Graver-minimal, equality follows. Conversely if some nonzero
$v\sqsubseteq h$ for $h\in H$, its conformal expression contains
$h'\in H$ with $h'\sqsubseteq h$. By the antichain assumption $h'=h$,
which forces $v=h$. Thus $H$ consists exactly of the minimal vectors.
\end{proof}

The certificate can be obtained by standard conformal completion \cite{Pottier1996,Hemmecke2004}. Start
with $G=B\cup(-B)$ (omit zero). Process all pairs of distinct elements
of the growing list. For a pair sum $s$, repeatedly subtract any
$g\in G$ with $g\sqsubseteq s$ until zero is reached or no subtraction
is possible. In the latter case append the nonzero remainder and its
negative. Each subtraction decreases $\ell^1$-length. Every new
remainder is not above any earlier vector in the conformal order,
so Dickson's lemma guarantees termination. After termination all
pair sums have conformal expressions using the final $G$; identical
pairs need no test. The minimizing-sum argument in the lemma shows
that every lattice element has a conformal expression in $G$.
Removing the nonminimal elements of $G$ therefore leaves exactly
$\mathcal G(\Lambda)$. The final set can be checked by the lemma
without relying on the completion history. No search bound on
coordinates or lengths is used.

\subsection{Graph and flow descriptions of the Graver bases}
Chen \cite{ChenTensions} classifies conformally indecomposable integral tensions on signed graphs. To see the connection with the first family below, replace each edge $ij$ of $G$ by one positive and one negative edge. With suitable orientations, a vertex potential $u$ gives the two edge values $u_i-u_j$ and $u_i+u_j$. If both are integers, then $2u_i,2u_j$ are integers of the same parity. Since $G$ is connected, the integral edge values are therefore precisely the vectors $\Phi(x)$ below, with $x=2u$. We give a direct proof in these coordinates to obtain the signed degree polynomial for the polygon lattices. The graph formulas themselves make no assertion about K3 realization outside the classified range.

\begin{classtheorem}[Signed-pair graph lattices]\label{uni:polygon313}
Let $G=(V,E)$ be a finite connected simple graph with at least two vertices,
orient its edges arbitrarily, and set
\[
 L_G=\{\Phi(x):x\in\Z^V,\ x_i\equiv x_j\pmod2\ (i,j\in V)\},
 \quad \Phi(x)_{ij}=((x_i-x_j)/2,(x_i+x_j)/2).
\]
The Graver basis of $L_G$ consists exactly of:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\Phi(x)$ for every $x\in\{\pm1\}^V$;
\item $\Phi(x)$ for $x=2\epsilon\,\mathbf1_S$, where $S\ne\varnothing$
induces a connected subgraph, $V\setminus S$ contains an edge, and
$\epsilon_i\in\{\pm1\}$ independently on $S$.
\end{enumerate}
In particular, writing $E(S,V)$ for the set of edges with at least
one endpoint in $S$, the signed Graver degree polynomial is
\[
 2^{|V|}z^{|E|}+\sum_{\substack{\varnothing\ne S\subset V,\ G[S]\ \mathrm{connected}\\
                         E(G[V\setminus S])\ne\varnothing}}
       2^{|S|}z^{2|E(S,V)|}.
\]
For a cycle on $s\ge3$ vertices this lattice is $C_s^{\pm}$, and its
polynomial is
\begin{equation}\label{eq:polygongraver313}
 2^s z^s+s\sum_{k=1}^{s-2}2^kz^{2(k+1)}.
\end{equation}
Its maximal Graver degree is $\max(s,2s-2)=2s-2$; its integral
generators can be chosen as the images of $2e_i$ and $\mathbf1$,
in lengths at most $\max(4,s)$.
\end{classtheorem}
\begin{proof}
The map is injective because each edge recovers its two endpoint
potentials. Its integer image is the intersection of its rational image
with the integer edge-coordinate space: integrality of the two edge
coordinates recovers integral potentials of equal parity along edges.
For any edge, its contribution to the length is
$\max(|x_i|,|x_j|)$. For an odd potential $x$, the sign vector $\epsilon$
of its entries has $\Phi(\epsilon)\sqsubseteq\Phi(x)$, since on each edge
of equal signs its nonzero sum coordinate has the same sign as that of
$x$, and on an edge of opposite signs the analogous statement holds for
the difference coordinate. Subtraction leaves an even potential. Every
sign-vector image is minimal: any conformally smaller image has the
zero coordinate on each edge still zero, and the remaining coordinate
has absolute value at most one. Its endpoints are thus either both zero
or both the original signs. Connectedness forces either zero everywhere
or the original potential.

For even $x$, decompose it into signed superlevel potentials
$2\epsilon\mathbf1_{\{|x_i|\ge2j\}}$ for $j\ge1$, then into the connected
components of each induced superlevel graph. Every image is conformal
to $\Phi(x)$: if only one endpoint of an edge occurs, that endpoint
has strictly larger absolute value than the other; if both occur,
their two signed absolute values in the summand are equal. These
facts give the sign inequalities for both edge coordinates, and the
summands add to $\Phi(x)$. Thus an even atom must have the form in (ii)
except possibly for the condition on its complement. If that complement
has no edge, extend the signs on $S$ to two opposite choices on the
complement, agreeing on $S$. The two odd sign potentials add to $x$;
their edge images are conformal, as is checked on internal and boundary
edges separately. Hence this case is not minimal.

Conversely suppose $S$ is connected and its complement contains an
edge. Any smaller conformal potential $y$ is zero at the two endpoints
of this edge and therefore even. Along each internal edge of $S$ the
zero coordinate forces equal signed magnitudes of $y$ at the endpoints;
the other coordinate bounds this common magnitude by two, with sign
prescribed by $x$. On a boundary edge from $i\in S$ to $j\notin S$,
the inequalities are $0\le \epsilon_i(y_i+y_j),\epsilon_i(y_i-y_j)\le2$
(up to exchanging or negating the two coordinates by orientation).
Evenness implies $y_j=0$ and $y_i\in\{0,2\epsilon_i\}$. Edges entirely
outside $S$ have both coordinates zero. Hence every outside vertex
has $y_j=0$, either by such an edge or a boundary edge. Connectedness
of $S$ and the boundary condition force $y=0$ or $y=x$. This proves
(ii). Counting signs gives the polynomial. On a cycle the permitted
sets are exactly intervals of sizes $1,\ldots,s-2$, each with $s$
positions and $k+1$ incident edges. Indeed at vertex $i$ the equation $a_i+b_i+a_{i-1}-b_{i-1}=0$
recovers $x_i=a_i+b_i$ and $x_{i+1}=b_i-a_i$, giving the
parity-lattice isomorphism with $C_s^\pm$;
the parity lattice is generated by the indicated even units and one
odd vector. This gives the remaining assertions.
\end{proof}

\begin{classtheorem}[Common-margin matrices as capacitated flows]\label{uni:grid313}
For $n\ge2$ let $R(n)\subset\Z^{n\times n}$ consist of all matrices
whose row and column sums equal the same integer $k$. Orient the support
of a matrix from row to column for positive entries, and oppositely for
negative entries, with nonnegative flow magnitudes. Its Graver atoms
are exactly the signed unit flows on simple directed cycles of length
$2j$ with $2\le j<n$, and the matrices with $k=\pm1$ whose directed
support has no directed cycle. In particular for $R(3)=R_5$ the degree
polynomial is $12z^3+18z^4+18z^5$; for its zero-margin sublattice
$R_4$ it is $18z^4+12z^6$, the classical transportation-kernel calculation (see \cite[Example~1.1]{Hemmecke2004}).
\end{classtheorem}
\begin{proof}
For $k\ge2$, the fractional flow with magnitudes $|u_{ij}|/k$ and
capacities $|u_{ij}|$ has unit supply at every row and unit demand at
every column. Integral max flow \cite{FordFulkerson1956} (adding a unit-capacity super-source
edge at each row and a unit-capacity super-sink edge at each column)
provides an integral subflow of the same divergence. It is conformal,
and its subtraction is nonzero since the remaining margin is $k-1$.
Negation handles $k\le-2$. A nonzero zero-margin flow contains a simple
directed cycle, by following positive-flow edges with conservation.
Its signed unit flow is conformal. A simple cycle omitting a row and a
column has no possible nonzero-margin subflow; conservation forces any
zero-margin subflow to be a multiple of the full unit cycle. A spanning
cycle is not minimal in $R(n)$, as its positive and negative alternating
edges are two signed permutation matrices. This proves the zero-margin
assertion, and also gives all atoms of the zero-margin sublattice.

For $k=1$, a directed cycle could be subtracted conformally. Conversely
if a conformal proper decomposition exists, the summand margins add
to one. If one is zero, there is a nonzero zero-margin subflow. Otherwise
one margin is at least two; the integral unit subflow just constructed
inside that summand leaves a zero-margin conformal remainder
in the original matrix. This remainder is nonzero since it still
contains the other nonzero summand conformally. Either case forces a directed cycle. Negation
settles margin minus one.

For $n=3$ a nonnegative unit-margin matrix is a permutation matrix.
If an acyclic unit-margin support has a negative edge, take a topological
ordering and the first column with a negative outgoing edge. Its inflow
is at least two, and all earlier rows have supply one and no incoming
negative edge. At least two rows must therefore precede that column,
while at least one follows it. Every negative edge consequently points
to the remaining third row. If $b$ columns send negative edges there
with total magnitude $d\ge b$, that row has outflow $1+d$, and can send
only to the other $3-b$ columns. Those columns have no outgoing negative
edges and can each receive only one unit. Thus $1+d\le3-b$, so $b=d=1$.
The negative entry is $-1$; the other two entries of its row and column
are $+1$, and the four remaining entries vanish. Each of the nine
choices is acyclic. Thus the margin-one atoms are six permutations
and nine such crosses, with their negatives giving degrees three and
five. The signed four-cycles are $2\binom32^2=18$; the signed six-cycles
in the zero-margin sublattice number $12$ (choose a permutation and
one of its two disjoint permutations). This proves the formulas.
\end{proof}

\begin{classtheorem}[The unsigned complete graph potential lattice $D_4$]\label{uni:D4313}
Let $B$ be the unsigned incidence matrix of $K_5$ as above. For
$D_4=\{B^t x:x\in\Z^5,\ \sum_i x_i=0\}$, every signed Graver vector
is the image of a permutation of one of
\[
 (1,-1,0,0,0),\qquad (1,1,-1,-1,0),\qquad (2,1,-1,-1,-1)
\]
or its negative. Hence its degree polynomial is
$20z^6+30z^8+40z^{12}$, with no computation needed.
\end{classtheorem}
\begin{proof}
The image map is injective (all pair sums determine the potential).
For a nonzero integral zero-sum potential, negate if necessary so the
number of positive entries is at most the number of negative entries.
It has either one or two positive entries. If there is one, of magnitude
$a$, then $a$ is the sum of the negative magnitudes. A unit difference
between that vertex and any negative vertex has all its pair sums
conformal to the original sums. Thus an atom here must be a unit
difference.

With two positive entries $a\ge b>0$, first suppose there are two
negative magnitudes $c\ge d>0$. By negation and reordering we may
assume $a\ge c$; equality of sums gives $d\ge b$. Unless all four
magnitudes agree, we have $a>d$ and $c>b$: if $a=d$, then $a\ge c\ge d$
forces equality and the sums give $b=a$, and if $c=b$, the same
conclusion follows from $a+b=c+d$. Thus the unit difference between
the largest positive and largest negative vertex is conformal on
every pair sum. When all magnitudes agree, the potential is a positive
multiple of $(1,1,-1,-1,0)$ up to permutation.

If there are three negative magnitudes $c\ge d\ge f>0$, equality
$a+b=c+d+f$ implies $a>d$. If $c>b$, the largest-positive to
largest-negative unit difference is again conformal. Otherwise $c\le b$.
If $f<b$, subtract the potential with $+1$ on both positive vertices,
$-1$ at the two largest negative vertices, and zero at the third
negative vertex. On the pairs from either positive vertex to the
third negative vertex the original difference is strictly positive;
all other required nonzero pair sums have the matching sign and
sufficient magnitude. This is a conformal subtraction. The remaining
case $c\le b\le f$ forces $c=d=f=b$, $a=2b$, the last indicated type.
This shows that no other minimal type is possible.

For the first candidate, the zero pair sums among the three zero
vertices force all three corresponding entries of a smaller potential
to vanish; the remaining two are opposite, with magnitude at most one.
For the second, zero cross-pair sums force a common signed magnitude
on its four nonzero vertices, and the zero-sum constraint forces the
fifth vertex to be zero; the bound on pair sums forces magnitude at
most one. For the last, the zero sums from the smaller positive vertex
to the three negative vertices force the latter to be its negatives;
zero total sum forces the largest positive vertex to have twice that
entry. Pair-sum bounds permit only the zero potential or the original.
This proves minimality. The signed counts are $5\cdot4=20$,
$5\binom42=30$, and $2\cdot5\cdot4=40$. Directly summing the ten
pair-sum magnitudes gives lengths six, eight, and twelve, respectively.
\end{proof}

\begin{classtheorem}[Even-margin decomposition on an odd vertex set]\label{uni:margin314}
Let $G$ be a finite simple graph on an odd number of vertices, with unsigned
vertex-edge incidence matrix $B$. Put $D(G)=\{u\in\Z^{E(G)}:Bu\in\Z\mathbf1\}$.
The common margin of any member is even. If $Bu=2k\mathbf1$ with $k>0$,
then $u$ admits a conformal decomposition into $k$ vectors of margin two
and a vector of margin zero. In particular every Graver atom of nonzero
margin has margin $\pm2$. A vector of margin two is an atom if and only if
it contains no nonzero conformal vector of margin zero.
\end{classtheorem}
\begin{proof}
Summing the vertex equations gives $|V(G)|\,2k=2\sum_e u_e$ (and first
shows the parity of the margin). Regard an edge with coefficient $u_e$ as
$|u_e|$ distinct copies of sign $\operatorname{sgn}(u_e)$. At each vertex
pair every negative half-edge with a distinct positive half-edge. There
remain exactly $2k$ unmatched positive half-edges at every vertex. The
pairings partition the edge copies into alternating closed trails and
alternating open trails with both end half-edges positive (an isolated
positive edge is allowed). Each closed trail has zero vertex margin;
an open trail contributes one at each endpoint, counted twice for a
closed endpoint pair. Replace each open trail by an edge joining its
endpoints. The resulting multigraph, allowing loops, is $2k$-regular.
Orient its edges along Euler circuits, so that each vertex has indegree
and outdegree $k$. In the bipartite graph of source and target copies
of the vertices, each side has degree $k$. Hall's condition \cite[Theorem~1]{Hall1935} follows
by counting edges from any subset, so a perfect matching exists.
Removing it and iterating gives $k$ perfect matchings, hence $k$
spanning two-factors of the original multigraph. Lift these factors to
the open trails. They give $k$ integral vectors of margin two, and the
closed trails give the zero-margin remainder. All additions are
conformal because each copy has its original sign. Negation gives the
negative-margin case.

A nonzero conformal zero-margin subvector of a margin-two vector is
necessarily proper. Conversely, in any proper conformal decomposition
of a margin-two vector, either there is a nonzero zero-margin summand
or the two margins have opposite signs, one at least four. In the latter
case the decomposition just proved extracts a margin-two subvector from
the positive summand. Its removal leaves a conformal vector
of margin zero in the original vector, nonzero since it contains the
negative-margin summand conformally. This proves the criterion.
\end{proof}

\begin{classtheorem}[All atoms of the unsigned five-vertex lattices]\label{uni:K5graver314}
Let $B$ be the unsigned incidence matrix of $K_5$, $C=\ker_{\Z}B$ and
$D_6=D(K_5)$. Write $ij$ for the edge between vertices $i,j$.
The Graver basis of $C$ (a special case of the classical graph-toric
primitive-walk theorem \cite[Theorem~3.1]{ReyesTatakisThoma2012}) consists of the signed alternating four-cycles
and the signed pairs of triangles meeting at one vertex (the signs
alternate at each of the other four vertices and the two triangles
have opposite net contributions at their common vertex).
The Graver basis of $D_6$ consists of these same atoms and the following
five types of margin two, their negatives, and all vertex permutations.
Unlisted coefficients are zero.
\begin{center}\small
\begin{tabular}{llll}
\toprule
Support and coefficients & $\ell^1$ & count at margin $2$\\\midrule
Five-cycle, all $+1$ &5&12\\
$12:2,\ 34:1,\ 35:1,\ 45:1$ &5&10\\
$12:-1,\ 13:1,\ 14:1,\ 15:1,\ 23:1,\ 24:1,\ 25:1$ &7&10\\
$12:-1,\ 13:1,\ 23:1,\ 14:2,\ 25:2$ &7&60\\
$12:-1,\ 13:-1,\ 23:3,\ 14:2,\ 15:2$ &9&30\\\bottomrule
\end{tabular}
\end{center}
Thus the signed degree polynomials are
\[
 G_C(z)=30z^4+30z^6,\qquad
 G_{D_6}(z)=30z^4+44z^5+30z^6+140z^7+60z^9.
\]
In particular neither calculation requires a Graver completion.
\end{classtheorem}
\begin{proof}
First classify the minimal real column dependencies of $B$. A connected
support with $v$ vertices has rank $v-1$ if bipartite and rank $v$ otherwise:
the left kernel consists of potentials whose values sum to zero along
each edge. A minimal dependent support is connected and has minimum
degree at least two. In the bipartite case it has $v$ edges, so is a
simple even cycle, necessarily of length four. In the nonbipartite case
it has $v+1$ edges. The degree excess over two is two, so it consists of
two cycles sharing a vertex, two disjoint cycles joined by a path,
or three internally disjoint paths joining the same two vertices.
The last case contains an even cycle and is not minimal; the disjoint
cycle case would require at least six vertices, since both cycles
must be odd. The remaining case is two triangles meeting at a vertex.
Each of the two types has a primitive dependency with every nonzero
coefficient equal to $\pm1$, and the stated signs follow from the
vertex equations.

For any nonzero real kernel vector in a prescribed closed orthant,
we use the classical conformal circuit decomposition (cf.
\cite[Lemma~3.1.2]{BackmanBakerYuen2019}). For completeness,
choose a nonzero kernel vector in that orthant of minimal support
contained in the given support. Its support is a circuit: otherwise
one can vary the vector inside the kernel of the restricted matrix
along an independent direction until one of its coordinates first
vanishes, keeping the signs, and obtaining a smaller nonzero support.
Thus every nonzero integer kernel vector conformally contains one of
the signed unit circuits just classified. The circuits themselves are
minimal because their restricted kernel is a line. They remain minimal
in $D_6$: each nonzero-margin subvector would have margin of absolute
value at least two, which is impossible at an omitted vertex of a
four-cycle, or at an outer vertex of a pair of triangles, where the
two incident signs are opposite and have magnitude one.

Now take a vector $u$ of margin two. By Theorem~\ref{uni:margin314},
it is minimal exactly when its signed support contains no conformal
zero-margin circuit. By the preceding real circuit argument, this
is equivalent to there being no nonzero real nonnegative relation
among the signed columns $\operatorname{sgn}(u_{ij})(e_i+e_j)$ of its
support. Equivalently there is a real potential $y$ with
$\operatorname{sgn}(u_{ij})(y_i+y_j)>0$ on each supported edge.
Indeed the origin is outside the convex hull of the signed columns,
and the nearest point of that convex hull to the origin gives a strict
separating linear functional. The converse follows by taking its
scalar product with a nonnegative relation.

Let $L$ be the vertices of nonpositive potential and $H$ the positive
ones, and put $l=|L|$. Edges internal to $L$ cannot have positive
coefficients; those internal to $H$ cannot have negative coefficients.
Subtracting the sum of vertex equations on $L$ from that on $H$ gives
\[
  \sum_{ij\subset H}u_{ij}-\sum_{ij\subset L}u_{ij}=5-2l.
\]
The left side is nonnegative, hence $l\le2$. If no edge is negative,
$u$ is a nonnegative integer two-regular multigraph on five vertices.
It consists of a five-cycle or a triangle and a doubled edge, giving
the first two types.

Suppose $l=1$, with $L=\{a\}$. The total weight of the positive
edges inside $H$ is three. A negative edge $aj$ has magnitude $d$;
vertex $j$ needs internal positive degree $2+d$, which is at most
three, so $d=1$ and all three internal edge copies are incident to
$j$. If two such vertices occur, all three copies join them, and the
other two vertices of $H$ each receive a doubled positive edge from
$a$. This is the last type. Three such vertices cannot occur because
internal degree totals six. With one negative edge, the three internal
copies from $j$ to the other vertices have multiplicities summing to
three, each at most two (the corresponding edge to $a$ is nonnegative).
Up to permutation these multiplicities are $(1,1,1)$ or $(2,1,0)$.
The complementary degrees at $a$ give the third or fourth type.

Suppose $l=2$, with $L=\{a,b\}$ and $y_a\le y_b$. The magnitude of
the internal negative edge $ab$ plus the total internal positive
weight in $H$ is one. In particular the cross-edge column margins
at the three vertices of $H$ are positive. No negative cross entry
can occur in row $b$: if $bj$ is negative then $y_a+y_j<0$, so $aj$
cannot be positive and the column margin would not be positive.
If $u_{ab}=-1$, the two cross rows have sum three and the columns sum
two. Any negative entry in row $a$ requires an entry at least three
in row $b$ in that column; hence there is at most one, of magnitude
one, and row $b$ is otherwise zero. The other two columns then
force $+2$ in row $a$, giving the last type. With no negative cross
entry, the row-three, column-two arrays have row multiplicities
$(1,1,1)$ or $(2,1,0)$ up to permutation, giving the third or fourth
type. If $u_{ab}=0$, one internal positive edge has weight one;
the cross columns have margins $(1,1,2)$ and the cross rows sum
two. A negative entry of row $a$ forces row $b$ to spend its entire
weight two in one column of margin one. Its magnitude is one, and
the other two columns force $+1,+2$ in row $a$. Together with the
internal positive edge this is the fourth type. If there is no negative
entry the first two types already cover the possibilities.

Conversely all five representatives have margin two and admit strict
separating potentials: use all ones for the nonnegative types, assign
$-1$ to the endpoints of the single negative edge and $2$ to all
other vertices for the two single-negative types, and assign $-2$ to
the common endpoint of the two negative edges, $1$ to their other
endpoints and $3$ to the remaining vertices for the last type.
Hence all are minimal. The margin-two counts are respectively
$(5-1)!/2$, $\binom52$, $\binom52$, $\binom52\cdot3\cdot2$ and
$5\binom42$. There are $5\cdot3\cdot2=30$ signed four-cycles
and $5\cdot3\cdot2=30$ signed pairs of triangles. Adding negatives
of the margin-two types gives the claimed polynomials.
\end{proof}

\subsection{All 26 degree profiles}
\begin{theorem}[Complete Graver degree profiles in the K3 range]
\label{thm:graver166}
For the lattices in Theorem~\ref{thm:allreal165}, let
$g_d=\#\{g\in\mathcal G(\Lambda):\|g\|_1=d\}$. The complete list of
nonzero $g_d$ is as follows; entries $d:c$ denote $g_d=c$.
\begin{center}\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{clll}
\toprule
$m$&lattice&degree:count&maximal degree\\\midrule
$3,4,5,6,7,8,9,10$&$\Z\mathbf1$&$m:2$&$m$\\
$6$&$T_{3,2}$&$3:4$&3\\
&$P_3$&$4:6$&4\\
&$\mathcal B_4$&$3:8,\ 4:6$&4\\\midrule
$8$&$T_{4,2}$&$4:4$&4\\
&$P_4$&$4:12$&4\\
&$C_4^\pm$&$4:24,\ 6:16$&6\\\midrule
$9$&$T_{3,3}^{0}$ (three-block plane)&$6:6$&6\\
&$T_{3,3}$&$3:6$&3\\
&$R_4$&$4:18,\ 6:12$&6\\
&$R_5$&$3:12,\ 4:18,\ 5:18$&5\\\midrule
$10$&$T_{5,2}$&$5:4$&5\\
&$P_5$&$4:20$&4\\
&$\mathcal B_5$&$4:10,\ 6:20$&6\\
&$D_4$&$6:20,\ 8:30,\ 12:40$&12\\
&$C_5^\pm$&$4:10,\ 5:32,\ 6:20,\ 8:40$&8\\
&$\ker_\Z B$ (conference)&$4:30,\ 6:30$&6\\
&$\mathcal Z_5$&$3:20,\ 4:30,\ 5:24$&5\\
&$D_6$&$4:30,\ 5:44,\ 6:30,\ 7:140,\ 9:60$&9\\\bottomrule
\end{tabular}
\end{center}
The zero lattice has empty Graver basis. There are 870 signed
minimal vectors in total, counting the 26 lattices separately.
Appendix~\ref{sec:audit166} gives a reproducible construction of
all the vectors, and a final-pair-sum certificate. The largest
coordinate absolute value over all these bases is three.
\end{theorem}
\begin{proof}
For the constant lines and independent repeated blocks the result
is immediate from the support. For repeated-block sum-zero lattices,
subtract a positive unit on a positive block and a negative unit on
a negative block; this shows that the atoms are exactly the ordered
block differences. For the classical cut and flow lattices \cite{BacherHarpeNagnibeda1997,BackmanBakerYuen2019}, the conformal decompositions specialize as follows. For cut lattices, the integral vertex potential
can be written, modulo constants, as a sum of indicators of its
superlevel sets. Each induced cut has sign compatible with the original
cut on every oriented edge. A binary potential is indecomposable,
since a conformally smaller cut must vanish on both of its constant
vertex sets (which induce complete graphs), and the potential jump
is one. Thus the atoms are exactly the nontrivial directed cuts.
For the oriented cycle lattice the atoms are the directed simple
cycles: orient every edge by the sign of its flow, then follow a
nonzero balanced integral flow to a simple directed cycle and
subtract its unit flow. For $R_4$, interpret the array as a flow on
the complete bipartite graph $K_{3,3}$, with fixed initial orientation
from the row to the column vertices; the same argument gives its
simple oriented cycles. These arguments also give the listed counts
in the corresponding rows.

Theorems~\ref{uni:polygon313}, \ref{uni:grid313}, \ref{uni:D4313}
and \ref{uni:K5graver314} give the remaining profiles analytically.
These descriptions give the table and the bound on the individual coordinates. For a separate check we use the integral bases of Appendix~\ref{sec:audit166}. For the conference
kernel the four edges at vertex 1 and edge $23$ give a minor of determinant
of magnitude two. Solving against the five remaining columns gives the
integral free-coordinate basis. Adjoining a five-cycle indicator generates
$D_6$ by the even-margin equation. For polygons use the all-ones potential
and twice the first $s-1$ units. For $R_5$ take the four anchored rectangles and the identity matrix, and for $D_4$ take the four potential differences $e_i-e_5$.

For each lattice the verifier checks that the computed set is a symmetric antichain, that it lies in the prescribed lattice, and that each basis vector and each pair sum decomposes conformally. Across the 26 sets there are $62{,}879$ unordered pairs of distinct elements. Equal summands require no test. The number of different sum vectors, counted separately within each lattice and then added, is $17{,}596$. Lemma~\ref{lem:certificate166} proves completeness without any prior bound on the coordinates.
\end{proof}

For the four types whose Graver basis is not contained in the ternary
cube, the more refined absolute-coordinate profiles (zero entries
omitted, $1^j$ indicating $j$ repetitions) are:
\begin{center}\small
\begin{tabular}{llr}
\toprule
lattice&absolute-coordinate multiset&count\\\midrule
$C_4^\pm$&$1^4$&24\\
&$2,1^4$&16\\\midrule
$C_5^\pm$&$1^4$&10\\
&$1^5$&32\\
&$2,1^4$&20\\
&$2,2,1^4$&40\\\midrule
$D_4$&$1^6$&20\\
&$2,2,1^4$&30\\
&$3,2,2,2,1,1,1$&40\\\midrule
$D_6$&$1^4$&30\\
&$1^5$&24\\
&$2,1^3$&20\\
&$1^6$&30\\
&$1^7$&20\\
&$2,2,1^3$&120\\
&$3,2,2,1,1$&60\\\bottomrule
\end{tabular}
\end{center}
For $D_6$ the $30$ vectors of profile $1^6$ come from pairs of triangles meeting at a vertex. The $20$ vectors of profile $1^7$ come from the third margin-two type in Theorem~\ref{uni:K5graver314} and its negatives. The two degree-seven profiles therefore contribute $g_7=20+120=140$.
For every lattice outside these four types, all nonzero coordinates of Graver vectors have absolute value one. Together
with \eqref{eq:indecomp166}, these profiles also determine the
multiplicity-weighted generator polynomial without an assumption
of simple eigenvalues. For ordered minimal packets indexed by $g$,
the corresponding dimension is
$\|g\|_1! e^{\|g\|_1}/\prod_i |g_i|!$.

\subsection{The sharp twelve-degree bound without contractions}
\begin{corollary}[Two different optimal generation bounds]
\label{cor:conformal166}
Subject to the normal-form classification of
Theorem~\ref{thm:allreal165}, the geometric Tate symmetric algebra of
the transcendental realization of any finite-height K3 surface is
generated in degrees at most twelve. The same is true of its ordered
geometric Tate tensors under the operations specified in Theorems~\ref{uni:words}(iii) and
\ref{thm:atoms166}. Twelve is optimal uniformly, with witnesses in each characteristic $p\ge7$. The only lattice type requiring degree twelve is $D_4$,
which has $m=10$, $e=1$ and $h=5$. This is compatible with the tenth-power Tate detection theorem, which allows contractions.
\end{corollary}
\begin{proof}
The upper bound follows from Theorems~\ref{thm:atoms166} and
\ref{thm:graver166}; the zero lattice only requires reciprocal pairs.
For an explicit sharpness witness take the zero-sum potential
$x=(-2,-1,1,1,1)$, so $u=B^{\mathsf t}x\in D_4$. In lexicographic
edge order its entries are $(-3,-1,-1,-1,0,0,0,2,2,2)$, of length
12. If $B^{\mathsf t}y\sqsubseteq u$ with integral zero-sum $y$, the
three zero pair sums force $y_3=y_4=y_5=-y_2=a$; hence $y_1=-2a$.
The pair sums $y_1+y_j=-a$ for $j=3,4,5$ force $a=0$ or $1$.
Thus $u$ is Graver-minimal independently of completion. The realization of $D_4$ in Theorem~\ref{thm:primten161} supplies the
corresponding spectra, so degree twelve cannot be lowered in the
stated class of operations. For example the 40 degree-twelve
monomials are nonzero in $\mathcal A_+/\mathcal A_+^2$ for every
simple spectrum of this normal form. To see exactly where contraction enters, write
\[
 u=B^{\mathsf t}(\mathbf e_3-\mathbf e_1)
  +B^{\mathsf t}(\mathbf e_4-\mathbf e_1)
  +B^{\mathsf t}(\mathbf e_5-\mathbf e_2).
\]
Each summand has length six. In the edge coordinates $15$, $23$ and $24$ one opposite pair cancels in each case. Contracting these three pairs takes a product of three degree-six tensors to a tensor of degree $18-2\cdot3=12$. Theorem~\ref{uni:words} allows the contracted vectors to be chosen with pairing one. Thus the degree-twelve atom is compatible with the sixth-power test of Corollary~\ref{cor:six}.
\end{proof}

\subsection{Two explicit CM-field witnesses in characteristic thirteen}\label{sec:witnesses}
The realization arguments above give optimality in every characteristic $p\ge7$. The following examples fix the number fields explicitly in one characteristic, making the optimality witnesses independently checkable. They do not specify the final finite-field extension exponent or an equation of the K3 surface.

\begin{example}[Integer generation degree ten]\label{ex:tenexplicit}
Set $p=13$, and let $F_{10}=\Q(\theta)$, where
\[
 f_{10}(T)=\prod_{j=1}^{10}(T-4j)+T+2,\qquad f_{10}(\theta)=0.
\]
The field $E_{10}=F_{10}\Q(\sqrt{-2})$ is a CM field of degree twenty. Its normal closure has group $S_{10}\times C_2$. Choose the degree-two place of $F_{10}$ over $13$ corresponding to the factor $T^2+6T-6$ modulo $13$. This place splits in $E_{10}$ into conjugate degree-two places. Lemma~\ref{lem:orbit161}, or its principalization construction, gives a separated height-two spectrum with $e=1$, $\rho=2$, and relation lattice $\Z\mathbf1\subset\Z^{10}$, realized on a K3 surface after finite extension. Its least integer generation cutoff is ten.
\end{example}
\begin{proof}[Verification]
The polynomial has a real root in each of the ten disjoint intervals $(4j-1,4j+1)$. At their endpoints the product has opposite signs and absolute value at least $3^9$, while $|T+2|\le43$, so the perturbation preserves those signs. Thus it is totally real and separable. Its squarefree factorization types modulo auxiliary primes are
\[
\begin{array}{c|ccc}
\text{prime}&67&7&61\\\hline
\text{degrees}&(10)&(1,9)&(1,2,7).
\end{array}
\]
The first proves irreducibility, the second supplies a nine-cycle and hence two-transitivity, and the seventh power of an element of the third type is a transposition. Two-transitivity and a transposition imply the full symmetric group. The real normal closure is disjoint from the imaginary quadratic field. Modulo $13$ the factorization is
\begin{align*}
 f_{10}(T)\equiv{}&(T+2)(T^2+6T-6)(T^2-6T+1)\\
 &\cdot(T^2-4T+6)(T^3+3T^2+5T+5)\pmod {13};
\end{align*}
all factors are distinct and irreducible. Since $-2$ is a nonsquare modulo $13$, the quadratic completion of $F_{10}$ contains the completion of $\Q(\sqrt{-2})$. On the twenty oriented embeddings, local Frobenius interchanges the two embeddings of this chosen quadratic factor and the two orientations. Thus it has a two-element orbit disjoint from its conjugate. Orienting by the quadratic field, the associated signed row is $\mathbf e_1-\mathbf e_2$ up to relabeling and sign. Its $S_{10}$-orbit spans the augmentation space, whose integral orthogonal complement is $\Z\mathbf1$. The kernel excludes length one and two, so the principalization number generates $E_{10}$ and is separated. For a chosen prime $P$ above the quadratic factor, take $(\pi)=P^N$, $\alpha=\bar\pi/\pi$ and $q=13^{2N}$, then raise both to a common power killing phases. The realization theorem applies in characteristic thirteen. Every nonzero vector of the relation lattice has length a positive multiple of ten.
\end{proof}

\begin{example}[Conformal generation degree twelve]\label{ex:twelveexplicit}
Set $p=13$, and let $M_5$ be the splitting field of
\[
 f_5(T)=\prod_{j=1}^5(T-4j)+1.
\]
Let $L=M_5\Q(i)$, with $\Gal(L/\Q)=S_5\times\langle c\rangle$, where $c$ is complex conjugation. Use the action on the twenty oriented labels given by two copies of the ten unordered pairs of five vertices, with $c$ interchanging the copies. The fixed field of the stabilizer of one positively oriented pair is a degree-twenty CM field $E$. It has a degree-five place at $13$ distinct from its conjugate, corresponding to the five edges of a pentagon in the positive copy. The resulting separated spectrum is realized on a K3 surface with $h=5$, $e=1$, $\rho=2$ and relation lattice $D_4$. Its maximal Graver degree is twelve.
\end{example}
\begin{proof}[Verification]
The five endpoint sign changes on $(4j-1,4j+1)$ give total reality: the product has absolute value at least $3^4$ at each endpoint, so adding one preserves its sign. The squarefree factorization types are
\[
\begin{array}{c|cccc}
\text{prime}&3&2&7&13\\\hline
\text{degrees}&(5)&(1,4)&(2,3)&(5).
\end{array}
\]
Irreducibility, a four-cycle, and the cube of an element of type $(2,3)$ give the full symmetric group as above. The imaginary quadratic factor is split at $13$ since $-1$ is a square modulo $13$. Consequently the local generator acts by a five-cycle on vertices with common sign $+1$; its orbit on polygon edges has length five and is disjoint from the negatively oriented copy. Write $B$ for the unsigned vertex-edge incidence matrix of $K_5$ as in Section~\ref{sec:fiveedges}. The corresponding row $w$ is the indicator of that pentagon, so $Bw=2\mathbf1$. The signed orbit spans the six-dimensional space orthogonal to $D_4$: in the decomposition from Theorem~\ref{thm:primten161} the constant and five-dimensional constituents are both nonzero in $w$, and the four-dimensional constituent vanishes. Equivalently the 24 signed pentagon indicators have rational rank six and annihilate a saturated rank-four basis of $D_4$. Lemma~\ref{lem:orbit161} now applies with $q=13^{5N}$ for the principalization exponent $N$, followed by common powering. In the resulting relation lattice the vector $B^t(-2,-1,1,1,1)^t$ is the length-twelve Graver atom exhibited in Corollary~\ref{cor:conformal166}. The upper bound there is attained.
\end{proof}
The supplementary programs verify the interval signs, modular factorization degrees, quadratic splitting, local orbits and rational orbit ranks for both examples.

\section*{Conclusion}
The classification gives a test for each individual surface. For a nonzero relation lattice, the column $d_{\Z}$ of Theorem~\ref{thm:allreal165} gives a sufficient power for geometric Tate detection by Corollary~\ref{uni:finite}. Only the rank-one types with $m\ge7$ require integral generators of length greater than six. The column $d_{\mathrm G}$ answers the separate question of generation by products without contraction. The example of $D_4$ shows that these two degrees can differ by a factor of two. It remains to determine whether a smaller uniform geometric test is possible and to establish the algebraicity of the exceptional tensors in general.

\appendix

\section{Exact enumeration in half-degree six}\label{sec:rank12audit157}
The supplementary programs use Python, NumPy and SymPy. From the supplement directory run
\begin{verbatim}
python run_all.py
\end{verbatim}
This command regenerates the data, checks the certificates, and compares the tables with the supplied TeX source. The checks below start from the mathematical reductions in the text.

For each pair $(t,r)$ in Theorem~\ref{thm:rank12class157}, \texttt{k3\_audit.py} fixes $w_0$ and chooses $r-1$ further rows from the $\binom{6}{t}2^{t-1}-1$ remaining rows modulo sign. To form the rational projector incrementally, write the current projector as $N/d$ with $d$ the Gram determinant of the rows already chosen. Start with $N=0$ and $d=1$. For the next row $b$ set
\[
 v=db-bN,\qquad d'=vb^t,\qquad N'=(d'N+v^tv)/d.
\]
The orthogonal residual is $v/d$. Its squared length is $d'/d$, so the Gram determinant becomes $d'$ and the new projector is $N'/d'$ when $d'>0$. If $d'=0$ the row is dependent. The adjugate formula in Theorem~\ref{thm:rank12class157} gives integrality of $N'$, and the program checks each exact division.

The diagonal and separation tests leave three signed classes across the nonempty cases. The model orbit sizes for $L_3,L_{2,3},L_{2,4}$ are respectively $960,160,480$. They can be obtained by dividing $2^6 6!$ by the stabilizer orders. The weight-six candidate $L_{2,4}$ fails the spanning requirement by Lemma~\ref{uni:pairs313}.

\section{Projectors and orbit checks in half-degrees eight to ten}\label{sec:audit165}
\paragraph{Constructing the candidates.}
For independent real or Gaussian rational columns $a,b$, put $Z=(a\ b)$ and $C=ab^t-ba^t$. Then
\[
 CC^*=Z\operatorname{adj}(Z^*Z)Z^*,\qquad
 P=\frac{CC^*}{\sum_{i<j}|C_{ij}|^2}=Z(Z^*Z)^{-1}Z^*.
\]
Here $*$ denotes conjugate transpose. Writing $C=Z\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)Z^t$ gives the first identity by the two-by-two cofactor formula, and Cauchy--Binet gives the denominator. The program uses integer real and imaginary parts. In the real four-coordinate calculation the normalized first-vector list gives $1{,}367$ planes. Restoring signed orbits gives $18{,}074$ planes in $147$ classes. For exchanged eigenspaces the representative of the first plane is the lexicographically least primitive numerator in its signed orbit, read by rows. The successive candidate counts in half-degree eight are $5{,}424$, $5{,}776$ and $5{,}810$.

For half-degree ten, \texttt{k3\_audit.py} takes the lexicographically least representative of each five-entry block under cyclic shifts and simultaneous sign change. There are 26 blocks and 230 distinct four-dimensional difference spaces. Adding the constant components as in Theorem~\ref{thm:lastclass165} and testing \eqref{eq:diag165} leaves 182 projectors.

\paragraph{Testing signed equivalence.}
For a primitive numerator $M$ of a nonzero projector, the denominator is $\operatorname{tr}(M^2)/\operatorname{tr}(M)$. Thus comparing primitive numerators suffices. A backtracking search matches entries under signed permutations. After the absolute-row filter and signed identification, the two searches give $29$ and $37$ classes. For each representative the program computes the stabilizer modulo global reversal, filters the ternary cube by the projector equation, and tests both rational orbit rank and transitivity on the support. It finds precisely the two and seven classes, respectively, in the final table of Theorem~\ref{thm:lastclass165}.

\paragraph{Cross-checks.}
The program \texttt{check\_orbits.py} uses a second test for signed equivalence. It first matches absolute entries by a permutation $\pi$. On the graph of nonzero off-diagonal entries it then solves the sign equations
\[
 \epsilon_i\epsilon_j=M_{ij}/M'_{\pi(i),\pi(j)}.
\]
One choice of sign on each connected component determines all its other signs along a spanning tree. Every remaining edge must be consistent. This construction also recovers the full signed stabilizer. The program rechecks the signed classes and admissible row counts from the saved candidates. It finds all ternary rows by assigning values on a set of pivot coordinates and recovering the other entries by rational linear algebra. Both implementations use the theoretical reductions of Theorem~\ref{thm:lastclass165}.

For half-degree nine, the regular modules in Theorem~\ref{thm:complete9_164} yield eight subsets of simple summands for $C_9$ and 32 for $C_3^2$. The separation test retains four and 22 subsets, respectively. The marked-position calculation of Section~\ref{sec:ninecheck} checks the row counts directly using generators of the indicated groups.

\section{Integral and conformal certificates}\label{sec:audit166}
\paragraph{Integral generation.}
The file \texttt{bases.json} contains 74 basis rows for the 26 nonzero types. To verify the length bounds without using Graver data, run
\begin{verbatim}
python verify_certificates.py --basis-only
\end{verbatim}
For each model the verifier constructs defining equations, checks membership and rank, and verifies that every nonzero Smith invariant of the basis matrix equals one. These tests identify the saturated integer kernel. Every basis entry belongs to $\{0,\pm1\}$. The lengths are at most $m$, and at most six for relation rank at least two. A particular basis need not attain the least generation cutoff.

\paragraph{Conformal generation.}
The completion routine in \texttt{k3\_audit.py} starts with the signed basis rows. It reduces sums of pairs that cancel in some coordinate, adds nonzero remainders and their negatives, and retains the conformally minimal elements. The file \texttt{graver.json} records the resulting 870 signed vectors. The separate program \texttt{verify\_certificates.py} uses Lemma~\ref{lem:certificate166} directly. It checks membership, symmetry, the antichain property, the generating rows and the sums of all $62{,}879$ unordered pairs of distinct elements within the individual sets. Its test does not use the completion history.

For a length cutoff $d$, every relation of length at most $d$ is a conformal sum of Graver elements of length at most $d$. Thus the rank and Smith invariants of those elements determine whether the cutoff generates the full lattice. The verifier compares the resulting invariants, the degree counts and the refined profiles with the manuscript tables. The data files, execution log and software versions are included in the supplement.

\section*{Data and code availability}
The supplementary archive includes the programs and input data for Appendices~\ref{sec:rank12audit157}--\ref{sec:audit166}, the projector lists, the integral bases, the Graver sets, and a machine-readable summary. It also contains checks for the examples in Section~\ref{sec:witnesses}. The text gives the number-field constructions and verifies the hypotheses of the realization theorem.

\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript, generative AI tools, including OpenAI ChatGPT, assisted with literature searches, comparisons with related work, the development and refinement of proof strategies and arguments, the construction of examples, the writing and testing of the supplementary programs, selected exact computations and the revision of the exposition.
The author is responsible for the mathematical statements, proofs, computational results, references, and all other content of this manuscript.

\end{document}